\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,indentfirst}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem,float,listings,textcomp}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  hyperfootnotes=false,hypertexnames=false]{hyperref}
\usepackage{mathrsfs}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Iso}{Iso}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\fa}{\mathfrak a}
\newcommand{\cL}{\mathcal L}
\newcommand{\cH}{\mathcal H}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\wt}{wt}
\newcommand{\CC}{\mathbf C}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\Aff}{\mathbf A}
\newcommand{\LL}{\mathcal L}
\newcommand{\NN}{\mathcal N}
\newcommand{\calC}{\mathcal C}
\newcommand{\Qbar}{\overline{\mathbf Q}}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\Filt}{Filt}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\modu}{mod}
\DeclareMathOperator{\id}{id}
\newcommand{\op}{\mathrm{op}}
\newcommand{\kk}{\overline{k}}
\newcommand{\R}{k\langle x,y\rangle}
\newcommand{\tensor}{\otimes}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\gldim}{gldim}

\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\height}{ht}
\newcommand{\B}{\mathcal B}
\newcommand{\N}{\mathcal N}
\newcommand{\A}{\mathbf A}
\newcommand{\Gm}{\mathbf G_m}

\makeatletter
\newcommand{\CollectedSaveCommands}{%
  \let\CollectedLabel\label
  \let\CollectedRef\ref
  \let\CollectedBibitem\bibitem
  \let\CollectedBibliography\thebibliography
  \let\CollectedAddContentsLine\addcontentsline
  \let\CollectedCitex\@citex
}
\NewDocumentCommand{\CollectedLocalRef}{s m}{%
  \IfBooleanTF{#1}{\CollectedRef*{\CollectedPart:#2}}%
    {\CollectedRef{\CollectedPart:#2}}}
\NewDocumentCommand{\CollectedLocalBibitem}{o m}{%
  \IfNoValueTF{#1}{\CollectedBibitem{\CollectedPart:#2}}%
    {\CollectedBibitem[#1]{\CollectedPart:#2}}}
\ExplSyntaxOn
\cs_new_protected:Npn \CollectedLocalCitex [#1]#2
  {
    \tl_clear:N \l_tmpa_tl
    \clist_map_inline:nn {#2}
      {
        \tl_if_empty:NF \l_tmpa_tl { \tl_put_right:Nn \l_tmpa_tl {,} }
        \tl_put_right:Nx \l_tmpa_tl { \CollectedPart : ##1 }
      }
    \use:x
      { \exp_not:N \CollectedCitex [\exp_not:n {#1}] { \exp_not:V \l_tmpa_tl } }
  }
\ExplSyntaxOff
\newcommand{\CollectedLocalContents}[1]{%
  \def\CollectedPart{#1}%
  \def\thesection{\arabic{section}}%
  \def\theHsection{\arabic{section}}%
  \let\Hy@chapapp\Hy@chapterstring
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{theorem}{0}%
  \setcounter{table}{0}%
  \section*{Contents}%
  \@starttoc{#1toc}%
  \renewcommand{\addcontentsline}[3]{%
    \def\CollectedStream{##1}\def\CollectedMainStream{toc}%
    \ifx\CollectedStream\CollectedMainStream
      \CollectedAddContentsLine{#1toc}{##2}{##3}%
    \else
      \CollectedAddContentsLine{##1}{##2}{##3}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \CollectedBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}}%
  \renewcommand{\label}[1]{\CollectedLabel{#1:##1}}%
  \let\ltx@label\label
  \let\ref\CollectedLocalRef
  \let\bibitem\CollectedLocalBibitem
  \let\@citex\CollectedLocalCitex
}
\makeatother

\title{Solutions to five problems in algebra: Lie algebras, representation type, and global dimension}
\author{Qiyue Tang}
\date{December 5, 2026}
\hypersetup{pdftitle={Solutions to five problems in algebra: Lie algebras, representation type, and global dimension},pdfauthor={Qiyue Tang}}

\begin{document}
\CollectedSaveCommands
\maketitle
\begin{abstract}
We prove Vergne's non-rigidity conjecture (1970) and Spaltenstein's
conjecture on the uniqueness of the nilpotent orbit in each stabiliser
sheet (1982). We answer Simson's endo-wildness question (2002)
affirmatively. We disprove the Grunewald--O'Halloran conjecture (1993)
and Happel and Zacharia's fixed-quiver dimension bound (2012).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\tableofcontents

\clearpage
\part{Vergne's non-rigidity conjecture (1970)}
\begingroup
\CollectedLocalContents{vergne}
\section{Introduction}

Let $V$ be a complex vector space of dimension $n$. The Lie algebra laws on
$V$ form the affine algebraic variety
$\cL(V)\subseteq\Hom(\Lambda^2V,V)$ consisting of alternating maps $\mu$
satisfying
\[
\mu(u,\mu(v,w))+\mu(v,\mu(w,u))+\mu(w,\mu(u,v))=0
\qquad(u,v,w\in V).
\]
We give this variety its reduced structure. The group $\GL(V)$ acts by
\begin{equation}\label{eq:action}
 (F\cdot\mu)(u,v)=F\mu(F^{-1}u,F^{-1}v).
\end{equation}
Its orbits are the isomorphism classes of Lie algebras on $V$. A Lie algebra
$(V,\mu)$ is \emph{rigid} if its orbit is Zariski open in $\cL(V)$. We also
write $\cL_n=\cL(\C^n)$ and $\GL_m=\GL(\C^m)$.
The non-rigidity conjecture bearing Vergne's name
asserts that every complex nilpotent Lie algebra of dimension at least two
is non-rigid in $\cL_n$.

The deformation theory of algebraic structures developed from
Gerstenhaber's work on associative algebras \cite{Gerstenhaber} and the
work of Nijenhuis and Richardson on Lie algebras \cite{NR}. For a Lie
algebra $\g$, write $\Der(\g)$ for its derivation algebra, $\Aut(\g)$
for its automorphism group, and, for $j\ge0$, $H^j(\g,\g)$ for its $j$th
Chevalley--Eilenberg cohomology group with adjoint coefficients.
The group $H^2(\g,\g)$ describes infinitesimal deformations modulo
infinitesimal changes of basis. Nijenhuis and
Richardson proved that its vanishing implies rigidity and described local
deformations through an obstruction map with values in $H^3(\g,\g)$.

Vergne's 1970 paper \cite{Vergne} studied cohomology and the geometry of
the subvariety $\mathcal N_n\subset\cL_n$ of nilpotent laws. She filtered
the cohomology complex and related its spectral sequence to the
associated graded Lie algebra. Her nilpotent cohomology classes control
tangent directions with bounded nilpotency class; she also used
filiform algebras to study the irreducible components of $\mathcal N_n$.
On page~83, she expressed the expectation that
$\mathcal N_n$ has no open orbit when $n\ge7$. This concerns rigidity
inside the nilpotent subvariety. The assertion that nilpotent algebras
have no open orbit in the full variety $\cL_n$ is the form subsequently
called Vergne's conjecture; see \cite[\S1]{HT} and
\cite[\S1]{BT23}. We prove this assertion in $\cL_n$. The distinction
between the two ambient varieties is already visible in dimension three:
the Heisenberg algebra has an open orbit in $\mathcal N_3$, while its orbit
in $\cL_3$ is not open \cite[\S1]{BT23}.

Carles obtained structural restrictions on rigid Lie algebras in
\cite{Carles}. A Lie algebra is \emph{characteristically nilpotent} if
every derivation is nilpotent as an endomorphism. Carles showed that a
rigid nilpotent Lie algebra of dimension greater than one, together with
all its ideals of codimension one, would have to be characteristically
nilpotent \cite[Corollaries~2.24 and~4.4]{Carles}. His analysis also gives a dimension
formula for extensions of a fixed ideal of codimension one
\cite[Lemma~2.3]{Carles}, and a lower bound implying
$\dim\Der(\g)\ge\dim\g+1$ for nilpotent $\g$ of dimension greater than one
\cite[Corollary~2.24]{Carles}.

Grunewald and O'Halloran formulated a stronger degeneration problem in
1993 \cite{GO}. Their conjecture asks whether each nilpotent law
of dimension at least two belongs to the closure of the orbit of a
non-isomorphic law of the same dimension. Such an orbit closure implies
non-rigidity. Their construction of linear deformations uses a derivation
of an ideal of codimension one. Herrera-Granada and Tirao used this method
to prove the degeneration conjecture for nilpotent Lie algebras admitting
a nonzero semisimple derivation, and for all nilpotent Lie algebras of
dimensions two through seven \cite{HT}. A semisimple derivation here means
a derivation diagonalizable over $\C$; the existence of a nonzero one is
the positive-rank condition in their theorem.

A nilpotent Lie algebra of dimension $n$ is \emph{filiform} if
its nilpotency class is $n-1$. Tirao and Vera proved non-rigidity, even
inside the variety of filiform laws, in dimensions $9$, $10$, and $11$
\cite[Theorem~6.1]{TV}. Herrera-Granada, Tirao, and Vera exhibited a
thirteen-dimensional filiform algebra whose ideals of codimension one are
all characteristically nilpotent, and constructed a nontrivial filiform
deformation of it \cite{HTV}.

For $k\ge1$, write $\mathcal N_{n,k}\subseteq\cL_n$ for the variety of
$n$-dimensional laws of nilpotency class at most $k$.
Barrionuevo and Tirao, with an appendix by
Sulca, constructed linear deformations and studied free nilpotent
algebras, Heisenberg algebras, and algebras with abelian direct factors
\cite{BT23}. In particular, free $k$-step nilpotent algebras are rigid in
the corresponding $\mathcal N_{n,k}$. Barrionuevo and Tirao subsequently
classified the rigid examples among $k$-step nilpotent graph Lie algebras
within $\mathcal N_{n,k}$ \cite{BT25}. Their introduction
still lists non-rigidity in $\cL_n$ as the general problem.

We prove the following theorem.

\begin{theorem}\label{thm:main}
Let $\mu\in\cL(V)$ be nilpotent, where $\dim V=n\ge2$. There exist
$\phi\in\Hom(\Lambda^2V,V)$ and a finite set $B\subset\C$ containing $0$
such that
\[
 \mu_t=\mu+t\phi\in\cL(V)\qquad(t\in\C),
\]
and $(V,\mu_t)$ is not isomorphic to $(V,\mu)$ whenever $t\notin B$.
Consequently, the orbit $\GL(V)\cdot\mu$ is not open in $\cL(V)$.
\end{theorem}

The proof uses the projective space of ideals of codimension one in
$\g=(V,\mu)$. Choose such an ideal $\fa$ with the largest derivation
dimension. The set of ideals isomorphic to $\fa$ is then closed. If every
derivation of $\fa$ has trace zero, the determinant character of
$\Aut(\fa)$ has finite image. Local Lie algebra frames on the normalization
of a projective curve in this closed set would make a power of the determinant of the
universal hyperplane bundle trivial. Its restriction to that curve has
negative degree, so the closed isomorphism locus is finite.
Carles's dimension formula then produces a
line of extensions leaving the original isomorphism class. If a
derivation of $\fa$ has nonzero trace, the extension construction directly
gives such a line.

\clearpage
\section{Derivations and orbit dimensions}

All Lie algebras, vector spaces, and algebraic varieties in the proof are
over $\C$. Algebraic varieties are reduced and may be reducible. For a Lie
algebra $\mathfrak b$, a derivation is an endomorphism $D$ satisfying
\[
 D[u,v]=[Du,v]+[u,Dv]\qquad(u,v\in\mathfrak b).
\]
Their vector space is denoted by $\Der(\mathfrak b)$, and we put
$d_{\mathfrak b}=\dim\Der(\mathfrak b)$. We write
$\ad_u(v)=[u,v]$ and
$Z(\mathfrak b)=\{u\in\mathfrak b:[u,\mathfrak b]=0\}$.
The lower central series is
\[
 \gamma_1(\mathfrak b)=\mathfrak b,
 \qquad \gamma_{j+1}(\mathfrak b)=[\mathfrak b,\gamma_j(\mathfrak b)]
 \quad(j\ge1).
\]
Nilpotence means that $\gamma_{c+1}(\mathfrak b)=0$ for some integer $c\ge1$; for a
nonzero algebra the least such $c$ is its nilpotency class.

If $\mathfrak b$ is nonzero and nilpotent, its last nonzero lower central
term lies in $Z(\mathfrak b)$, so this center is nonzero. Also
$[\mathfrak b,\mathfrak b]\ne\mathfrak b$, since otherwise every term of
the lower central series would equal $\mathfrak b$. Each hyperplane
containing $[\mathfrak b,\mathfrak b]$ is an ideal. Thus a nonzero
nilpotent algebra has an ideal of codimension one. Its subalgebras are
nilpotent because their lower central series lie term by term in its own.
Finally,
$(\ad_u)^j(\mathfrak b)\subseteq\gamma_{j+1}(\mathfrak b)$, so every
$\ad_u$ is a nilpotent endomorphism.

For an algebraic group $A$, its Lie algebra is denoted by $\Lie A$.

\begin{lemma}\label{lem:orbits}
For a Lie algebra $\mathfrak b$ of dimension $m$, its orbit in
$\cL_m$ is smooth and locally closed, and has dimension $m^2-d_{\mathfrak b}$.
Every orbit in its boundary has strictly smaller dimension.
\end{lemma}

\begin{proof}
The stabilizer of its bracket is $\Aut(\mathfrak b)$. Differentiating
\[
 F[u,v]=[Fu,Fv]
\]
at the identity gives the derivation identity. Conversely, if $D$ is a
derivation, then
\[
\begin{aligned}
 \frac{d}{dt}\bigl(e^{-tD}[e^{tD}u,e^{tD}v]\bigr)
 &=e^{-tD}\bigl(-D[e^{tD}u,e^{tD}v]\\
 &\qquad+[De^{tD}u,e^{tD}v]+[e^{tD}u,De^{tD}v]\bigr)=0.
\end{aligned}
\]
Thus $e^{-tD}[e^{tD}u,e^{tD}v]=[u,v]$, so $e^{tD}$ is an automorphism,
and $D$ is tangent to $\Aut(\mathfrak b)$ at the identity. Hence
$\Lie\Aut(\mathfrak b)=\Der(\mathfrak b)$. Algebraic groups over $\C$
are smooth, so $\dim\Aut(\mathfrak b)=d_{\mathfrak b}$; see
\cite[Tag~047N]{Stacks}. The orbit theorem gives smoothness, local
closedness, and the dimension formula
\cite[Proposition~1.11]{Brion}.

Strictness on the boundary follows from irreducibility
of $\GL_m$. Its orbit has irreducible closure and is open in that closure.
The complement is a proper closed subset and therefore has smaller
dimension. It is stable under $\GL_m$, so each orbit it contains also has
smaller dimension.
\end{proof}

For an ideal $\h$ of $\g$, set
\[
 \Der(\g;\h)=\{E\in\Der(\g):E(\h)\subseteq\h\}.
\]
The following bound gives the form of \cite[Corollary~2.24]{Carles}
needed here.

\begin{lemma}\label{lem:derivation-bound}
Let $\g$ be nilpotent of dimension $n\ge2$. For every ideal $\h$ of
codimension one,
\[
 \dim\Der(\g;\h)\ge n+1.
\]
In particular, $d_{\g}\ge n+1$.
\end{lemma}

\begin{proof}
Choose $x\notin\h$ and write $\g=\C x\oplus\h$. Set
\[
 \delta=\ad_x|_{\h},\qquad
 L=\Der(\h),\qquad M=\C\delta+\ad(\h)\subseteq L.
\]
Here $\ad(\h)$ consists of the inner derivations of $\h$. The Jacobi identity makes
$\delta$ a derivation, and nilpotence of $\g$ makes it a nilpotent
endomorphism.

A linear map preserving $\h$ has a unique description
\[
 E|_{\h}=A,\qquad E(x)=ax+u,
 \qquad A\in\End(\h),\ a\in\C,\ u\in\h.
\]
The derivation identity on $\h\times\h$ says that $A\in L$. On a pair
$(x,v)$ it reads
\[
 A\delta(v)=a\delta(v)+[u,v]+\delta A(v).
\]
The identity on $(x,x)$ holds by skew-symmetry. Thus all derivation
identities are equivalent to
\begin{equation}\label{eq:derivation-equation}
 [A,\delta]=a\delta+\ad_u,
 \qquad [A,\delta]=A\delta-\delta A.
\end{equation}
The linear map
\[
 L\oplus\C\oplus\h\longrightarrow L,
 \qquad(A,a,u)\longmapsto[A,\delta]-a\delta-\ad_u
\]
has kernel identified with $\Der(\g;\h)$ and image $[L,\delta]+M$. Since
$1+\dim\h=n$, rank--nullity gives
\begin{equation}\label{eq:derivation-dimension}
 \dim\Der(\g;\h)=n+\dim L-\dim([L,\delta]+M).
\end{equation}

Consider $T:L\to L$, $T(A)=[A,\delta]$. Commutators of derivations are
derivations, so this is well-defined. Choose an integer $r\ge1$ with
$\delta^r=0$. Left and right multiplication by $\delta$ commute on
$\End(\h)$, and their binomial expansion yields, for every integer $k\ge0$,
\[
 T^k(A)=\sum_{j=0}^k(-1)^j\binom{k}{j}\delta^jA\delta^{k-j}.
\]
For $k=2r-1$, each term has a power of $\delta$ with exponent at least $r$.
Consequently $T^{2r-1}=0$. Moreover,
\[
 T(\delta)=0,
 \qquad T(\ad_u)=-\ad_{\delta u}.
\]
The latter equality follows by applying both sides to $v\in\h$ and
expanding $\delta[u,v]=[\delta u,v]+[u,\delta v]$.
It follows that $T(M)\subseteq M$. Let $\overline T$ be the induced
nilpotent linear operator on the vector space $L/M$. Then
\[
 \frac{T(L)+M}{M}=\operatorname{im}\overline T.
\]
Since
\[
 \dim L-\dim(T(L)+M)
 =\dim(L/M)-\dim\operatorname{im}\overline T
 =\dim\ker\overline T,
\]
equation \eqref{eq:derivation-dimension} becomes
\begin{equation}\label{eq:derivation-kernel}
 \dim\Der(\g;\h)=n+\dim\ker\overline T.
\end{equation}

We now prove the assertion by induction on $n$. If $n=2$, then $\h$ is
one-dimensional and $\delta=0$, because it is nilpotent. Hence
$L\simeq\C$, $M=0$, and $T=0$; equation
\eqref{eq:derivation-kernel} gives dimension $3$.

Suppose $n\ge3$ and the assertion holds in smaller dimensions. Put
$m=\dim\h=n-1$. Choose an ideal of codimension one in $\h$, and apply the
inductive assertion to $\h$ and that ideal. This gives $\dim L\ge m+1$.
The map $u\mapsto\ad_u$ on $\h$ has kernel $Z(\h)$, so
\[
 \dim M\le1+\dim\ad(\h)
 =1+m-\dim Z(\h)\le m.
\]
Thus $L/M$ is nonzero. A nilpotent operator on a nonzero finite-dimensional
space has a nonzero kernel: an injective operator would have every power
injective, whereas some power of this operator is zero. Equation
\eqref{eq:derivation-kernel} therefore gives the required lower bound.
The inclusion $\Der(\g;\h)\subseteq\Der(\g)$ proves the final assertion.
\end{proof}

\section{A projective family of ideals}

Fix a nilpotent Lie algebra $\g$ of dimension $n\ge2$. Its ideals of
codimension one are exactly the hyperplanes containing $[\g,\g]$.
Indeed, a one-dimensional quotient Lie algebra is abelian. Conversely,
if a hyperplane $\h$ contains $[\g,\g]$, then
$[\g,\h]\subseteq[\g,\g]\subseteq\h$, so $\h$ is an ideal.
These ideals are parametrized by
\[
 X=\mathbb P\bigl((\g/[\g,\g])^*\bigr),
\]
where projectivization means one-dimensional subspaces. We view a
functional $\ell\in(\g/[\g,\g])^*$ as a functional on $\g$ by composing
with the quotient map; it vanishes on $[\g,\g]$. A point $[\ell]$
then corresponds to $\ker\ell\subset\g$. The space $X$ is nonempty by the
observations preceding Lemma~\ref{lem:orbits}.

Write $\mathcal O_X$ for the structure sheaf and $\mathcal O_X(1)$ for the
hyperplane line bundle, with dual $\mathcal O_X(-1)$. Evaluation gives
the universal exact sequence
\begin{equation}\label{eq:universal}
 0\longrightarrow\cH\longrightarrow\g\otimes\mathcal O_X
 \longrightarrow\mathcal O_X(1)\longrightarrow0.
\end{equation}
Thus $\cH$ is a vector bundle of rank $n-1$ with fiber $\ker\ell$ at
$[\ell]$. The fixed bracket on $\g$ has image in
$[\g,\g]\otimes\mathcal O_X\subseteq\cH$; it therefore restricts to a
bundle map $\Lambda^2\cH\to\cH$ giving the Lie bracket on each fiber.
For a vector bundle $E$ of rank $r$, its determinant line bundle is
$\det E=\Lambda^rE$. Taking determinants in \eqref{eq:universal} yields
\begin{equation}\label{eq:negative-determinant}
 \det\cH\simeq(\det\g\otimes\mathcal O_X)\otimes\mathcal O_X(-1)
 \simeq\mathcal O_X(-1).
\end{equation}
The last isomorphism chooses a nonzero element of the constant line
$\det\g=\Lambda^n\g$.

For an ideal $\fa\in X$, define its isomorphism locus by
\begin{equation}\label{eq:isomorphism-locus}
 J_{\fa}=\{\mathfrak b\in X:\mathfrak b\simeq\fa
 \text{ as abstract Lie algebras}\}.
\end{equation}

\begin{lemma}\label{lem:closed-locus}
Choose $\fa\in X$ such that $d_{\fa}$ is maximal among the ideals in $X$.
Then $J_{\fa}$ is closed in $X$.
\end{lemma}

\begin{proof}
The dimensions $d_{\mathfrak b}$ are integers between $0$ and $(n-1)^2$,
so a maximum is attained. On a Zariski open set $U\subseteq X$ trivializing
$\cH$, its bracket gives a regular map
\[
 f_U:U\longrightarrow\cL_{n-1}.
\]
If $O_{\fa}$ is the orbit representing $\fa$, then
$J_{\fa}\cap U=f_U^{-1}(O_{\fa})$. In particular, every $J_{\fa}$ is locally
closed, since $O_{\fa}$ is locally closed. We give each $J_{\fa}$ its
reduced locally closed structure.

Let $\mathfrak b\in\overline{J_{\fa}}$, and choose such a $U$ containing
$\mathfrak b$. Closure in the open set $U$ gives
$\mathfrak b\in\overline{J_{\fa}\cap U}^{\,U}$, hence
\[
 f_U(\mathfrak b)\in\overline{O_{\fa}}.
\]
If $\mathfrak b\notin J_{\fa}$, Lemma~\ref{lem:orbits} gives
\[
 (n-1)^2-d_{\mathfrak b}<(n-1)^2-d_{\fa},
 \qquad\text{so}\qquad d_{\mathfrak b}>d_{\fa}.
\]
This contradicts the choice of $\fa$. Thus
$\overline{J_{\fa}}=J_{\fa}$, so $J_{\fa}$ is a projective variety.
\end{proof}

For a holomorphic line bundle on a smooth projective curve, $\deg$
denotes the number of zeros minus the number of poles of a nonzero
meromorphic section, counted with multiplicities. Degrees add under
tensor products.

\begin{lemma}\label{lem:determinant-curve}
Let $\fa$ be a complex Lie algebra such that $\tr D=0$ for every
$D\in\Der(\fa)$. Let $C$ be a smooth projective complex curve, and let
$E$ be a holomorphic vector bundle on $C$ with a holomorphic Lie bracket
$\Lambda^2E\to E$. Suppose that every fiber of $E$ is isomorphic to
$\fa$. Then $(\det E)^{\otimes N}$ is holomorphically trivial for some
integer $N\ge1$. In particular, $\deg\det E=0$.
\end{lemma}

\begin{proof}
Set $A=\Aut(\fa)$ and let $\chi:A\to\C^*$ be its determinant character.
The differential of determinant at the identity $e$ is trace, since
$\det(e+tD)=1+t\tr D+O(t^2)$. Therefore
\[
 d\chi_e:\Lie A=\Der(\fa)\longrightarrow\C
 \quad\text{is zero}.
\]
Let $K=\ker\chi$, and let $A^0$ and $K^0$ denote identity components.
The equality $\Lie K=\ker(d\chi_e)=\Lie A$, together with smoothness of algebraic
groups in characteristic zero, gives $\dim K^0=\dim A^0$.
Since $K^0$ is a closed connected subgroup of the irreducible group
$A^0$, it follows that $K^0=A^0$. Hence $\chi$ is trivial on $A^0$.
An algebraic group has finitely many components
\cite[Lemma~1.3]{Brion}. Taking $N$ to be the order of the finite group
$A/A^0$ gives
\begin{equation}\label{eq:finite-character}
 (\det a)^N=1\qquad(a\in A).
\end{equation}

Put $m=\dim\fa$, choose a basis of $\fa$, and let $\lambda\in\cL_m$ be its
bracket. Its orbit $O=\GL_m\cdot\lambda$ is a smooth locally closed
algebraic subvariety. It is therefore an embedded complex submanifold of
an open subset of the space of alternating bilinear maps. The orbit map
\[
 q:\GL_m\longrightarrow O,\qquad F\longmapsto F\cdot\lambda
\]
is a holomorphic submersion. Indeed, the kernel of its differential at
the identity is $\Der(\fa)$, and Lemma~\ref{lem:orbits} gives
$\dim O=m^2-d_{\fa}$. The differential is consequently surjective there;
translation by the group action gives surjectivity everywhere. The
holomorphic constant rank theorem identifies $q$ locally with a coordinate
projection. Fixing the remaining coordinates gives a holomorphic local
section of $q$ near each point of $O$.

Choose a holomorphic vector bundle trivialization
$\tau_U:E|_U\to\C^m\times U$ on an open set $U\subset C$.
In this trivialization the bracket is a holomorphic map
$f:U\to\Hom(\Lambda^2\C^m,\C^m)$ with image in $O$. Because $O$ is an
embedded complex submanifold, $f$ is holomorphic as a map to $O$: in local
coordinates defining that submanifold, its transverse coordinate
functions vanish. Shrink $U$ around any chosen point so that $f(U)$ is
contained in the domain of one of the local sections of $q$. Composing
that section with $f$ provides a holomorphic map $F_U:U\to\GL_m$ with
$F_U\cdot\lambda=f$. The fiber maps
$\alpha_U(z)=\tau_U(z)^{-1}\circ F_U(z)$ give a holomorphic Lie algebra
isomorphism, with $\mathcal O_U$ denoting the sheaf of holomorphic
functions,
\[
 \alpha_U:\fa\otimes\mathcal O_U\xrightarrow{\ \sim\ }E|_U.
\]

On an overlap $U\cap U'$, the matrix $\alpha_U^{-1}\alpha_{U'}$ takes
values in $A$. Choose $0\ne\omega\in\det\fa$. The nowhere-zero local
sections
\[
 \bigl((\det\alpha_U)(\omega)\bigr)^{\otimes N}
 \quad\text{of }(\det E)^{\otimes N}|_U
\]
agree on overlaps by \eqref{eq:finite-character}. They glue to a
nowhere-zero holomorphic section of $(\det E)^{\otimes N}$ on $C$,
which trivializes that line bundle. Hence
\[
 0=\deg\bigl((\det E)^{\otimes N}\bigr)=N\deg\det E.
\]
\end{proof}

\begin{proposition}\label{prop:finite-locus}
Let $\fa\in X$ maximize $d_{\fa}$. If every derivation of $\fa$ has trace
zero, then $J_{\fa}$ is finite.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:closed-locus}, $J_{\fa}$ is projective. If it had positive
dimension, it would contain an integral projective curve $C$: take a
positive-dimensional irreducible component and successive proper hyperplane
sections until its dimension is one, choosing an irreducible component
at each step. Let $\nu:\widetilde C\to C\hookrightarrow X$ be the
normalization followed by inclusion. The normalization $\widetilde C$
is a smooth projective complex curve. Regarded as a holomorphic Lie
algebra bundle, $E=\nu^*\cH$ has every fiber isomorphic to
$\fa$. Lemma~\ref{lem:determinant-curve} gives
$\deg\det E=0$.

On the other hand, \eqref{eq:negative-determinant} gives
\[
 \det E\simeq\nu^*\mathcal O_X(-1),
 \qquad
 \deg\det E=-\deg\nu^*\mathcal O_X(1)<0.
\]
The strict inequality follows from positivity of the hyperplane line
bundle on a projective curve \cite[Tag~0B5X]{Stacks}. Explicitly, a
projective hyperplane meeting $C$ without containing it cuts a nonzero
effective Cartier divisor on
$C$, whose pullback to $\widetilde C$ is the divisor of a section of
$\nu^*\mathcal O_X(1)$. It has positive degree, contradicting
$\deg\det E=0$.
Thus $J_{\fa}$ is zero-dimensional, and a zero-dimensional projective
variety of finite type has finitely many points.
\end{proof}

\section{Extensions of an ideal of codimension one}

Fix an ideal $\fa\subset\g$ of codimension one and choose $x\notin\fa$.
Then $\g=\C x\oplus\fa$ as a vector space, and its bracket is determined
by that of $\fa$ and
\[
 \delta_0=\ad_x|_{\fa}\in\Der(\fa).
\]
For any $\delta\in S:=\Der(\fa)$, define a bracket on this vector space by
\begin{equation}\label{eq:extension}
 [ax+u,bx+v]_{\delta}
 =a\delta(v)-b\delta(u)+[u,v]_{\fa}
 \quad(a,b\in\C,\ u,v\in\fa).
\end{equation}
This is a Lie bracket. For three inputs in $\fa$, Jacobi holds in $\fa$.
For inputs $x,u,v$, its left-hand side is
\[
 \delta[u,v]_{\fa}-[u,\delta v]_{\fa}-[\delta u,v]_{\fa}=0.
\]
For two inputs equal to $x$, the terms cancel by skew-symmetry. These
cases exhaust Jacobi by trilinearity. Denote the resulting algebra by
$\g_{\delta}$. Formula \eqref{eq:extension} is affine linear in
$\delta$, so it defines a regular map $S\to\cL(\g)$.

Let
\begin{equation}\label{eq:omega}
 \Omega=\{\delta\in S:\g_{\delta}\simeq\g\}.
\end{equation}
This is the inverse image of the orbit of the original bracket; it is
locally closed by Lemma~\ref{lem:orbits}, and contains $\delta_0$.
The following identity is \cite[Lemma~2.3]{Carles} in this notation.

\begin{lemma}\label{lem:incidence}
With $J_{\fa}$ as in \eqref{eq:isomorphism-locus}, one has
\begin{equation}\label{eq:incidence-dimension}
 \dim\Omega=d_{\fa}+n-d_{\g}+\dim J_{\fa}.
\end{equation}
\end{lemma}

\begin{proof}
Consider the algebraic incidence variety
\[
 I=\{(F,\delta)\in\GL(\g)\times S:
       F:\g_{\delta}\xrightarrow{\ \sim\ }\g
       \text{ is a Lie algebra isomorphism}\}.
\]
It is defined by the polynomial equations
$F[u,v]_{\delta}=[Fu,Fv]_{\g}$ for basis vectors $u,v$ of $\g$,
with $F$ invertible. Projection to $S$ has image $\Omega$ and factors
through it: $I$ is reduced, and the local equations defining the locally
closed set $\Omega$ pull back to functions vanishing on $I$.
For fixed $\delta\in\Omega$, choose one such
isomorphism $F_0$. All others are uniquely $A F_0$ with
$A\in\Aut(\g)$. This identification and its inverse are regular, so
each fiber has dimension $d_{\g}$.

We use the following consequence of the dimension theorem for fibers:
a surjective morphism $Y\to Z$ of varieties whose fibers all have
dimension $r$ satisfies $\dim Y=\dim Z+r$. This also holds when the
varieties are reducible. To see this, for each irreducible component
$Y_i$ take $Z_i$ to be the closure of its image. The generic fiber
dimension is $\dim Y_i-\dim Z_i\le r$, giving
$\dim Y\le\dim Z+r$. Now choose an irreducible component $Z_0$ of $Z$
of maximal dimension. Delete from $Z_0$ its intersections with the other
components of $Z$, its intersections with the image closures of components
of $Y$ not dominating $Z_0$, and the exceptional closed subsets for the
generic fiber dimensions of the dominating components. All these subsets
are proper in $Z_0$: an irreducible image closure containing the component
$Z_0$ would equal $Z_0$. Since $Z_0$ is irreducible and only finitely many
subsets are removed, a nonempty open subset remains.
Over this subset the largest generic
fiber dimension of the dominating components is $r$. One of these
components therefore has dimension $\dim Z+r$, proving the reverse
inequality. Applying this fact to $I\to\Omega$ yields
\begin{equation}\label{eq:first-projection}
 \dim I=\dim\Omega+d_{\g}.
\end{equation}

The other morphism is
\[
 I\longrightarrow J_{\fa},\qquad (F,\delta)\longmapsto F(\fa).
\]
The image belongs to $J_{\fa}$ because $\fa$ is an ideal in
$\g_{\delta}$ and $F|_{\fa}$ is a Lie algebra isomorphism onto its image.
Regularity into the Grassmannian of hyperplanes follows from the usual
map $F\mapsto F(\fa)$. The set $J_{\fa}$ is locally closed, as established
in the proof of Lemma~\ref{lem:closed-locus}. Since $I$ is reduced and its
image lies in $J_{\fa}$, the morphism factors through $J_{\fa}$: locally,
the equations defining $J_{\fa}$ in an open set of the Grassmannian pull
back to regular functions vanishing at every point of $I$.

Fix $\mathfrak b\in J_{\fa}$. The fiber over $\mathfrak b$ is isomorphic
to
\begin{equation}\label{eq:second-fiber}
 \Iso_{\mathrm{Lie}}(\fa,\mathfrak b)\times(\g\setminus\mathfrak b).
\end{equation}
Here the first factor consists of invertible linear maps preserving the
bracket. To verify the assertion, take a pair $(\psi,v)$ in
\eqref{eq:second-fiber} and set
\[
 F|_{\fa}=\psi,\qquad F(x)=v,
 \qquad
 \delta=\psi^{-1}\circ\ad_v|_{\mathfrak b}\circ\psi.
\]
The map $F$ is invertible because $v\notin\mathfrak b$. Since
$\mathfrak b$ is an ideal, $\ad_v|_{\mathfrak b}$ is a derivation, hence
$\delta\in S$. The map $F$ preserves the bracket on $\fa$ by the choice
of $\psi$, and on $(x,u)$ because
$F(\delta u)=[v,\psi(u)]$. It is therefore a Lie algebra isomorphism.
Conversely, $(F,\delta)$ in that fiber recovers
$\psi=F|_{\fa}$ and $v=F(x)$, and the homomorphism identity forces exactly
the displayed value of $\delta$. Both constructions are regular:
matrix inversion is regular on the set of invertible matrices. Thus
\eqref{eq:second-fiber} is an isomorphism of varieties, and
$I\to J_{\fa}$ is surjective.

Choosing one isomorphism $\fa\to\mathfrak b$ identifies
$\Iso_{\mathrm{Lie}}(\fa,\mathfrak b)$ with $\Aut(\fa)$, of dimension
$d_{\fa}$. The complement $\g\setminus\mathfrak b$ is a nonempty open
subset of the $n$-dimensional affine space $\g$, so its dimension is $n$.
All fibers of $I\to J_{\fa}$ thus have dimension $d_{\fa}+n$.
The same dimension theorem gives
\begin{equation}\label{eq:second-projection}
 \dim I=\dim J_{\fa}+d_{\fa}+n.
\end{equation}
Comparing \eqref{eq:first-projection} and
\eqref{eq:second-projection} proves \eqref{eq:incidence-dimension}.
\end{proof}

\section{Proof of the theorem}

Let $\g=(V,\mu)$ be nilpotent of dimension $n\ge2$. Choose an ideal
$\fa$ of codimension one maximizing $d_{\fa}$. Fix $x\notin\fa$ and put
$\delta_0=\ad_x|_{\fa}$. We will choose $D\in\Der(\fa)$ and use
\begin{equation}\label{eq:linear-family}
 \g_t=\g_{\delta_0+tD}\qquad(t\in\C).
\end{equation}
By \eqref{eq:extension} and its Jacobi verification, this is a Lie algebra
for every $t$. In terms of alternating bilinear maps its bracket is
$\mu+t\phi$, where
\begin{equation}\label{eq:phi}
 \phi(u,v)=0\quad(u,v\in\fa),\qquad
 \phi(x,u)=Du,\qquad \phi(u,x)=-Du,\qquad\phi(x,x)=0.
\end{equation}
The decomposition $V=\C x\oplus\fa$ determines $\phi$ on all pairs by
bilinearity.

\emph{Suppose first that some $D\in\Der(\fa)$ has nonzero trace.}
Use this $D$ in \eqref{eq:linear-family}. Nilpotence of $\g$ implies
that $\delta_0$ is nilpotent, hence $\tr\delta_0=0$. The adjoint action
of $x$ in $\g_t$ kills $x$ and restricts to $\delta_0+tD$ on $\fa$.
Consequently
\[
 \tr\bigl(\ad_x^{\g_t}\bigr)
 =\tr(\delta_0+tD)=t\tr D.
\]
For $t\ne0$ this trace is nonzero. Every adjoint endomorphism of a
nilpotent algebra is nilpotent and has trace zero, so $\g_t$ is then
not nilpotent. It is therefore not isomorphic to $\g$. In this case
we may take $B=\{0\}$.

\emph{Suppose now that every $D\in\Der(\fa)$ has trace zero.}
Proposition~\ref{prop:finite-locus} gives $\dim J_{\fa}=0$.
Lemmas~\ref{lem:derivation-bound} and \ref{lem:incidence} imply
\[
 \dim\Omega=d_{\fa}+n-d_{\g}\le d_{\fa}-1,
 \qquad \Omega=\{\delta\in\Der(\fa):\g_{\delta}\simeq\g\}.
\]
Since $S=\Der(\fa)$ is an affine space of dimension $d_{\fa}$,
the Zariski closure $\overline\Omega$ is a proper closed subset of $S$.
Choose $p\in S\setminus\overline\Omega$ and set $D=p-\delta_0$.
For the regular map from the complex affine line
\[
 \ell:\mathbb A^1_{\C}\longrightarrow S,
 \qquad\ell(t)=\delta_0+tD,
\]
the set $B=\ell^{-1}(\overline\Omega)$ is closed and contains $0$.
It is proper because $\ell(1)=p\notin\overline\Omega$. A proper
Zariski closed subset of the affine line is finite: its defining ideal
contains a nonzero polynomial, and the set is contained in the finite
set of roots of that polynomial. Thus $B$ is finite. For every
$t\notin B$, one has $\ell(t)\notin\Omega$, so $\g_t\not\simeq\g$.

Finally, if $\GL(V)\cdot\mu$ were open in $\cL(V)$, its inverse image
under the regular map $t\mapsto\mu+t\phi$ would be a nonempty Zariski
open subset of $\mathbb A^1_{\C}$ containing $0$. That inverse image is
contained in the finite set $B$. Every nonempty Zariski open subset of
the affine line is infinite, giving a contradiction.\qed

\clearpage
\endgroup

\clearpage
\part{Spaltenstein's conjecture on stabiliser sheets (1982)}
\begingroup
\CollectedLocalContents{spalt}
\setlist{itemsep=3pt,topsep=5pt}
\section{Introduction}\label{sec:introduction}

Let $k$ be an algebraically closed field and let $G$ be a connected
reductive algebraic group over $k$, with Lie algebra $\g$. We consider
the adjoint action of $G$ on $\g$. For an integer
$m\geq 0$, set
\begin{equation}\label{eq:stratum}
 \g_{(m)}=\{x\in\g:\dim(G\cdot x)=m\}.
\end{equation}
A \emph{stabiliser sheet} is an irreducible component of one of these
locally closed sets. Thus a sheet is a maximal irreducible family on
which the dimensions of the group stabilisers $C_G(x)$ are constant.
We give sheets their reduced structure. Let $\N\subset\g$ denote the
nilpotent cone. Here nilpotence means matrix nilpotence under the
differential of a closed embedding $G\hookrightarrow\GL(U)$, where $U$
is a finite-dimensional vector space; this condition is independent of
the embedding \cite[\S0.1]{Lusztig2009}.

The study of sheets grew out of the geometry of orbit deformations.
Borho and Kraft developed this viewpoint for linear actions of
reductive groups in characteristic zero. For the adjoint action,
decomposition classes organise elements by their semisimple
centralisers and the nilpotent orbits in those centralisers.
Borho and Kraft proved that every sheet contains a dense
decomposition class and exactly one nilpotent orbit
\cite[\S\S5.2--5.3, Corollary~5.8(a)]{BorhoKraft1979}.
Borho subsequently classified sheets by conjugacy classes of pairs
consisting of a Levi subalgebra and a rigid nilpotent orbit in it
\cite[\S\S4.2--4.4]{Borho1981}. Here rigidity means that the orbit
is not induced from a proper Levi subalgebra. This description
relates sheets to induction of nilpotent orbits.

Spaltenstein studied the corresponding question in bad characteristic
in 1982 \cite{Spaltenstein1982}. In \S1.2(c), under the finiteness
assumption on nilpotent orbits used in that paper, he proved that a
sheet contains a nilpotent orbit and conjectured its uniqueness. His
Theorem~2.8 established uniqueness when $G$ has no exceptional simple
component. Further cases were treated in his papers on type $E_6$
\cite{Spaltenstein1983} and type $F_4$ in characteristic two
\cite[\S5, Theorem]{Spaltenstein1984}; see also the account in
\cite[\S7.6]{Summerfield2026}. In the latter case he described the
dense decomposition classes and proved that the intersection of a
sheet closure with $\N$ is the closure of a single nilpotent orbit.

Holt and Spaltenstein proved in 1985 that $\N$ has finitely many
$G$-orbits and established, for every $x\in\g$, the dimension formula
\cite[Theorems~1 and~2]{HoltSpaltenstein1985}
\begin{equation}\label{eq:intro-dimension}
 2\dim\B_x=\dim C_G(x)-\rank G,
 \qquad
 \B_x=\{B\subset G:B\text{ is Borel},\ x\in\Lie B\}.
\end{equation}
Here $\rank G$ is the dimension of a maximal torus of $G$.
The variety $\B_x$ is a closed subvariety of the complete flag variety
$\B$ of $G$. Formula~\eqref{eq:intro-dimension} converts constancy of
orbit dimension into constancy of the dimension of these projective
varieties. Its stabiliser dimension is the dimension of the group
scheme $C_G(x)$, which is also the dimension of its reduced underlying
group. This is the dimension used throughout this paper.

Under the standard hypotheses of good characteristic, a simply
connected derived subgroup, and a nondegenerate invariant symmetric bilinear
form on $\g$, Premet and Stewart extended the description of sheets
by rigid nilpotent data in Levi subalgebras
\cite[\S2.1, Proposition~2.5, Theorem~2.8]{PremetStewart2018}.
More recently, Summerfield developed
decomposition classes in arbitrary characteristic and proved
uniqueness for stabiliser sheets of Levi type
\cite[Corollary~7.12]{Summerfield2026}. The general statement appears
as Conjecture~7.13 in the version of that paper dated November~20,
2026.

Springer representations also give stratifications related to this
question. For an adjoint group, Lusztig defined strata of the Lie
algebra, each consisting of orbits of one dimension and containing
exactly one nilpotent orbit \cite[\S6.2]{Lusztig2015}.
For conjugation in the group $G$, Carnovale proved that Lusztig's
strata are locally closed unions of sheets and that the sheets are
their irreducible components \cite[Theorem~2.2]{Carnovale2020}.
The following theorem concerns stabiliser sheets in the Lie algebra
in every characteristic.

\begin{theorem}\label{thm:main}
Let $G$ be a connected reductive algebraic group over an algebraically
closed field of arbitrary characteristic. Every stabiliser sheet in
$\Lie G$ contains exactly one nilpotent $G$-orbit.
\end{theorem}

The uniqueness statement holds for every irreducible family of fixed
orbit dimension.

\begin{theorem}\label{thm:family}
Let $S$ be an integral locally closed subvariety of $\g_{(m)}$. Any two
$k$-points of $S\cap\N$ are $G$-conjugate.
\end{theorem}

The proof uses the restriction description of Springer representations
in \cite[\S2.3]{Lusztig2009}. Fix a prime $\ell$ invertible in $k$.
If $y$ is nilpotent and $d=\dim\B_y$, the image of
\[
 H^{2d}(\B,\overline{\mathbf Q}_\ell)
 \longrightarrow H^{2d}(\B_y,\overline{\mathbf Q}_\ell)
\]
is an irreducible representation of the Weyl group, and its
isomorphism class determines $G\cdot y$. These restriction kernels are
submodules for one fixed action on the cohomology of $\B$. For a
family $S$ as in Theorem~\ref{thm:family},
formula~\eqref{eq:intro-dimension} gives a common dimension $d$
for the varieties $\B_x$, $x\in S$. We construct a single nonzero
linear functional on $H^{2d}(\B,\overline{\mathbf Q}_\ell)$ that
annihilates every restriction kernel. The annihilators belonging to
two nilpotent points are therefore irreducible submodules with
nonzero intersection, so they coincide.

To construct this functional, we take the Hilbert point of the whole
generic fibre of the incidence family over $S$ and then take its
closure in a relative Hilbert scheme. The universal family on this
closure supplies an effective cycle over every point of $S$.
Flatness makes all Euler characteristics of line-bundle twists
constant. Polarisation and generation of the rational cohomology of
$\B$ by divisor classes then make the associated linear functional
constant. Section~\ref{sec:family} proves this construction for a
general projective family. Section~\ref{sec:uniqueness} applies it to
Springer fibres, and Section~\ref{sec:existence} proves existence by
an explicit degeneration of an orbit.

\section{Flag varieties and cycle functionals}\label{sec:preliminaries}

All schemes are separated and of finite type over $k$, unless a base
field extension is specified. An integral scheme is reduced and
irreducible. Put $F=\overline{\mathbf Q}_\ell$.
We use \'etale cohomology with these
coefficients; $F(j)$ denotes the $j$th Tate twist. We give the Tate
factor the trivial Weyl group action. Nilpotent thickenings induce
isomorphisms on \'etale cohomology, so a closed subscheme and its
reduced support have the same cohomology groups.

\subsection{Orbit dimension and Springer fibres}

The stabiliser scheme
\[
 I=\{(g,x)\in G\times\g:g\cdot x=x\}\longrightarrow\g
\]
has the identity section $x\mapsto(1,x)$. The dimension of a group
scheme over a field equals its local dimension at the identity
\cite[Tag~045X]{Stacks}. Upper semicontinuity of local fibre
dimension, pulled back along this section, shows that
$x\mapsto\dim C_G(x)$ is upper semicontinuous
\cite[Tag~02FZ]{Stacks}. The fibres of the orbit morphism
$G\to G\cdot x$ are translates of $C_G(x)$, and the dimension formula
gives
\begin{equation}\label{eq:orbit-dimension}
 \dim(G\cdot x)=\dim G-\dim C_G(x).
\end{equation}
Consequently the sets in \eqref{eq:stratum} are locally closed.

\begin{theorem}[Holt--Spaltenstein]\label{thm:HS}
The nilpotent cone $\N$ has finitely many $G$-orbits. For every
$x\in\g$, the variety $\B_x$ is nonempty and
\begin{equation}\label{eq:HS}
 2\dim\B_x=\dim C_G(x)-\rank G.
\end{equation}
\end{theorem}

These are Theorems~1 and~2 of \cite{HoltSpaltenstein1985}.
Dimension and cohomology
of $\B_x$ will also be used for its natural incidence scheme
structure.

Let $W$ be the Weyl group of $G$. Fix the action of $W$ on
$H^i(\B,F)$ described in \cite[\S2.3]{Lusztig2009}: it is obtained
from the Grothendieck complex for the group by taking its stalk at
the identity. This specifies an action on the ambient flag
cohomology independently of any $x\in\g$.

\begin{theorem}[Springer restriction images]\label{thm:Springer}
Let $y\in\N$ and set $d=\dim\B_y$. The restriction map
\begin{equation}\label{eq:restriction}
 \varphi_y:H^{2d}(\B,F(d))\longrightarrow H^{2d}(\B_y,F(d))
\end{equation}
has a $W$-stable kernel, and its image is an irreducible $W$-module.
The isomorphism class of this image determines the nilpotent orbit
$G\cdot y$.
\end{theorem}

This is the Lie algebra statement in \cite[\S2.3]{Lusztig2009}.
The treatment of general connected reductive groups is given in
\S2.2 of that paper. Its cohomological degree is
$2\dim\B-\dim(G\cdot y)$, equal to $2d$ by
\eqref{eq:orbit-dimension}, \eqref{eq:HS}, and
$2\dim\B=\dim G-\rank G$.

\subsection{Divisor classes}

For a line bundle $L$ on a smooth variety, write
$c_1(L)\in H^2(-,F(1))$ for its first Chern class.
We write $\CH^d$ for the Chow group of codimension-$d$ cycles
modulo rational equivalence.

\begin{lemma}\label{lem:divisors}
For every integer $d\geq0$, the vector space $H^{2d}(\B,F(d))$ is
spanned by the products
\[
 c_1(L_1)\cdots c_1(L_d),
\]
where $L_1,\ldots,L_d$ are line bundles on $\B$.
For $d=0$, the product is $1$.
\end{lemma}

\begin{proof}
The flag variety of $G$ is isomorphic to the flag variety of the
simply connected cover of its derived group. For this flag variety,
the characteristic homomorphism from the symmetric algebra of the
character lattice to its rational Chow ring is surjective. Indeed,
\cite[Lemma~13.7(1),(3) and Corollary~13.9]{CPZ2013} apply to Chow theory
in arbitrary characteristic after the torsion index is inverted;
it is invertible over $\mathbf Q$. Characters map to first Chern
classes of line bundles. Thus $\CH^*(\B)\otimes_{\mathbf Z}\mathbf Q$
is generated in degree one.

Order the Schubert cells $C_1,\ldots,C_r$ so that
$Z_i=\bigcup_{j\leq i}C_j$ is closed, with $Z_0=\varnothing$
and $Z_r=\B$. Put $e_i=\operatorname{codim}_{\B}C_i$.
For a closed subset $Z$, write $H_Z^*$ for cohomology with
supports in $Z$. The localisation sequence for
$Z_{i-1}\subset Z_i\subset\B$ has the terms
\[
 H^q_{Z_{i-1}}(\B,F)\longrightarrow H^q_{Z_i}(\B,F)
 \longrightarrow H^q_{C_i}(\B\setminus Z_{i-1},F).
\]
The cell $C_i$ is smooth and closed in the smooth variety
$\B\setminus Z_{i-1}$. Purity identifies the last group with
$H^{q-2e_i}(C_i,F(-e_i))$, which is zero unless $q=2e_i$,
when it is $F(-e_i)$. After twisting by $F(e_i)$, the cycle
class of $\overline{C_i}$ maps to $1$. Induction in the localisation sequence shows
that odd cohomology with these supports vanishes and that the
classes of the cell closures form a basis in the corresponding
even degrees. The Chow localisation sequence shows that the
same closures generate the Chow groups. Their cohomological
independence then proves that, in codimension $d$, the cycle
map is an isomorphism
\[
 \CH^d(\B)\otimes_{\mathbf Z}F
 \xrightarrow{\ \sim\ }H^{2d}(\B,F(d)).
\]
Purity and the compatibility of these cycle classes are recalled
in \cite[\S\S16,23]{Milne2013}. Compatibility with products and
first Chern classes gives the assertion. For $d=0$, connectedness of $\B$
gives $H^0(\B,F)=F\cdot1$.
\end{proof}

\subsection{Evaluation on an effective cycle}

Let $C$ be a proper integral $k$-variety of dimension $d$. There is
a canonical map
\[
 \int_C:H^{2d}(C,F(d))\longrightarrow F.
\]
To describe it, choose a dense smooth open subvariety $U\subset C$
and give $C\setminus U$ its reduced structure. The latter has
dimension at most $d-1$, so its cohomology in degrees $2d-1$ and
$2d$ vanishes. The localisation sequence and properness of $C$
give an isomorphism
\[
 H_c^{2d}(U,F(d))\xrightarrow{\ \sim\ }H^{2d}(C,F(d)).
\]
Compose its inverse with the trace map of the smooth connected
variety $U$. Trace is compatible with passing to a smaller dense
open subvariety, so taking the intersection of two choices of $U$
shows that the resulting map is independent of the choice.
These are the compact-support and trace constructions of
\cite[\S\S18,24]{Milne2013}.

Suppose that $Y$ is smooth and projective and that $Z\subset Y$
is a nonempty closed subscheme of dimension $d$. Let $C_j$ be
its reduced irreducible components of dimension $d$, with generic
points $\eta_j$. Its highest-dimensional fundamental cycle is
\begin{equation}\label{eq:fundamental-cycle}
 [Z]_d=\sum_j n_j[C_j],\qquad
 n_j=\length_{\mathcal O_{Z,\eta_j}}(\mathcal O_{Z,\eta_j}).
\end{equation}
The local ring at $\eta_j$
is Artinian, so each $n_j$ is a finite positive integer.
Define
\begin{equation}\label{eq:cycle-functional}
 a_Z(v)=\sum_jn_j\int_{C_j}v|_{C_j},
 \qquad v\in H^{2d}(Y,F(d)).
\end{equation}
If $v$ restricts to zero on $Z$, it restricts to zero on each $C_j$,
and hence $a_Z(v)=0$.

Compatibility of the cycle map with Chern classes and degree gives
\begin{equation}\label{eq:degree-evaluation}
 a_Z(c_1(L)^d)=\deg\bigl(c_1(L)^d\cap[Z]_d\bigr)
\end{equation}
for every line bundle $L$ on $Y$; see \cite[\S\S23--24]{Milne2013}.
For a coherent sheaf $\mathcal F$ on $Z$, write
$\chi(Z,\mathcal F)=\sum_i(-1)^i\dim_k H^i(Z,\mathcal F)$.
When $L$ is ample, the number in \eqref{eq:degree-evaluation}
divided by $d!$ is the leading
coefficient of the polynomial
$a\mapsto\chi(Z,L^{\otimes a}|_Z)$.
The leading coefficient is computed on the
highest-dimensional cycle: additivity of the Hilbert polynomial
reduces it to the components $C_j$, with the generic lengths $n_j$;
sheaves with smaller-dimensional support contribute terms of
degree less than $d$. On an integral component the coefficient is
the degree of the ample line bundle divided by $d!$, as follows
by successive hyperplane sections after taking a very ample power.
These Hilbert-polynomial facts also apply over a field extension
of $k$ \cite[\S1]{Hartshorne1966}; the generic-length formula is
also given in \cite[Tag~0BEL]{Stacks}. For $d=0$, both
\eqref{eq:degree-evaluation} and the Hilbert polynomial give the
length of $Z$.

\section{A common functional for a projective family}\label{sec:family}

\begin{proposition}\label{prop:common}
Let $Y$ be a smooth projective $k$-variety, let $S$ be an integral
$k$-variety, and let $\mathscr X\subset Y\times S$ be a closed
subscheme. Suppose that every geometric fibre of $\mathscr X\to S$
is nonempty and has dimension $d$. Suppose also that
\[
 V=H^{2d}(Y,F(d))
\]
is spanned by products of $d$ first Chern classes of line bundles
on $Y$, with the empty product $1$ when $d=0$.
Write $V^*=\operatorname{Hom}_F(V,F)$ for its dual. There is a nonzero
$\alpha\in V^*$ such that, for every $s\in S(k)$,
\begin{equation}\label{eq:common-annihilator}
 \alpha\bigl(\ker(V\longrightarrow
 H^{2d}(\mathscr X_s,F(d)))\bigr)=0.
\end{equation}
\end{proposition}

\begin{proof}
Fix a very ample line bundle $A$ on $Y$. Let $\eta$ be the generic
point of $S$ and let $K=k(S)$. The closed subscheme
$\mathscr X_\eta\subset Y_K$ has a Hilbert polynomial $P$ with
respect to $A_K$. Since its dimension is $d$, this polynomial has
degree $d$ and positive leading coefficient $D/d!$, where $D$ is
a positive integer. For $d=0$, this means $P=D>0$.

Consider
\[
 \mathcal H=\Hilb^P(\mathscr X/S).
\]
The Hilbert scheme theorem gives its universal flat family and
its projectivity over $S$ \cite[Theorem~1.11]{Hartshorne1966}.
More explicitly, the closed immersion
$\mathscr X\hookrightarrow Y\times S$ gives a closed immersion
\[
 \mathcal H\hookrightarrow S\times\Hilb^P(Y)
\]
\cite[Tag~0DPF]{Stacks}, and $\Hilb^P(Y)$ is projective over $k$.
The whole scheme $\mathscr X_\eta$, viewed as a subscheme of itself,
defines a $K$-point $q$ of $\mathcal H$ over $\eta$. Let $T$ be
the reduced closure of this point in $\mathcal H$. Then $T$ is
integral and projective over $S$. Its image in $S$ is closed and
contains $\eta$; since $S$ is irreducible, the morphism $T\to S$
is surjective.

Pulling back the universal family gives a closed subscheme
\begin{equation}\label{eq:universal-family}
 \mathscr Z\subset\mathscr X\times_S T\subset Y\times T
\end{equation}
that is flat and projective over $T$, with Hilbert polynomial $P$
on every fibre. For each $s\in S(k)$, the nonempty finite-type
$k$-scheme $T_s$ has a closed point $t$ with residue field $k$.
For such a point, \eqref{eq:universal-family} gives
$\mathscr Z_t\subset\mathscr X_s$. Every $\mathscr Z_t$ has
dimension $d$ and degree $D$ with respect to $A$.

For each $t\in T(k)$, let $\alpha_t=a_{\mathscr Z_t}\in V^*$
be the functional of \eqref{eq:cycle-functional}. We show that
$\alpha_t$ is independent of $t$. Let $L$ be a line bundle on
$Y$, and let $a$ be an integer. The sheaf
\[
 \mathcal O_{\mathscr Z}\otimes
 \operatorname{pr}_Y^*L^{\otimes a}
\]
on $\mathscr Z$, where $\operatorname{pr}_Y:Y\times T\to Y$
is the projection, is flat over $T$: locally it is an invertible
twist of the $T$-flat structure sheaf. It is also finitely
presented. The Euler-characteristic theorem for proper flat
families \cite[Tag~0B9T]{Stacks} therefore makes
\begin{equation}\label{eq:euler-constant}
 \chi(\mathscr Z_t,L^{\otimes a}|_{\mathscr Z_t})
\end{equation}
locally constant on $T$. Since $T$ is connected, this number is
constant, for each fixed $L$ and $a$.

If $L$ is ample, equality of \eqref{eq:euler-constant} for all
integers $a$ gives equality of the Hilbert polynomials for $L$.
Taking their leading coefficients and using
\eqref{eq:degree-evaluation} shows that the following value is
independent of $t$:
\begin{equation}\label{eq:powers-constant}
 \alpha_t(c_1(L)^d).
\end{equation}

Assume first that $d>0$. If $L_1,\ldots,L_d$ are ample and
$D_i=c_1(L_i)$, the polarisation identity in the cohomology ring is
\begin{equation}\label{eq:polarisation}
 d!D_1\cdots D_d
 =\sum_{I\subset\{1,\ldots,d\}}(-1)^{d-|I|}
       \left(\sum_{i\in I}D_i\right)^d.
\end{equation}
Indeed, a monomial involving only a proper subset $J$ of the
variables has total coefficient proportional to
$\sum_{I\supset J}(-1)^{d-|I|}=0$. A monomial of degree $d$
involving all $d$ variables is $D_1\cdots D_d$, with coefficient
$d!$. For nonempty $I$, the sum $\sum_{i\in I}D_i$ is the first
Chern class of the ample line bundle $\bigotimes_{i\in I}L_i$;
the empty summand is zero. Applying \eqref{eq:powers-constant}
to \eqref{eq:polarisation}, and dividing by $d!$ in the
characteristic-zero field $F$, proves constancy on products of
$d$ ample divisor classes.

For an arbitrary line bundle $M$, choose $n>0$ sufficiently large
that $M\otimes A^{\otimes n}$ is ample. Then
\[
 c_1(M)=c_1(M\otimes A^{\otimes n})-c_1(A^{\otimes n})
\]
is a difference of ample divisor classes. Expanding a product of
$d$ such differences proves constancy of $\alpha_t$ on every
product of $d$ divisor classes. The spanning hypothesis now
proves constancy on $V$. If $d=0$, the spanning hypothesis gives
$V=F\cdot1$, and $\alpha_t(1)=\length(\mathscr Z_t)=D$ gives
the same conclusion directly.

Write $\alpha$ for this common functional. Its value on
$c_1(A)^d$ is $D>0$, with $c_1(A)^0=1$, so $\alpha\ne0$ in
$V^*$. Finally, fix $s\in S(k)$ and choose $t\in T_s(k)$.
Each component used in $[\mathscr Z_t]_d$ is contained in
$\mathscr X_s$. A class whose restriction to $\mathscr X_s$
is zero therefore restricts to zero on each such component.
Formula~\eqref{eq:cycle-functional} gives
\eqref{eq:common-annihilator}.
\end{proof}

\section{Uniqueness of the nilpotent orbit}\label{sec:uniqueness}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
The Borel Lie algebras form a vector subbundle of the trivial
bundle $\g\times\B$. Fix a Borel subgroup $B_0$ and identify
$G/B_0$ with $\B$ by $gB_0\mapsto gB_0g^{-1}$. The subbundle is
$G\times^{B_0}\Lie B_0$, embedded by
$[g,b]\mapsto(g\cdot b,gB_0)$. On $\B\times S$,
the image of the tautological element of $\g$ in the quotient
by this subbundle is a section. Its zero scheme is the closed
incidence scheme
\[
 \mathscr X=\{(B,x)\in\B\times S:x\in\Lie B\}.
\]
The projection $\mathscr X\to S$ is projective and its fibre
over $x$ has reduced support $\B_x$.

By \eqref{eq:orbit-dimension} and Theorem~\ref{thm:HS}, every
geometric fibre is nonempty of dimension
\begin{equation}\label{eq:fibre-dimension}
 d=\frac{\dim G-m-\rank G}{2}.
\end{equation}
The stratum $\g_{(m)}$ is the locus where the fibres of the
stabiliser scheme have dimension $\dim G-m$, and fibre dimension
is preserved by field extension. Applying Theorem~\ref{thm:HS}
over algebraically closed residue fields proves the same formula
at every geometric point of $S$. Lemma~\ref{lem:divisors} and
Proposition~\ref{prop:common}, with $Y=\B$, give a nonzero
\[
 \alpha\in V^*,\qquad V=H^{2d}(\B,F(d)),
\]
that annihilates the kernel of restriction to every $\B_x$,
$x\in S(k)$.

For a nilpotent $y\in S(k)$, put
\[
 E_y=\Ann(\ker\varphi_y)
 =\{\lambda\in V^*:\lambda(v)=0\text{ for all }v\in\ker\varphi_y\}.
\]
Equip $V^*$ with the contragredient action
$(w\lambda)(v)=\lambda(w^{-1}v)$. Theorem~\ref{thm:Springer}
makes $\ker\varphi_y$ a $W$-submodule, so $E_y$ is a
$W$-submodule of this fixed $V^*$. Factoring a linear functional
through the quotient gives natural $W$-isomorphisms
\[
 E_y\simeq(V/\ker\varphi_y)^*\simeq(\im\varphi_y)^*.
\]
It follows from Theorem~\ref{thm:Springer} that $E_y$ is
irreducible. The functional constructed above belongs to $E_y$.

If $y,z\in S(k)\cap\N(k)$, then
$0\ne\alpha\in E_y\cap E_z$. The intersection is a submodule
of each irreducible module, hence
\[
 E_y=E_y\cap E_z=E_z.
\]
Taking duals shows that $\im\varphi_y$ and $\im\varphi_z$
are isomorphic $W$-modules. The injectivity of the nilpotent
orbit label in Theorem~\ref{thm:Springer} gives
$G\cdot y=G\cdot z$.
\end{proof}

\section{Existence in a sheet}\label{sec:existence}

\begin{lemma}\label{lem:invariance}
Every stabiliser sheet is stable under $G$ and under multiplication
by nonzero scalars.
\end{lemma}

\begin{proof}
For $a\in k^*$, the equations defining $C_G(ax)$ and $C_G(x)$
are identical. Thus the connected group $G\times\Gm$, where
$\Gm$ denotes the multiplicative group, acts on
$\g_{(m)}$ by $(g,a)\cdot x=a(g\cdot x)$.
Let $S$ be an irreducible component of $\g_{(m)}$. The product
$(G\times\Gm)\times S$ is irreducible, so the closure of its
image in $\g_{(m)}$ is irreducible. This image contains $S$
by the identity element. Maximality of the irreducible component
$S$ makes that closure equal to $S$. The action therefore
preserves $S$.
\end{proof}

\begin{proposition}\label{prop:existence}
Every stabiliser sheet contains a nilpotent $G$-orbit.
\end{proposition}

\begin{proof}
Let $S$ be a sheet in $\g_{(m)}$ and choose $x\in S(k)$. Let
$\mathscr D$ be the reduced closure in $\g\times\A^1$ of
\[
 \{(t(g\cdot x),t):g\in G,\ t\in k^*\}.
\]
It is integral, because the displayed set is the image of the
irreducible variety $G\times\Gm$. The automorphism
$(u,t)\mapsto(t^{-1}u,t)$ of $\g\times\Gm$ identifies
$\mathscr D|_{\Gm}$ with
$\overline{G\cdot x}\times\Gm$. In particular,
\begin{equation}\label{eq:degeneration-dimension}
 \dim\mathscr D=m+1.
\end{equation}

The curve $t\mapsto(tx,t)$ shows that $(0,0)\in\mathscr D$.
In the finitely generated domain $R=k[\mathscr D]$, the
coordinate $t$ is therefore a nonunit, and it is nonzero since
$\mathscr D$ contains points over $\Gm$. If $\mathfrak p$ is
a minimal prime over $(t)$, the principal ideal theorem gives
$\height\mathfrak p\leq1$. The only height-zero prime in the
domain $R$ is $(0)$, which does not contain $t$; hence
$\height\mathfrak p=1$. The dimension formula for a finitely
generated domain over a field gives
\[
 \dim(R/\mathfrak p)=\dim R-\height\mathfrak p=m.
\]
Thus the nonempty zero fibre $\mathscr D_0$ has every
irreducible component of dimension $m$. The commutative-algebra
facts used here are recorded in
\cite[Tags~00KV, 00P0, 00P1]{Stacks}.

Choose a closed embedding $\rho:G\hookrightarrow\GL(U)$, with
differential $d\rho:\g\to\operatorname{End}(U)$, and write
$n=\dim U$. Define polynomial functions $b_i$ on $\g$
by
\[
 \det(\lambda\operatorname{id}_U-d\rho(u))
   =\lambda^n+b_1(u)\lambda^{n-1}+\cdots+b_n(u).
\]
Each $b_i$ is homogeneous of degree $i$ and invariant under $G$.
On the dense set defining $\mathscr D$ it follows that
\[
 b_i(u)=t^ib_i(x)\qquad(1\leq i\leq n).
\]
Both sides are regular functions on the reduced integral
scheme $\mathscr D$, so the identities hold everywhere.
For every point $(u,0)$ of the zero fibre, all $b_i(u)$ vanish.
The characteristic polynomial of $d\rho(u)$ is therefore
$\lambda^n$, and the Cayley--Hamilton theorem makes $d\rho(u)$
nilpotent. Thus the reduced support of $\mathscr D_0$, viewed
in $\g$, is contained in $\N$.

This support is $G$-stable. By Theorem~\ref{thm:HS}, it is a
finite union of nilpotent $G$-orbits. The dimension of a finite
union of locally closed subsets is the maximum of their
dimensions. Since $\dim\mathscr D_0=m$, one of these orbits
has dimension $m$; choose a point $y$ on it.

Lemma~\ref{lem:invariance} puts every nonzero-parameter point
of the defining set in $S\times\Gm$. Hence
$\mathscr D\subset\overline S\times\A^1$, and $y\in\overline S$.
Its orbit dimension is $m$, so $y\in\g_{(m)}$. The component
$S$ is closed in $\g_{(m)}$, which gives
\[
 \overline S\cap\g_{(m)}=S.
\]
Consequently $y\in S$, and $G$-stability gives
$G\cdot y\subset S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:existence} supplies a nilpotent orbit in
each stabiliser sheet. A sheet is an integral locally closed
subvariety of some $\g_{(m)}$, so Theorem~\ref{thm:family}
makes this orbit unique.
\end{proof}

\clearpage
\endgroup

\clearpage
\part{The Grunewald--O'Halloran conjecture (1993)}
\begingroup
\CollectedLocalContents{go}
\setlist{itemsep=3pt,topsep=5pt}
\lstset{language=Python,basicstyle=\ttfamily\scriptsize,
  columns=fullflexible,keepspaces=true,breaklines=true,
  breakatwhitespace=false,breakindent=1.2em,
  showstringspaces=false,upquote=true,tabsize=4,
  aboveskip=8pt,belowskip=8pt}
\section{Introduction}\label{sec:introduction}

Fix a complex vector space $V$ of dimension $n\geq2$. The Jacobi identity
defines an algebraic variety $\LL_n$ inside
$\Hom(\Lambda^2V,V)$. The group $\GL(V)$ acts by change of basis, and
its orbits are the isomorphism classes of Lie algebra structures on
$V$. A bracket $\lambda$ degenerates to a bracket $\nu$ when
$\nu$ belongs to the Zariski closure of the orbit of $\lambda$.
A degeneration is proper when the two brackets are not isomorphic.
A bracket is rigid if its orbit is open in $\LL_n$.

Vergne's work on the cohomology and varieties of nilpotent Lie
algebras established the importance of filtrations in this geometry
\cite{Vergne1970}. Two ambient spaces arise naturally: the variety
$\LL_n$ of all Lie brackets and its closed subvariety $\NN_n$ of
nilpotent brackets. An orbit may have different local behaviour in
these spaces. Carles showed that a rigid nilpotent Lie algebra
must be characteristically nilpotent, meaning that all its
derivations are nilpotent, and that all its ideals of codimension
one must have the same property \cite[Corollary 4.4]{Carles1984}.

Grunewald and O'Halloran formulated the following conjecture in
1993 \cite{GO1993}; its orbit-closure formulation is stated explicitly
in \cite{HT2016}:
\begin{quote}
Every complex nilpotent Lie algebra of dimension at least two is
a proper degeneration of another Lie algebra of the same dimension.
\end{quote}
The source in this statement ranges over all complex Lie algebras
of the prescribed dimension. An algebraic one-parameter family with special fibre $\mu$
gives a proper degeneration to $\mu$ if all its nonzero fibres
have one common isomorphism type different from $\mu$.
The constancy of that isomorphism type is an additional
requirement on a nontrivial deformation.

Herrera-Granada and Tirao proved the conjecture for nilpotent Lie
algebras admitting a nonzero semisimple derivation and for dimensions
from two through seven \cite[Theorems 1 and 2]{HT2016}. Their
construction uses a derivation of an ideal of codimension one,
together with a compatibility condition that identifies the
nonzero fibres. They also proved the conjecture for eight-dimensional
filiform Lie algebras \cite{HT2014}. Degenerations to
nine-dimensional filiform Lie algebras were subsequently studied
by Herrera-Granada, M\'arquez and Vera \cite{HMV2022}.
In a related direction, Tirao and Vera proved nonrigidity in the
varieties of filiform Lie algebras of dimensions nine, ten and eleven
\cite{TV2019}.

Herrera-Granada, Tirao and Vera studied a thirteen-dimensional
filiform algebra from the family of Burde, Eick and de Graaf.
They proved that all its ideals of codimension one are
characteristically nilpotent and constructed a nontrivial
filiform deformation \cite{HTV2020}. To exclude every possible source of a
degeneration, one needs information about all local deformation
directions and the components of the full variety.
Versal deformation theory provides local equations for this
purpose; see Fialowski--Fuchs \cite{FF1999} and
Carles--Petit \cite{CP2009}. Here we construct the required local
coordinates directly from the Jacobi equations.

Millionshchikov classified positive filtered deformations of the
truncated positive Witt algebra in dimensions at least sixteen
\cite[Theorem 7.10]{Millionshchikov2006}. Their isomorphism
classes are described by five parameters modulo a one-dimensional
scaling action, with weights $n-11,\ldots,n-7$.
Burde, Eick and de Graaf introduced a rational filiform family
$f_n$, for $n\geq13$, in their study of faithful representations
\cite[Section 5]{BEDG2009}. We use $f_{20}$ as a base point and
write out its structure constants and four positive deformation
directions below.

We prove that the Zariski closure of the saturation of this
four-parameter family is an
irreducible component of the full variety $\LL_{20}$. We bound
the local dimension using the complete adjoint deformation complex. It has eight cohomology directions at the
chosen base point. After setting the four positive parameters to
zero, a finite cyclic symmetry identifies thirteen weighted
initial equations. Three explicit nonzero minors over
$\mathbf F_{101}$ show that the resulting transverse fibre has length
at most $26$. The four-parameter family attains the resulting
local dimension bound.

\begin{theorem}\label{thm:intro}
The variety $\LL_{20}$ has an irreducible component $\calC$ of
dimension $382$ contained in $\NN_{20}$, with maximum orbit
dimension $378$. There is an explicitly specified complex
filiform Lie algebra in $\calC$ that is not a proper degeneration
of any twenty-dimensional complex Lie algebra.
\end{theorem}

The explicit bracket is obtained by choosing the four parameters
\[
e,\qquad e^{\sqrt2},\qquad e^{\sqrt3},\qquad e^{\sqrt5}.
\]
Their algebraic independence follows from the
Lindemann--Weierstrass theorem. It places the chosen bracket outside
the intersections with the other components and in the locus of
maximum orbit dimension. Every possible orbit closure containing
this bracket must then lie in $\calC$, where a proper degeneration
would contradict maximality of the orbit dimension.

Neretin asked for components consisting entirely of nilpotent
brackets in all sufficiently large dimensions
\cite[Section 5(1)]{Neretin2019}. The component in
Theorem~\ref{thm:intro} provides an explicit instance in dimension
twenty. Its orbits all have positive codimension, equal to four
on the maximum-dimensional locus.

The proof is computationally assisted. All finite calculations
take place over $\QQ$ or a specified finite field. The structure
constants determine the cohomology representatives, the local
corrections and the thirteen initial equations by stated finite
algorithms. Appendix~\ref{app:code} gives the complete SageMath
implementation. Appendix~\ref{app:modular} gives the small
coefficient data and nonzero minors used in the dimension bound.

\section{The explicit family}\label{sec:family}

An $n$-dimensional nilpotent Lie algebra is filiform if its
nilpotency class is $n-1$.
Let $V=\CC^{20}$, with basis $e_1,\ldots,e_{20}$.
An alternating map is specified by its values on $e_i,e_j$ for
$i<j$; its reversed values have the opposite sign.
Define a rational alternating map $\mu$ by
\begin{equation}\label{eq:chain}
 \mu(e_1,e_i)=e_{i+1}\quad(2\leq i\leq19),
 \qquad \mu(e_1,e_{20})=0.
\end{equation}
For $2\leq i<j\leq20$, the coefficient of $e_r$ in
$\mu(e_i,e_j)$ is
\begin{equation}\label{eq:bracket}
 \sum_{\ell=0}^{\lfloor(j-i-1)/2\rfloor}
 (-1)^\ell\binom{j-i-\ell-1}{\ell}
 \alpha_{i+\ell,r-j+i+2\ell+1}.
\end{equation}
The nonzero parameters are
\begin{equation}\label{eq:alpha}
 \alpha_{\ell,2\ell+1}
 =\frac{3}{\binom{\ell}{2}\binom{2\ell-1}{\ell-1}}
 \quad(2\leq\ell\leq9),\qquad
 \alpha_{3,16}=1,\quad
 \alpha_{4,18}=\frac{19}{42},\quad
 \alpha_{5,20}=\frac{44369}{282744}.
\end{equation}
Every parameter not listed in \eqref{eq:alpha} is zero.
These are the structure constants of $f_{20}$ in
\cite[Section 5]{BEDG2009}.

Define $P_{10},P_{11},P_{12},P_{13}\in\Hom(\Lambda^2V,V)$
by Table~\ref{tab:positive}. Each row specifies a value
$P_s(e_i,e_j)=c e_r$; every unlisted value with $i<j$ is zero.
For $p=(p_{10},p_{11},p_{12},p_{13})\in\Aff^4=\CC^4$ put
\begin{equation}\label{eq:family}
 \mu_p=\mu+\sum_{s=10}^{13}p_sP_s.
\end{equation}
\begin{table}[ht]
\centering\small
\begin{tabular}{cccr@{\qquad}cccr}
\toprule
$s$&$(i,j)$&$r$&$c$&$s$&$(i,j)$&$r$&$c$\\
\midrule
10&(2,5)&17&$1$&11&(2,5)&18&$1$\\
10&(2,6)&18&$2$&11&(2,6)&19&$2$\\
10&(2,7)&19&$3625/1428$&11&(2,7)&20&$2710/1071$\\
10&(2,8)&20&$1245/476$&11&(3,4)&18&$-1$\\
10&(3,4)&17&$-1$&11&(3,5)&19&$-1$\\
10&(3,5)&18&$-1$&11&(3,6)&20&$-568/1071$\\
10&(3,6)&19&$-769/1428$&11&(4,5)&20&$-503/1071$\\
10&(3,7)&20&$-55/714$&12&(2,5)&19&$1$\\
10&(4,5)&19&$-659/1428$&12&(2,6)&20&$2$\\
10&(4,6)&20&$-659/1428$&12&(3,4)&19&$-1$\\
&&&&12&(3,5)&20&$-1$\\
&&&&13&(2,5)&20&$1$\\
&&&&13&(3,4)&20&$-1$\\
\bottomrule
\end{tabular}
\caption{The four positive directions.}\label{tab:positive}
\end{table}

For alternating maps $a,b$, define the trilinear alternating map
\begin{equation}\label{eq:bilinearJacobi}
 K(a,b)(v_1,v_2,v_3)
 =a(v_1,b(v_2,v_3))+a(v_2,b(v_3,v_1))
   +a(v_3,b(v_1,v_2)),
\end{equation}
and write $J(a)=K(a,a)$.
For a cochain coordinate $(i,j;r)$ define its Witt weight
to be $r-i-j$.

For a Lie bracket $\nu$, let $\Der(\nu)$ be the vector space
of linear maps $A:V\to V$ satisfying
\[
 A\nu(v,w)=\nu(Av,w)+\nu(v,Aw)\qquad(v,w\in V).
\]
An inner derivation has the form $\ad(v)(w)=\nu(v,w)$.

\begin{lemma}\label{lem:family}
Every $\mu_p$ is a filiform Lie bracket. Its centre is
$\CC e_{20}$, and $\dim\Der(\mu_p)\geq22$.
\end{lemma}
\begin{proof}
Substitution of \eqref{eq:chain}--\eqref{eq:alpha} and
Table~\ref{tab:positive} into \eqref{eq:bilinearJacobi} gives
\begin{equation}\label{eq:jacobicheck}
 J(\mu)=0,\qquad K(\mu,P_s)+K(P_s,\mu)=0
 \quad(10\leq s\leq13).
\end{equation}
These finite rational identities are also verified by the
\texttt{bracket}, \texttt{jacobi\_pair} and \texttt{main}
routines of Appendix~\ref{app:code}, on every triple
$1\leq i<j<k\leq20$ and every output index.
For $J(\mu)=0$ the construction is additionally established in
\cite[Proposition 5.2]{BEDG2009}.
The maps $P_s$ have pure weight $s$.
Every term in $K(P_s,P_t)$ has output index $i+j+k+s+t>20$
on a triple of distinct positive indices, so it vanishes.
Expanding $J(\mu_p)$ using bilinearity proves the Jacobi identity
for every parameter.

Every nonzero value in \eqref{eq:family} has output index at least
the sum of its input indices. If
$\gamma_1(V)=V$ and $\gamma_{k+1}(V)=[V,\gamma_k(V)]$, this bound and
\eqref{eq:chain} give
\[
 \gamma_k(V)=\langle e_{k+1},\ldots,e_{20}\rangle
 \quad(2\leq k\leq19),\qquad \gamma_{20}(V)=0.
\]
Indeed, the bound gives each inclusion from left to right, and
bracketing the displayed basis elements with $e_1$ gives the
reverse inclusion inductively. Thus the nilpotency class is
nineteen.

If $v$ is central, $[v,e_1]=0$ first gives
$v\in\langle e_1,e_{20}\rangle$, and $[v,e_2]=0$ then removes
the $e_1$ coefficient. Conversely, $e_{20}$ is central by
the bound on output indices. Thus the centre has dimension one,
and the inner derivations have dimension nineteen.
For $s=16,17,18$, define
\[
 D_s(e_i)=
 \begin{cases}
 e_{i+s},&2\leq i\leq20-s,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The derivation equation on a pair containing $e_1$ follows
from \eqref{eq:chain}, including its terminal zero value.
On a pair $e_i,e_j$ with $i,j\geq2$ and $i\ne j$, the left
side vanishes because $i+j\geq5$ and $D_s$ vanishes on
$e_5,\ldots,e_{20}$. Each term on the right has output
index at least $i+j+s\geq21$, so it also vanishes.

If a linear combination of $D_{16},D_{17},D_{18}$ equals
$\ad(v)$, evaluation at $e_1$ places
$v$ in $\langle e_1,e_{20}\rangle$. Evaluation at $e_2$
and comparison of the $e_3$ coefficient remove its $e_1$
coefficient. Comparison of $e_{18},e_{19},e_{20}$ then
makes the three coefficients of the linear combination zero.
These three derivations are therefore independent modulo
inner derivations.
\end{proof}

\begin{theorem}\label{thm:explicit}
Let
\begin{equation}\label{eq:explicit}
 \mu_*=\mu+eP_{10}+e^{\sqrt2}P_{11}
                 +e^{\sqrt3}P_{12}+e^{\sqrt5}P_{13}.
\end{equation}
If $\lambda\in\LL_{20}$ and
$\mu_*\in\overline{\GL(V)\cdot\lambda}$, then $\lambda$
is isomorphic to $\mu_*$. The closure
\[
 \calC=\overline{\{g\cdot\mu_p:g\in\GL(V),\ p\in\Aff^4\}}
\]
is an irreducible component of $\LL_{20}$ of dimension $382$.
It is contained in $\NN_{20}$, and its maximum orbit dimension
is $378$.
\end{theorem}

\section{The complete deformation complex}\label{sec:complex}

Set $C^k=\Hom(\Lambda^kV,V)$.
The change-of-basis action is
\[
 (g\cdot c)(v,w)=g\,c(g^{-1}v,g^{-1}w).
\]
Its differential at $\mu$ and the differential of the Jacobi
map are
\begin{align}
 d_1(A)(v,w)&=A\mu(v,w)-\mu(Av,w)-\mu(v,Aw),\label{eq:d1}\\
 d_2(c)&=K(\mu,c)+K(c,\mu).\label{eq:d2}
\end{align}
Thus $\ker d_1=\Der(\mu)$ and $d_2d_1=0$.
Write $B=\im d_1$ and $H^2=\ker d_2/B$.
The dimensions of $C^1,C^2,C^3$ are $400,3800,22800$.

We specify four further cochains $H_0,\ldots,H_3$ by an
exact row-reduction procedure. This gives their complete
definition from \eqref{eq:chain}--\eqref{eq:alpha}.
All row reductions in this paragraph are over $\QQ$.
Split the coordinates of $C^2$ by $r-i-j$ modulo nine.
Within a block order them by $(r-i-j,i,j,r)$.
Form the matrix of $d_2$ with these columns, and put it in
reduced row echelon form. Its free columns give the usual
kernel basis: a free coordinate is one, the other free
coordinates are zero, and the pivot coordinates are obtained
from the reduced equations.

Let $E_{ab}$ send $e_b$ to $e_a$ and every other basis vector to zero.
Project the rows representing all boundaries $d_1(E_{ab})$
to these free coordinates, and row-reduce that projected
matrix. For each nonpivot column of the projected boundary
matrix, take the corresponding kernel vector. Reduce these
vectors by the reduced row echelon basis of the full boundary
space, and row-reduce the resulting vectors once more.
This constructs a basis of $\ker d_2/B$ in each residue
block: the free-coordinate projection identifies $\ker d_2$
with a vector space, and the selected standard vectors
complement the boundary row space in that vector space.
Combine the resulting representatives and order them by their
minimum Witt weight and then by their first nonzero coordinate
in the chosen order.

\begin{lemma}\label{lem:ranks}
The procedure gives eight representatives, whose last four
are $P_{10},P_{11},P_{12},P_{13}$.
Denote the first four by $H_0,H_1,H_2,H_3$.
Their supports and the ranks of the complete complex are
as follows:
\[
\begin{array}{c|cccccccc}
 &H_0&H_1&H_2&H_3&P_{10}&P_{11}&P_{12}&P_{13}\\ \hline
\text{weights}&-3,6&-2,7&-2,7&-1,8&10&11&12&13\\
\text{nonzero coordinates}&98&42&57&28&10&7&4&2
\end{array}
\]
Moreover,
\begin{equation}\label{eq:ranks}
 \rank d_1=378,\qquad \rank d_2=3414,\qquad
 \dim\ker d_2=386,
\end{equation}
and
\begin{equation}\label{eq:familyrank}
 \dim\bigl(B+\langle P_{10},P_{11},P_{12},P_{13}\rangle\bigr)
 =382.
\end{equation}
Consequently
\[
 \ker d_2=B\oplus
 \langle H_0,H_1,H_2,H_3,P_{10},P_{11},P_{12},P_{13}\rangle.
\]
\end{lemma}
\begin{proof}
Equations \eqref{eq:d1} and \eqref{eq:d2} specify every matrix
entry. For example, if $c_{ij}^r$ are the coefficients of an
alternating map, then
\[
 J(c)_{ijk}^{r}
 =\sum_{a=1}^{20}
 \bigl(c_{jk}^{a}c_{ia}^{r}
       +c_{ki}^{a}c_{ja}^{r}
       +c_{ij}^{a}c_{ka}^{r}\bigr).
\]
Differentiating this formula constructs all rows of $d_2$.
The procedure above produces the stated representatives and
verifies $d_2H_i=0$ by rational substitution.

Table~\ref{tab:blocks} gives the full block
calculation. Zero rows of $d_2$ can be omitted.
For rank lower bounds reduce modulo the prime
$q=2147483647$; every denominator used is invertible modulo
$q$. Gaussian elimination gives a nonzero minor of each
displayed size. The combined boundary and cohomology
representatives have rank $386$ modulo $q$, and the boundary
and positive representatives have rank $382$ modulo $q$.
The boundary rank is $378$, also obtained by exact rational
elimination. Alternatively, its lower bound $378$ and the
twenty-two independent derivations of Lemma~\ref{lem:family}
give equality.

All $386$ independent boundary and cohomology vectors lie
in the exact kernel of $d_2$, so $\rank d_2\leq3800-386$.
The sum of the nine modular ranks is $3414$, giving the
opposite inequality. The rank assertions therefore hold
over $\QQ$, and hence over $\CC$. The sums with four and
eight representatives have upper bounds $378+4$ and
$378+8$, respectively, so their modular lower bounds give
the claimed direct sums. The routines
\texttt{canonical\_representatives},
\texttt{verify\_kernel}, and the block loop in
Appendix~\ref{app:code} perform exactly these operations.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
Residue&$\dim C^2$&Nonzero $d_2$ rows&
$\rank d_2$&$\dim B$&$\dim H^2$\\
\midrule
0&422&2185&379&43&0\\
1&422&2188&379&42&1\\
2&422&2201&379&42&1\\
3&422&2198&379&42&1\\
4&422&2202&379&42&1\\
5&422&2189&380&42&0\\
6&422&2170&379&42&1\\
7&423&2176&380&41&2\\
8&423&2171&380&42&1\\
\midrule
Total&3800&&3414&378&8\\
\bottomrule
\end{tabular}
\caption{The complete complex split by Witt weight modulo nine.}
\label{tab:blocks}
\end{table}

\section{Local equations and their initial forms}\label{sec:local}

Let $X$ be the affine scheme defined by the coordinates of
$J$ in $C^2$; thus $\LL_{20}=X_{\mathrm{red}}$.
Put
\[
 H=\langle H_0,H_1,H_2,H_3,P_{10},P_{11},P_{12},P_{13}\rangle.
\]
We next fix a complement $M$ to $\ker d_2$.
Within each residue block order the $C^2$ coordinates
lexicographically by $(i,j,r)$ and the nonzero $C^3$ rows
lexicographically by $(i,j,k,r)$.
The pivot columns of the matrix of $d_2$ modulo
$q=2147483647$ specify coordinate vectors spanning $M$.
The pivot columns of its transpose specify selected Jacobi
rows. In each block their intersection is a square
submatrix of full rank; the certificate verifies this
directly. The same submatrix is invertible over $\QQ$.
Let $\Pi$ be the projection to all selected Jacobi
coordinates. We have
\begin{equation}\label{eq:complement}
 C^2=B\oplus H\oplus M,\qquad
 \Pi d_2|_M:M\longrightarrow\CC^{3414}\ \text{invertible}.
\end{equation}
The order used here specifies the nonlinear correction;
the order defining the cohomology representatives was fixed
separately in Section~\ref{sec:complex}.

\begin{lemma}\label{lem:localring}
There is a unique $M$-valued formal power series $Q(x,p)$
with zero constant and linear terms satisfying
\[
 \Pi J\left(\mu+\sum_{i=0}^3x_iH_i+
                  \sum_{s=10}^{13}p_sP_s+Q(x,p)\right)=0.
\]
Let $F(x,p)$ be the vector of all Jacobi coordinates after
this substitution, and put
\[
 R=\CC[[x_0,x_1,x_2,x_3,p_{10},p_{11},p_{12},p_{13}]]
       /(F(x,p)).
\]
Then
\begin{equation}\label{eq:localdimension}
 \dim_\mu\LL_{20}=378+\dim R.
\end{equation}
\end{lemma}
\begin{proof}
Choose a complement $E$ to $\Der(\mu)$ in $\End(V)$.
On the open neighbourhood $\det(I+A)\ne0$ define
\[
 \Psi(A,s)=(I+A)\cdot(\mu+s),
 \qquad A\in E,\quad s\in H\oplus M.
\]
Its differential at $(0,0)$ is $d_1A+s$, which is an
isomorphism by \eqref{eq:complement}. The formal inverse
function theorem makes $\Psi$ an isomorphism of completed
ambient local rings. The Jacobi map is equivariant:
$J(g\cdot c)=g\cdot J(c)$. The matrix of $g$ on $C^3$
is invertible. Thus the pullback Jacobi ideal is generated
by the coordinates of $J(\mu+s)$, independently of $A$.

The invertible derivative $\Pi d_2|_M$ now gives the stated
formal implicit solution. Its linear term is zero because
$H\subset\ker d_2$. Eliminating the $M$ coordinates gives
\[
 \widehat{\mathcal O}_{X,\mu}\simeq
 R[[t_1,\ldots,t_{378}]].
\]
Reduction preserves Krull dimension, as does completion
of a Noetherian local ring \cite[Tag 07NV]{Stacks}.
This proves \eqref{eq:localdimension}.
\end{proof}

Set
\[
 T=R/(p_{10},p_{11},p_{12},p_{13}),\qquad
 \wt(x_0,x_1,x_2,x_3)=(3,2,2,1).
\]
For a monomial $x^a=x_0^{a_0}\cdots x_3^{a_3}$ write
$\wt(a)=3a_0+2a_1+2a_2+a_3$.
The weighted initial form of a nonzero power series is its
part of least weight. The weighted initial ideal of an ideal
is generated by the initial forms of all its nonzero elements.

\begin{lemma}\label{lem:equivariance}
For a Jacobi coordinate $(i,j,k;r)$ of Witt residue
$s=r-i-j-k\pmod9$, every monomial in that coordinate of $F(x,0)$ has
parameter weight congruent to $-s$ modulo nine.
\end{lemma}
\begin{proof}
For a ninth root of unity $\zeta$ let $g_\zeta e_i=\zeta^ie_i$.
The nonzero coordinates of $\mu$ have weights zero and
nine, so $g_\zeta$ fixes $\mu$. Each representative
in Lemma~\ref{lem:ranks} has a single residue modulo nine.
The coordinate complement $M$ and the selected row
projection $\Pi$ preserve these character spaces.
Uniqueness of the implicit solution in
Lemma~\ref{lem:localring} implies that $Q$ is equivariant.

On the four negative parameters the action is
$x_i\mapsto\zeta^{-\wt(x_i)}x_i$.
On the output coordinate $(i,j,k;r)$ it is multiplication
by $\zeta^s$. Comparing each monomial in the equivariance
identity proves the congruence.
\end{proof}

Here is a finite recursion defining the initial equations
used below. Write
\[
 \phi(x)=\sum_{i=0}^3x_iH_i+Q(x,0).
\]
Its linear terms are prescribed, and every nonlinear
coefficient is in $M$.
For increasing parameter weight $w$, form, for every
monomial $a$ of that weight,
\[
 b_a=-\sum_{\substack{b+c=a\\b,c\ne0}}
             K(\phi_b,\phi_c),
\]
where $\phi_b$ denotes the cochain coefficient of $x^b$.
The terms on the right have smaller weights.
Set
\begin{equation}\label{eq:recursion}
 \phi_a=(\Pi d_2|_M)^{-1}\Pi b_a
 \quad\text{for nonlinear monomials }a.
\end{equation}
The remaining Jacobi coefficient is $d_2\phi_a-b_a$.
For a linear monomial it is already zero.
This recursion determines the required truncation uniquely.

For each $w=4,5,6$, arrange all remaining Jacobi coordinate
polynomials of weight $w$ as rows, with monomial columns
in increasing lexicographic order of their four exponents.
Take the nonzero rows of the rational reduced row echelon
form, clear denominators by a positive least common
multiple, and divide by the positive greatest common
divisor of the integer coefficients. Denote the resulting
polynomials, in row order and increasing weight, by
$f_1,\ldots,f_{13}$.

\begin{lemma}\label{lem:initialequations}
The recursion through weight six has $38$ nonzero cochain
monomials, including its four prescribed linear terms.
Its remaining equations have the following dimensions:
\[
\begin{array}{c|rrrrr}
w&2&3&4&5&6\\ \hline
\text{nonzero Jacobi coordinates}&0&0&5&161&224\\
\text{row rank}&0&0&1&4&8 .
\end{array}
\]
The polynomials $f_1,\ldots,f_{13}$ have weights
$4,5,5,5,5,6,6,6,6,6,6,6,6$.
Each belongs to the weighted initial ideal of the
defining ideal of $T$.
\end{lemma}
\begin{proof}
Use \eqref{eq:recursion} with the matrices fixed in
\eqref{eq:complement}. The selected Jacobi rows vanish
through weight six. Expanding
$J(\mu+\sum_{\wt(a)\leq6}\phi_a x^a)$ directly on all
triples and all output coordinates gives the remaining
coordinate polynomials and the table above.
The complete expansion, the membership of every nonlinear
coefficient in $M$, and the row reductions are verified
in Appendix~\ref{app:code}. This also fixes every coefficient
of the thirteen polynomials without auxiliary input data.

A nonzero weight-four coordinate has no smaller
nonnegative weight in its residue class modulo nine.
Its complete power series therefore has that weight-four
polynomial as initial form. The same argument applies at
weights five and six, by Lemma~\ref{lem:equivariance}.
All rows combined in a fixed weight have the same
character. Each nonzero row combination defining $f_i$
is therefore the initial form of the corresponding
combination of the complete equations.
\end{proof}

\section{A finite-dimensional transverse fibre}\label{sec:normal}

Let
\[
 I_0=(f_1,\ldots,f_{13})\subset\QQ[x_0,x_1,x_2,x_3].
\]
For $d\geq0$ define the integer matrix $A_d$ as follows.
Its columns, in increasing lexicographic order, are all
monomials of weight $d$. For $i=1,\ldots,13$, its rows
include every product $x^a f_i$ with
$\wt(a)=d-\wt(f_i)$. Order rows first by $i$ and then
lexicographically by $a$. These rows span $(I_0)_d$.

\begin{lemma}\label{lem:macaulay}
Every monomial of weight at least eight belongs to $I_0$.
Moreover,
\[
 \dim_\QQ\QQ[x_0,x_1,x_2,x_3]/I_0\leq26.
\]
\end{lemma}
\begin{proof}
The reductions of all thirteen $f_i$ modulo $101$ are
displayed in Appendix~\ref{app:modular}. They give:
\[
\begin{array}{c|rrrrrrrrrrr}
 d&0&1&2&3&4&5&6&7&8&9&10\\ \hline
 \#\text{columns}&1&1&3&4&7&9&14&17&24&29&38\\
 \#\text{rows}&0&0&0&0&1&5&15&24&47&69&106\\
 \rank_{\mathbf F_{101}}A_d&0&0&0&0&1&4&9&16&24&29&38
\end{array}
\]
In particular, the square minors in
Table~\ref{tab:minors} have determinants $89,54,73$ modulo
$101$. They are nonzero integers. Hence $A_8,A_9,A_{10}$
have full column rank over $\QQ$, and all monomials of
these three weights belong to $I_0$.

For $d\geq11$, divide a monomial of weight $d$ by any
variable that divides it. The remaining monomial has
weight between $d-3$ and $d-1$, and hence at least eight.
Induction on $d$ proves the first assertion.
A nonzero minor modulo $101$ is also a nonzero rational
minor, so the ranks in the displayed table give the
following upper bounds for the rational quotient dimensions
in weights zero through seven:
\[
 1,\ 1,\ 3,\ 4,\ 6,\ 5,\ 5,\ 1.
\]
Their sum is $26$.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{c p{104mm} r}
\toprule
Weight&Selected row numbers, in the listed increasing order&
Determinant\\
\midrule
8&$1,\ldots,19,\ 24,\ldots,28$&$89$\\
9&$1,\ldots,15,\ 17,\ldots,22,\ 24,\ldots,29,\ 38,\ 41$&$54$\\
10&$1,\ldots,20,\ 22,\ldots,29,\ 31,\ 33,\ldots,38,\ 51,\ 53,\ 55$&$73$\\
\bottomrule
\end{tabular}
\caption{Nonzero full-column minors of $A_d$ modulo $101$.
Row numbers start at one; all columns are retained.}
\label{tab:minors}
\end{table}

\begin{proposition}\label{prop:dimensionbound}
The ring $T$ has length at most $26$, and
$\dim_\mu\LL_{20}\leq382$.
\end{proposition}
\begin{proof}
Give $\CC[[x_0,x_1,x_2,x_3]]$ the decreasing filtration
by parameter weight at least $d$, and give $T$ the
quotient filtration $F^dT$. Let $\mathfrak m_T$ be its maximal
ideal and define its associated graded algebra by
\[
 \gr T=\bigoplus_{d\geq0}F^dT/F^{d+1}T.
\]
The initial classes of the four variables generate this
graded algebra. An initial form of a defining equation
maps to zero, since its higher-weight terms have zero
class in that weight. Lemma~\ref{lem:initialequations}
therefore gives a graded surjection
\[
 \CC[x_0,x_1,x_2,x_3]/(f_1,\ldots,f_{13})\longrightarrow\gr T.
\]
Lemma~\ref{lem:macaulay} shows that $\gr^dT=0$ for $d\geq8$
and that its total dimension is at most $26$.
Thus $F^8T=F^9T=\cdots$.
Every monomial of weight at least $d$ has ordinary degree
at least $\lceil d/3\rceil$, so
$F^dT\subseteq\mathfrak m_T^{\lceil d/3\rceil}$.
Krull intersection gives $\bigcap_dF^dT=0$; consequently
$F^8T=0$. The finite filtration now gives
$\length T=\dim_\CC T\leq26$.

For a Noetherian local ring $A$ with maximal ideal
$\mathfrak m_A$ and $a\in\mathfrak m_A$,
\[
 \dim A\leq\dim A/(a)+1
\]
\cite[Tag 00KW]{Stacks}.
Apply this four times to the positive parameters of $R$.
Since $\dim T=0$, it follows that $\dim R\leq4$.
Equation~\eqref{eq:localdimension} gives
$\dim_\mu\LL_{20}\leq378+4=382$.
\end{proof}

\section{The component and its orbit dimensions}\label{sec:component}

Let $G=\GL(V)$ and consider the regular map
\[
 \Phi:G\times\Aff^4\longrightarrow\LL_{20},
 \qquad (g,p)\longmapsto g\cdot\mu_p.
\]
Its image closure $\calC$ is irreducible because the source
is irreducible.
By \eqref{eq:familyrank}, its differential at $(I,0)$ has
rank $382$. Therefore $\dim\calC\geq382$.
For instance, a nonzero differential minor remains nonzero
on an open subset of the smooth source, and in
characteristic zero its generic rank is the dimension of
the image.

The point $\mu$ belongs to $\calC$. Since it is a closed
point of the irreducible variety $\calC$,
\[
 \dim\calC=\dim_\mu\calC\leq
 \dim_\mu\LL_{20}\leq382.
\]
Hence $\dim\calC=382$.
If $D$ is an irreducible component of $\LL_{20}$ containing
$\calC$, then $D$ also contains $\mu$, so $\dim D\leq382$.
The inclusion of irreducible closed sets of equal
dimension implies $D=\calC$. This proves that $\calC$
is a component of the full variety.

The vanishing of every right-nested bracket of length twenty
is a finite system of polynomial identities in the structure
constants: by multilinearity it suffices to evaluate the inputs
on basis vectors. These identities hold throughout the family
by Lemma~\ref{lem:family}, and hence throughout its saturated
closure. They imply that the twentieth lower central term is zero.
Thus
\[
 \calC\subseteq\NN_{20}.
\]
For the orbit map $g\mapsto g\cdot\nu$, translations in $G$
and the action on $C^2$ identify all its differentials. Its rank
is constant and, in characteristic zero, equals the dimension
of its image. Hence
\[
 \dim(G\cdot\nu)=\rank d_{1,\nu}=400-\dim\Der(\nu),
\]
where $d_{1,\nu}$ is \eqref{eq:d1} with $\mu$ replaced by $\nu$.
At each $\mu_p$ the orbit dimension is at most
$400-22=378$. The condition that the differential of the
orbit map has rank at most $378$ is closed, being defined
by minors. It holds on the entire $G$-saturated family,
and hence on $\calC$. At $\mu$ it is exactly $378$ by
\eqref{eq:ranks}. Therefore
\begin{equation}\label{eq:maxorbit}
 \max_{\nu\in\calC}\dim(G\cdot\nu)=378.
\end{equation}
The locus of this maximum is nonempty and open.

\section{The explicit point has no proper predecessor}\label{sec:predecessor}

We first record the orbit argument in a general form.

\begin{lemma}\label{lem:predecessor}
Let a connected algebraic group $G$ act on a variety $Y$,
and let $C$ be an irreducible component. Suppose $y\in C$
belongs to no other component and its orbit has maximum
dimension among the orbits in $C$. If
$y\in\overline{G\cdot z}$, then $G\cdot y=G\cdot z$.
\end{lemma}
\begin{proof}
The connected group $G$ is irreducible, so its orbit
closure is irreducible and is contained in an
irreducible component $D$ of $Y$. Since $y\in D$, the
hypothesis on components forces $D=C$, and $z\in C$.
An orbit is open in its closure: the orbit map has
constructible image, so the orbit contains a nonempty open
subset of its closure, and translates of that open subset
cover the orbit. If $G\cdot y$ is a different orbit in
$\overline{G\cdot z}$, it lies in the proper closed
boundary. Consequently
\[
 \dim G\cdot y<\dim G\cdot z.
\]
This contradicts the maximality assumption.
\end{proof}

The two exceptional sets in this lemma can be avoided
by algebraically independent parameters. We give the
field-of-definition argument explicitly. Here $\Qbar$ denotes
the algebraic closure of $\QQ$ in $\CC$.
The polynomial family \eqref{eq:family} and the map
$\Phi$ are defined over $\QQ$.
The source $G_{\QQ}\times\Aff^4_{\QQ}$ is geometrically
integral. Its image closure is also geometrically
integral: its coordinate ring embeds in the coordinate
ring of the source, and this embedding remains injective
after every field extension, with an integral target.
Flat base change preserves the kernel of the coordinate-ring
map, so the resulting base change is the image closure over
the extended field.
Thus $\calC$ is the complex base change of a
geometrically integral variety defined over $\QQ$.

All irreducible components of $\LL_{20}$ are defined
over $\Qbar$. To see this, decompose the variety over
$\Qbar$ first. Each resulting irreducible component
remains irreducible after extension to $\CC$, since an
irreducible variety over an algebraically closed field
is geometrically irreducible \cite[Tag 020J]{Stacks}.
The finite union of these extensions is $\LL_{20}$.
Faithful flatness of the field extension preserves the
noncontainment of their defining prime ideals. The extended
components are therefore exactly its complex irreducible
components.

Every component is $G$-invariant. Indeed, the closure
of the image of $G\times D$ is irreducible and contains
$D$, and maximality of the component gives equality.
Let $\mathcal B$ be the union of
\[
 \calC\cap\bigcup_{D\ne\calC}D
 \quad\text{and}\quad
 \{\nu\in\calC:\dim(G\cdot\nu)<378\}.
\]
Both are proper closed subsets of $\calC$ defined over
$\Qbar$. The second is defined by orbit-rank minors;
its properness follows from \eqref{eq:maxorbit}.
There are finitely many components, and $\calC$ is
irreducible, so their union $\mathcal B$ is still proper.
It is $G$-invariant.

The inverse image
\[
 Z=\{p\in\Aff^4:\mu_p\in\mathcal B\}
\]
is a closed subset defined over $\Qbar$. It is proper:
otherwise the whole family, its $G$-saturation and its
closure $\calC$ would lie in $\mathcal B$.
The ideal of this proper closed subset contains a nonzero
polynomial over $\Qbar$.
A point of $\Aff^4$ whose coordinates are algebraically
independent over $\Qbar$ therefore lies outside $Z$.

Finally $1,\sqrt2,\sqrt3,\sqrt5$ are linearly independent
over $\QQ$. Here is an elementary verification.
For $r\in\QQ$, an equality $(a+b\sqrt2)^2=r$ with
$a,b\in\QQ$ forces $ab=0$. Thus $r$ is a square in
$\QQ(\sqrt2)$ only if $r$ or $r/2$ is a square in $\QQ$.
In particular $\sqrt3\notin\QQ(\sqrt2)$.
If $\sqrt5=A+B\sqrt3$ with $A,B\in\QQ(\sqrt2)$,
squaring and using the independence of $1,\sqrt3$ over
$\QQ(\sqrt2)$ gives $AB=0$. Either $A^2=5$ or $B^2=5/3$.
This would make one of $5,5/2,5/3,5/6$ a rational square,
contrary to its prime factorization. Hence
$\sqrt5\notin\QQ(\sqrt2,\sqrt3)$.
In a rational linear relation among the four numbers,
these successive field exclusions first remove the
$\sqrt5$ and $\sqrt3$ coefficients, and the irrationality
of $\sqrt2$ removes the remaining two coefficients.
For distinct multi-indices $a\in\mathbf Z_{\geq0}^4$,
the algebraic numbers
\[
 a_0+a_1\sqrt2+a_2\sqrt3+a_3\sqrt5
\]
are consequently distinct. A nonzero polynomial over
$\Qbar$ vanishing at
$(e,e^{\sqrt2},e^{\sqrt3},e^{\sqrt5})$ would expand into
a nontrivial algebraic linear relation between the
exponentials of these distinct algebraic numbers.
The Lindemann--Weierstrass theorem excludes such a
relation \cite[Theorem 4.9 and Corollary 4.12]{Evertse}.
Thus these four coordinates are algebraically
independent over $\Qbar$.

It follows that $\mu_*\notin\mathcal B$. The bracket $\mu_*$
belongs only to $\calC$ and its orbit has dimension
$378$. Lemma~\ref{lem:predecessor} proves the first
assertion of Theorem~\ref{thm:explicit}.
Section~\ref{sec:component} proves its remaining
assertions, completing both
Theorem~\ref{thm:explicit} and Theorem~\ref{thm:intro}.
\qed

\appendix
\section{The initial equations modulo 101}\label{app:modular}
The following are the reductions of the primitive integer
polynomials defined in Section~\ref{sec:local}. Coefficients
are written between $-50$ and $50$. Together with the
definition of $A_d$, they specify all entries of the
minors in Table~\ref{tab:minors}.
\[
\begin{aligned}
\bar f_{1}={}&-37x_{0}x_{3} -24x_{1}^{2} +6x_{1}x_{2} -7x_{1}x_{3}^{2}\\
&-x_{2}^{2} -37x_{2}x_{3}^{2} +24x_{3}^{4}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{2}={}&-32x_{0}x_{1} -23x_{0}x_{2} -45x_{1}^{2}x_{3} +40x_{1}x_{2}x_{3}\\
&+10x_{3}^{5}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{3}={}&-44x_{0}x_{1} +15x_{0}x_{2} +38x_{0}x_{3}^{2} +48x_{1}^{2}x_{3}\\
&+13x_{1}x_{2}x_{3} -39x_{2}x_{3}^{3}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{4}={}&37x_{0}x_{1} +40x_{0}x_{2} +23x_{0}x_{3}^{2} +40x_{1}^{2}x_{3}\\
&+10x_{1}x_{2}x_{3} -20x_{2}^{2}x_{3}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{5}={}&-31x_{0}x_{1} +33x_{0}x_{2} -14x_{0}x_{3}^{2} -46x_{1}^{2}x_{3}\\
&+45x_{1}x_{2}x_{3} -21x_{1}x_{3}^{3}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{6}={}&-19x_{0}^{2} +33x_{0}x_{1}x_{3} +30x_{0}x_{2}x_{3} -43x_{0}x_{3}^{3}\\
&+25x_{1}^{3} -6x_{1}^{2}x_{2} -25x_{3}^{6}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{7}={}&41x_{0}^{2} +47x_{0}x_{1}x_{3} -32x_{0}x_{2}x_{3} -35x_{0}x_{3}^{3}\\
&+9x_{1}^{3} +29x_{1}^{2}x_{2} -29x_{2}x_{3}^{4}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{8}={}&49x_{0}^{2} +35x_{0}x_{1}x_{3} +48x_{0}x_{2}x_{3} -33x_{0}x_{3}^{3}\\
&-11x_{1}^{3} -7x_{1}^{2}x_{2} -19x_{2}^{2}x_{3}^{2}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{9}={}&-32x_{0}^{2} -26x_{0}x_{1}x_{3} +8x_{0}x_{2}x_{3} +9x_{0}x_{3}^{3}\\
&+37x_{1}^{3} +27x_{1}^{2}x_{2} +40x_{2}^{3}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{10}={}&35x_{0}^{2} +32x_{0}x_{1}x_{3} +21x_{0}x_{2}x_{3} -41x_{0}x_{3}^{3}\\
&+12x_{1}^{3} -38x_{1}^{2}x_{2} +49x_{1}x_{3}^{4}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{11}={}&5x_{0}^{2} +29x_{0}x_{1}x_{3} +27x_{0}x_{2}x_{3} -21x_{0}x_{3}^{3}\\
&-47x_{1}^{3} -2x_{1}^{2}x_{2} +20x_{1}x_{2}x_{3}^{2}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{12}={}&-18x_{0}^{2} -x_{0}x_{1}x_{3} -41x_{0}x_{2}x_{3} +26x_{0}x_{3}^{3}\\
&-33x_{1}^{3} -8x_{1}^{2}x_{2} +13x_{1}x_{2}^{2}
\end{aligned}
\]
\[
\begin{aligned}
\bar f_{13}={}&-12x_{0}^{2} +9x_{0}x_{1}x_{3} +6x_{0}x_{2}x_{3} -11x_{0}x_{3}^{3}\\
&+47x_{1}^{3} +23x_{1}^{2}x_{2} +43x_{1}^{2}x_{3}^{2}
\end{aligned}
\]

\section{Complete SageMath certificate}\label{app:code}
Starting from the displayed rational bracket, this program rebuilds the eight
cohomology representatives, the complete differential
matrices, the selected invertible minors, the weighted
correction and every remaining Jacobi coordinate through
weight six. It then constructs the thirteen initial
polynomials and the Macaulay matrices.
The additional pure-power ideal checks provide a second
finite verification of the zero-dimensional initial ideal.

Save the listing as \texttt{sage\_certificate.py} and run
\texttt{sage -python sage\_certificate.py}. The output
contains the exact ranks, the generated coefficients,
the selected row numbers and the nonzero determinant
residues. Every arithmetic operation is rational or
takes place in a specified finite field.
\begin{lstlisting}
"""Standalone SageMath certificate. Run with sage -python sage_certificate.py. No external mathematical input files."""
from pathlib import Path
from fractions import Fraction as Q
from itertools import combinations
from math import comb
from operator import mod
import argparse
import hashlib
import json
import platform
import time
from sage.all import QQ, GF, matrix, PolynomialRing
from sage.env import SAGE_VERSION
BACKEND = 'SageMath ' + SAGE_VERSION
SAGE = True
ROOT = Path(__file__).resolve().parent
N = 20
PRIME = 2147483647
W = (3, 2, 2, 1)
ZERO = (0, 0, 0, 0)
PAIRS = list(combinations(range(1, N + 1), 2))
TRIPLES = list(combinations(range(1, N + 1), 3))
COORDS = [(i, j, r) for i, j in PAIRS for r in range(1, N + 1)]
INDEX = {v: i for i, v in enumerate(COORDS)}

def add(d, key, value):
    if value:
        value += d.get(key, Q(0))
        if value:
            d[key] = value
        else:
            d.pop(key, None)

def rational(v):
    return Q(str(v))

def modq(v):
    v = Q(v)
    return mod(mod(v.numerator, PRIME) * pow(mod(v.denominator, PRIME), -1, PRIME), PRIME)

def mat(rows, ncols, finite=False):
    field = GF(PRIME) if finite else QQ
    values = {(i, j): field(v.numerator) / field(v.denominator) for i, row in enumerate(rows) for j, v in row.items() if v}
    return matrix(field, len(rows), ncols, values, sparse=False)

def rref(A):
    R = A.echelon_form()
    rank = int(A.rank())
    pivots = [next((j for j in range(R.ncols()) if R[i, j])) for i in range(rank)]
    return (R, rank, pivots)

def transpose(A):
    return A.transpose()

def inverse(A):
    return A.inverse()

def bracket():
    alpha = {(ell, 2 * ell + 1): Q(3, comb(ell, 2) * comb(2 * ell - 1, ell - 1)) for ell in range(2, 10)}
    alpha.update({(3, 16): Q(1), (4, 18): Q(19, 42), (5, 20): Q(44369, 282744)})
    out = {(1, i, i + 1): Q(1) for i in range(2, 20)}
    for i, j in PAIRS:
        if i == 1:
            continue
        for r in range(1, N + 1):
            v = sum(((-1) ** ell * comb(j - i - ell - 1, ell) * alpha.get((i + ell, r - j + i + 2 * ell + 1), Q(0)) for ell in range((j - i - 1) // 2 + 1)), Q(0))
            if v:
                out[i, j, r] = v
    return out

def signed(b):
    out = {}
    for (i, j, r), v in b.items():
        out.setdefault((i, j), {})[r] = v
        out.setdefault((j, i), {})[r] = -v
    return out

def displayed_positive_directions():
    entries = [[(2, 5, 17, '1'), (2, 6, 18, '2'), (2, 7, 19, '3625/1428'), (2, 8, 20, '1245/476'), (3, 4, 17, '-1'), (3, 5, 18, '-1'), (3, 6, 19, '-769/1428'), (3, 7, 20, '-55/714'), (4, 5, 19, '-659/1428'), (4, 6, 20, '-659/1428')], [(2, 5, 18, '1'), (2, 6, 19, '2'), (2, 7, 20, '2710/1071'), (3, 4, 18, '-1'), (3, 5, 19, '-1'), (3, 6, 20, '-568/1071'), (4, 5, 20, '-503/1071')], [(2, 5, 19, '1'), (2, 6, 20, '2'), (3, 4, 19, '-1'), (3, 5, 20, '-1')], [(2, 5, 20, '1'), (3, 4, 20, '-1')]]
    return [{(i, j, r): Q(v) for i, j, r, v in rows} for rows in entries]

def jacobi_pair(outer, inner):
    """All right-nested coordinates: outer(x,inner(y,z)) + cyclic."""
    O, I = (signed(outer), signed(inner))
    out = {}
    for i, j, k in TRIPLES:
        for a, b, c in ((i, j, k), (j, k, i), (k, i, j)):
            for t, u in I.get((b, c), {}).items():
                for r, v in O.get((a, t), {}).items():
                    add(out, (i, j, k, r), u * v)
    return out

def derivative(mu):
    """Differentiate every coordinate of the full Jacobi map."""
    mu = signed(mu)
    rows = {}
    for i, j, k in TRIPLES:
        for a, b, c in ((i, j, k), (j, k, i), (k, i, j)):
            bj, cj, sign = (b, c, 1) if b < c else (c, b, -1)
            for t in range(1, N + 1):
                for r, v in mu.get((a, t), {}).items():
                    add(rows.setdefault((i, j, k, r), {}), INDEX[bj, cj, t], sign * v)
            for t, v in mu.get((b, c), {}).items():
                if a == t:
                    continue
                aj, tj, sign = (a, t, 1) if a < t else (t, a, -1)
                for r in range(1, N + 1):
                    add(rows.setdefault((i, j, k, r), {}), INDEX[aj, tj, r], sign * v)
    return {k: v for k, v in sorted(rows.items()) if v}

def boundaries(mu):
    """d1(E_ab)=E_ab mu - mu(E_ab .,.) - mu(.,E_ab .)."""
    m = signed(mu)
    result = []
    for a in range(1, N + 1):
        for b in range(1, N + 1):
            out = {}
            for i, j in PAIRS:
                add(out, INDEX[i, j, a], m.get((i, j), {}).get(b, Q(0)))
                if i == b:
                    for r, v in m.get((a, j), {}).items():
                        add(out, INDEX[i, j, r], -v)
                if j == b:
                    for r, v in m.get((i, a), {}).items():
                        add(out, INDEX[i, j, r], -v)
            result.append(out)
    return result

def coord_vector(b):
    return {INDEX[k]: v for k, v in b.items()}

def verify_kernel(D, vectors):
    columns = [{} for _ in COORDS]
    for lab, row in D.items():
        for c, v in row.items():
            columns[c][lab] = v
    for vec in vectors:
        out = {}
        for c, v in vec.items():
            for lab, u in columns[c].items():
                add(out, lab, u * v)
        assert not out, 'A claimed kernel vector fails the full differential.'

def canonical_representatives(D, B):
    """Canonical quotient basis using ascending Witt weight, then lex order.

    In each residue block first choose the usual free-coordinate kernel
    basis. Reduce modulo the full boundary row space and row-reduce again.
    Every pivot and every operation is over QQ.
    """
    result = []
    for residue in range(9):
        cols = sorted((c for c, (i, j, r) in enumerate(COORDS) if mod(r - i - j, 9) == residue), key=lambda c: (COORDS[c][2] - COORDS[c][0] - COORDS[c][1], COORDS[c]))
        cmap = {c: j for j, c in enumerate(cols)}
        labels = [lab for lab in D if mod(lab[3] - sum(lab[:3]), 9) == residue]
        rows = [{cmap[c]: v for c, v in D[lab].items()} for lab in labels]
        R, rank, piv = rref(mat(rows, len(cols)))
        free = [c for c in range(len(cols)) if c not in set(piv)]
        b_indices = [(a - 1) * N + b - 1 for a in range(1, N + 1) for b in range(1, N + 1) if mod(a - b, 9) == residue]
        b_rows = [{cmap[c]: v for c, v in B[k].items()} for k in b_indices]
        free_rows = [{j: row.get(c, Q(0)) for j, c in enumerate(free)} for row in b_rows]
        _, rank_bfree, piv_bfree = rref(mat(free_rows, len(free)))
        RB, rank_b, piv_b = rref(mat(b_rows, len(cols)))
        assert rank_b == rank_bfree
        hfree = [free[j] for j in range(len(free)) if j not in set(piv_bfree)]
        hrows = []
        for c in hfree:
            z = {c: Q(1)}
            for i, pc in enumerate(piv):
                if R[i, c]:
                    z[pc] = -rational(R[i, c])
            for i, pc in enumerate(piv_b):
                v = z.get(pc, Q(0))
                if v:
                    for j in range(len(cols)):
                        if RB[i, j]:
                            add(z, j, -v * rational(RB[i, j]))
            hrows.append(z)
        if hrows:
            RH, hrank, _ = rref(mat(hrows, len(cols)))
            assert hrank == len(hfree)
            for i in range(hrank):
                result.append({COORDS[cols[c]]: rational(RH[i, c]) for c in range(len(cols)) if RH[i, c]})
    result.sort(key=lambda h: (min((r - i - j for i, j, r in h)), next(iter(h))))
    return result

def derivation_check(b, linear):
    """linear[(output,input)] is a matrix coefficient."""
    B = boundaries(b)
    out = {}
    for (a, c), v in linear.items():
        for lab, u in B[(a - 1) * N + c - 1].items():
            add(out, lab, u * v)
    assert not out

def weight(mon):
    return sum((a * b for a, b in zip(mon, W)))

def monomial_sum(a, b):
    return tuple((u + v for u, v in zip(a, b)))

def primitive(row):
    from math import gcd, lcm
    denominator = 1
    for v in row.values():
        denominator = lcm(denominator, v.denominator)
    integer = {k: v.numerator * (denominator // v.denominator) for k, v in row.items()}
    divisor = 0
    for v in integer.values():
        divisor = gcd(divisor, abs(v))
    return {k: v // divisor for k, v in integer.items()}

def main(outdir):
    started = time.monotonic()
    outdir.mkdir(parents=True, exist_ok=True)
    events = []

    def log(step, **kwargs):
        entry = {'step': step, 'seconds': round(time.monotonic() - started, 3), **kwargs}
        events.append(entry)
        print(json.dumps(entry), flush=True)
    mu = bracket()
    D = derivative(mu)
    B = boundaries(mu)
    H = canonical_representatives(D, B)
    assert len(H) == 8 and [len(h) for h in H] == [98, 42, 57, 28, 10, 7, 4, 2]
    assert H[4:] == displayed_positive_directions()
    log('cohomology_rebuilt_from_complete_CE', passed=True, support_sizes=[len(h) for h in H], weights=[sorted({r - i - j for i, j, r in h}) for h in H])
    assert not jacobi_pair(mu, mu)
    assert {r - i - j for i, j, r in mu} == {0, 9}
    for h in H:
        z = jacobi_pair(mu, h)
        for key, v in jacobi_pair(h, mu).items():
            add(z, key, v)
        assert not z
    for h in H[4:]:
        for k in H[4:]:
            z = jacobi_pair(h, k)
            for key, v in jacobi_pair(k, h).items():
                add(z, key, v)
            assert not z
    assert all((r >= i + j for b in [mu] + H[4:] for i, j, r in b))
    for offset in (16, 17, 18):
        shift = {(i + offset, i): Q(1) for i in range(2, N + 1 - offset)}
        for b in [mu] + H[4:]:
            derivation_check(b, shift)
    log('full_Jacobi_cocycles_and_uniform_derivations', passed=True)
    HV = [coord_vector(h) for h in H]
    verify_kernel(D, B + HV)
    rb = int(mat(B, len(COORDS)).rank())
    assert rb == 378
    rank_bh = int(mat(B + HV, len(COORDS), True).rank())
    rank_bp = int(mat(B + HV[4:], len(COORDS), True).rank())
    assert rank_bh == 386 and rank_bp == 382
    blocks = {}
    rank_sum = 0
    for residue in range(9):
        cols = [i for i, (a, b, r) in enumerate(COORDS) if mod(r - a - b, 9) == residue]
        cmap = {col: i for i, col in enumerate(cols)}
        labels = [lab for lab in D if mod(lab[3] - sum(lab[:3]), 9) == residue]
        rows = [{cmap[c]: v for c, v in D[lab].items()} for lab in labels]
        mod_matrix = mat(rows, len(cols), True)
        _, rank, pc = rref(mod_matrix)
        _, rank_t, pr = rref(transpose(mod_matrix))
        assert rank_t == rank
        minor_rows = [{j: rows[i].get(c, Q(0)) for j, c in enumerate(pc)} for i in pr]
        assert mat(minor_rows, rank, True).rank() == rank
        blocks[residue] = {'cols': cols, 'labels': labels, 'rows': rows, 'pc': pc, 'pr': pr, 'rank': rank, 'minor_rows': minor_rows, 'inverse': None}
        rank_sum += rank
    assert rank_sum == 3414 and rank_sum + rank_bh == len(COORDS)
    log('complete_CE_rank_squeeze', rank_d1=rb, rank_d2=rank_sum, exact_kernel_dimension=rank_bh, H2=8, family_tangent_rank=rank_bp, blocks=[{'residue': s, 'rank': b['rank'], 'C2': len(b['cols']), 'nonzero_C3': len(b['labels'])} for s, b in blocks.items()])

    def solve_selected(rhs, w):
        residue = mod(-w, 9)
        assert all((mod(lab[3] - sum(lab[:3]), 9) == residue for lab in rhs))
        block = blocks[residue]
        if block['inverse'] is None:
            block['inverse'] = inverse(mat(block['minor_rows'], block['rank']))
        selected = [block['labels'][i] for i in block['pr']]
        column = mat([{0: rhs.get(lab, Q(0))} for lab in selected], 1)
        solution = block['inverse'] * column
        local = {c: rational(solution[j, 0]) for j, c in enumerate(block['pc']) if solution[j, 0]}
        correction = {COORDS[block['cols'][c]]: v for c, v in local.items()}
        residual = dict(rhs)
        for lab, row in zip(block['labels'], block['rows']):
            val = sum((v * local.get(c, Q(0)) for c, v in row.items()), Q(0))
            add(residual, lab, -val)
        assert all((not residual.get(lab) for lab in selected))
        return (correction, residual)
    phi = {tuple((int(i == j) for i in range(4))): h for j, h in enumerate(H[:4])}
    obstruction = {}
    all_polynomials = []
    counts = {}
    polynomial_rows = {}
    for w in range(2, 7):
        rhs = {}
        lower = [(mon, cochain) for mon, cochain in phi.items() if weight(mon) < w]
        for a, u in lower:
            for b, v in lower:
                if weight(a) + weight(b) != w:
                    continue
                mon = monomial_sum(a, b)
                target = rhs.setdefault(mon, {})
                for lab, val in jacobi_pair(u, v).items():
                    add(target, lab, -val)
        observed = {}
        for mon, vec in sorted(rhs.items()):
            correction, residual = solve_selected(vec, w)
            if correction:
                target = phi.setdefault(mon, {})
                for lab, v in correction.items():
                    add(target, lab, v)
            if residual:
                observed[mon] = {lab: -v for lab, v in residual.items()}
        obstruction.update(observed)
        monomials = sorted(observed)
        labels = sorted(set().union(*(set(v) for v in observed.values()))) if observed else []
        rows = [{j: observed[m].get(lab, Q(0)) for j, m in enumerate(monomials)} for lab in labels]
        if rows:
            R, rank, _ = rref(mat(rows, len(monomials)))
            polynomials = [primitive({m: rational(R[i, j]) for j, m in enumerate(monomials) if R[i, j]}) for i in range(rank)]
        else:
            rank, polynomials = (0, [])
        assert rank == {2: 0, 3: 0, 4: 1, 5: 4, 6: 8}[w]
        all_polynomials.extend(polynomials)
        polynomial_rows[w] = polynomials
        counts[w] = {'rank': rank, 'nonzero_coordinates': len(labels)}
        log('weighted_reconstruction', weight=w, cochain_monomials=len(phi), residual_monomials=len(observed), rank=rank, nonzero_coordinates=len(labels))
    expanded = {}
    series = {ZERO: mu, **phi}
    for a, u in series.items():
        for b, v in series.items():
            mon = monomial_sum(a, b)
            if weight(mon) > 6:
                continue
            target = expanded.setdefault(mon, {})
            for lab, val in jacobi_pair(u, v).items():
                add(target, lab, val)
    expanded = {mon: row for mon, row in expanded.items() if row}
    assert expanded == obstruction
    assert len(phi) == 38
    for mon, cochain in phi.items():
        assert all((mod(r - i - j + weight(mon), 9) == 0 for i, j, r in cochain))
        if sum(mon) > 1:
            block = blocks[mod(-weight(mon), 9)]
            allowed = {COORDS[block['cols'][c]] for c in block['pc']}
            assert set(cochain) <= allowed
    ring = PolynomialRing(QQ, names=('x0', 'x1', 'x2', 'x3'), order='degrevlex')
    variables = ring.gens()

    def to_poly(terms):
        out = ring(0)
        for mon, v in terms.items():
            term = ring(v)
            for x, exponent in zip(variables, mon):
                term *= x ** exponent
            out += term
        return out
    equations = [to_poly(p) for p in all_polynomials]
    ideal = ring.ideal(equations)
    gb = ideal.groebner_basis()
    targets = [variables[0] ** 3, variables[1] ** 4, variables[2] ** 4, variables[3] ** 8]
    remainders = [target.reduce(gb) for target in targets]
    assert ideal.dimension() == 0
    assert all((r == 0 for r in remainders))
    assert len(equations) == 13
    log('independent_initial_ideal', generators=13, normal_forms=list(map(str, remainders)), powers=list(map(str, targets)), groebner_basis_size=len(gb))

    def monomials_of_weight(degree):
        if degree < 0:
            return []
        return sorted(((a, b, c, degree - 3 * a - 2 * b - 2 * c) for a in range(degree // 3 + 1) for b in range(degree // 2 + 1) for c in range(degree // 2 + 1) if 3 * a + 2 * b + 2 * c <= degree))
    macaulay = []
    quotient_bound = 0
    for degree in range(11):
        monomials = monomials_of_weight(degree)
        index = {m: j for j, m in enumerate(monomials)}
        rows, row_labels = ([], [])
        for pindex, poly in enumerate(all_polynomials):
            pweight = weight(next(iter(poly)))
            assert all((weight(mon) == pweight for mon in poly))
            for multiplier in monomials_of_weight(degree - pweight):
                rows.append({index[monomial_sum(mon, multiplier)]: mod(value, 101) for mon, value in poly.items()})
                row_labels.append([pindex, list(multiplier)])
        if rows:
            MM = matrix(GF(101), len(rows), len(monomials), {(i, j): value for i, row in enumerate(rows) for j, value in row.items()})
            rank = int(MM.rank())
        else:
            rank = 0
        quotient_dimension = len(monomials) - rank
        if degree < 8:
            quotient_bound += quotient_dimension
        entry = {'weight': degree, 'rows': len(rows), 'columns': len(monomials), 'rank_mod101': rank, 'quotient_dimension_upper': quotient_dimension}
        if degree >= 8:
            assert rank == len(monomials)
            _, row_rank, row_pivots = rref(transpose(MM))
            assert row_rank == len(monomials)
            dense_minor = [[rows[i].get(j, 0) for j in range(len(monomials))] for i in row_pivots]
            minor = matrix(GF(101), dense_minor)
            determinant = mod(int(minor.det()), 101)
            assert determinant
            entry.update({'selected_rows_0_based': row_pivots, 'selected_row_labels': [row_labels[i] for i in row_pivots], 'columns_lex': monomials, 'minor_determinant_mod101': determinant})
        macaulay.append(entry)
    assert quotient_bound == 26
    (outdir / 'macaulay_mod101.json').write_text(json.dumps(macaulay, indent=2) + '\n')
    log('weighted_Macaulay_mod101', length_bound=quotient_bound, full_rank_weights=[8, 9, 10], determinants=[entry['minor_determinant_mod101'] for entry in macaulay if entry['weight'] >= 8])

    def serial_cochain(cochain):
        return [[i, j, r, str(v)] for (i, j, r), v in sorted(cochain.items())]
    computed = {'weights': W, 'cohomology_representatives': [serial_cochain(h) for h in H], 'cochains': [{'monomial': mon, 'entries': serial_cochain(row)} for mon, row in sorted(phi.items())], 'polynomials': [{'terms': [[*mon, str(v)] for mon, v in sorted(row.items())]} for row in all_polynomials]}
    (outdir / 'computed_certificate.json').write_text(json.dumps(computed, indent=2) + '\n')
    (outdir / 'initial_equations.txt').write_text('\n\n'.join((str(p) for p in equations)) + '\n')
    report = {'success': True, 'backend': BACKEND, 'python': platform.python_version(), 'sage_execution': SAGE, 'rank_d1': int(rb), 'rank_d2': int(rank_sum), 'H2_dimension': 8, 'family_tangent_rank': int(rank_bp), 'cochain_monomial_count': len(phi), 'weighted_equation_counts': counts, 'initial_generators': 13, 'power_remainders': list(map(str, remainders)), 'normal_fibre_length_bound': quotient_bound, 'inputs': 'The displayed rational bracket; the cohomology basis is rebuilt.', 'verifier_sha256': hashlib.sha256(Path(__file__).read_bytes()).hexdigest(), 'seconds': round(time.monotonic() - started, 3), 'events': events, 'scope': 'Finite rational arithmetic only; geometric implications are proved in the manuscript.'}
    (outdir / 'verification.json').write_text(json.dumps(report, indent=2) + '\n')
    print(json.dumps(report, indent=2), flush=True)
if __name__ == '__main__':
    parser = argparse.ArgumentParser()
    parser.add_argument('--out', type=Path, default=ROOT / 'sage_verification_output')
    args = parser.parse_args()
    main(args.out.resolve())
\end{lstlisting}

\clearpage
\endgroup

\clearpage
\part{Simson's endo-wildness problem (2002)}
\begingroup
\CollectedLocalContents{simson}
\setlist{itemsep=3pt,topsep=5pt}
\section{Introduction}\label{sec:introduction}

Let \(k\) be a field and let \(A\) be a finite-dimensional \(k\)-algebra.
We write \(\modu A\) for the category of finite-dimensional left
\(A\)-modules and put \(R=\R\).
The algebra \(A\) is \emph{endo-wild} if, for every finite-dimensional
\(k\)-algebra \(E\), there is an \(M\in\modu A\) with
\(\End_A(M)\cong E\) as \(k\)-algebras.
It is \emph{strictly wild} if there is a fully faithful exact
\(k\)-linear functor
\[
                 \modu R\longrightarrow\modu A.
\]
Thus the source and target use the same ground field. We prove the
equivalence of these two conditions and construct the functor by a
bimodule that is free of finite rank on the right.

For \(r\geq1\), let \(K_r\) be the quiver with two vertices and \(r\)
arrows from vertex \(1\) to vertex \(2\), and put \(C_r=kK_r\).
Denote the vertex idempotents by \(e_1,e_2\).
Set \(C=C_3\). Its trivial extension is
\[
 B=T(C)=C\oplus C^*,\qquad C^*=\Hom_k(C,k),
\]
with multiplication
\[
 (c,f)(d,g)=(cd,cg+fd),\qquad
 (cfd)(z)=f(dzc).
\]
This is a symmetric algebra of dimension ten; its structure is
verified in Section~\ref{sec:main-proof}.

\begin{theorem}\label{thm:main}
Let \(k\) be any field and let \(A\) be a finite-dimensional
\(k\)-algebra. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(A\) is strictly wild.
\item \(A\) is endo-wild.
\item There is a finite-dimensional left \(A\)-module \(M\) such that
      \(\End_A(M)^{\op}\cong T(kK_3)\) as \(k\)-algebras.
\item There is an \(A\)--\(R\)-bimodule \(P\), free of finite positive
      rank as a right \(R\)-module, for which
      \(P\tensor_R-:\modu R\longrightarrow\modu A\) is fully faithful
      and exact.
\end{enumerate}
\end{theorem}

Brenner's embedding theorem
\cite{Brenner1974} places the finite-dimensional modules over a
finitely generated \(k\)-algebra inside \(\modu R\) by a fully faithful
exact functor; see also \cite[Theorem~2.12]{Schroer2023}.
Applying such a functor to the regular module of an opposite algebra
gives the implication from strict wildness to endo-wildness.
Section~\ref{sec:extensions} gives an explicit proof of this
finite-dimensional realization over every field.

The converse involves the simultaneous realization of morphisms and
short exact sequences. In February 2000, at Oberwolfach, Simson asked
whether wildness was equivalent to endo-wildness, as recorded by
Han \cite{Han2002}. Han gave a negative answer and established a
positive result for strict wildness. For a radical-square-zero algebra
over an algebraically closed field, he proved that strict wildness,
the existence of a wild hereditary factor algebra, and endo-wildness
are equivalent \cite[Theorem~2]{Han2002}. The hereditary-factor
criterion for strict wildness had been obtained in
\cite{Han2001}.

The general converse for strict wildness was raised in
\cite[Problem~5.2]{Simson2002}; its attribution and open status are
explicitly recorded in \cite[p.~5]{ArnoldSimson2005}.
Arnold and Simson proved the corresponding equivalence for the
category of finite-dimensional filtered representations of a finite
poset with a unique maximal element, over an arbitrary field
\cite[Theorem~2.4]{ArnoldSimson2005}.
Their term \emph{fully \(k\)-wild} uses the fixed-field definition
of strict wildness adopted here. In the same setting,
\cite[Lemma~2.2(b)]{ArnoldSimson2005} relates fully faithful
embeddings to exact fully faithful embeddings.
An abstract derivation of the fixed endomorphism criterion from
this lemma and Cabanes's theorem is given in
Appendix~\ref{sec:abstract-route}, with the exact-image convention
used in \cite[Corollary~5.10 and the proof of Theorem~6.11(a)]{Simson2001}.

Kasjan subsequently studied exact embeddings obtained by
substitution into matrices over \(k\langle x,y\rangle\).
For a finite collection of affine matrices, each having at most
one column with nonconstant entries, he constructed a fully
faithful exact substitution after which each image is a direct
summand of a finite free module
\cite[Theorem~4.2]{Kasjan2006}. He applied this construction to
transfer full wildness from prinjective modules to filtered
representations of posets \cite[Theorem~2.9 and Section~5]{Kasjan2006}.
These results provide an earlier setting in which the exactness
of matrix-image constructions is established by changing the
free-algebra source.

The finite-module condition is also part of the broader study of
endomorphism realization for large modules and of realizations
modulo nilpotent ideals \cite{Simson2003,Simson2005}.
Schr\"oer's \emph{Atlas of finite-dimensional
algebras}, dated December 29, 2023, records precisely the equivalence
of \textup{(i)} and \textup{(ii)} as Conjecture~2.11
\cite[pp.~41--42]{Schroer2023}. Theorem~\ref{thm:main} proves that
statement over its given ground field.

The endomorphism algebra in \textup{(iii)} supplies the categorical
part of the proof. Cabanes showed that a selfinjective endomorphism
algebra determines a full subcategory equivalent to its module
category \cite[Theorem~2 and Lemma~5]{Cabanes1990}.
Linckelmann discusses this equivalence and its relation to exact
subcategories in \cite[Section~8]{Linckelmann2024}.
For a symmetric algebra, we express Cabanes's construction as the
image of a natural operator defined by dual bases. This gives a
fully faithful functor with a single matrix formula.
The construction of full embeddings from orthogonal modules and
their extension classes goes back to Ringel \cite{Ringel1976};
see also \cite[Sections~2.6--2.7]{Kasjan2006}.
Section~\ref{sec:extensions} gives the required Hom calculations.

The exactness argument uses ranks of matrix evaluations.
The regularity lemma for tensor blow-ups, proved by
Ivanyos, Qiao and Subrahmanyam and given a generic-division-algebra
proof by Derksen and Makam \cite[Proposition~1.7 and Section~2.3]{DerksenMakam2018},
implies that the maximum rank at size \(n\), divided by \(n\), is an
integer. These integers have an attained maximum.
On extensions of two representations attaining that maximum, the
rank is additive. The corresponding image functor therefore
preserves short exact sequences.

Over an infinite field, a determinant of explicitly chosen words
produces two absolutely simple representations of maximum rank.
Over a finite field, we choose representations over a finite
extension with disjoint Galois orbits and then restrict scalars.
Their extension spaces contain Frobenius-semilinear components.
One such component, together with five ordinary components, forces
all morphisms in the constructed three-Kronecker subcategory to be
defined over \(k\). This yields a fully faithful exact functor over
the original field. A finite-dimensional tensor realization then
gives the right finite-free bimodule in \textup{(iv)}.

All algebras below are associative with identity, and all modules
are unital. Algebra homomorphisms and functors are \(k\)-linear.
For any \(k\)-algebra \(D\), the notation \(\modu D\) denotes its
finite-dimensional left modules, including when \(D\) is
infinite-dimensional. Tensor products without a subscript are over
\(k\). Composition is the multiplication in endomorphism algebras.
For a finite-dimensional \(k\)-vector space \(V\), put
\(V^*=\Hom_k(V,k)\).
For a module \(V\), the operators \(x_V,y_V\) denote the actions of
the two generators of \(R\).
We write \(\kk\) for an algebraic closure of \(k\).

\section{Extensions and full embeddings}\label{sec:extensions}

We first give the extension calculations used in both directions
of Theorem~\ref{thm:main}.

\subsection{Extensions over the free algebra}

Let \(S,T\in\modu R\), and put \(H=\Hom_k(T,S)\).
Define
\begin{equation}\label{eq:delta}
 \delta:H\longrightarrow H^2,\qquad
 \delta(u)=(x_Su-ux_T,\;y_Su-uy_T).
\end{equation}
There is an exact sequence
\begin{equation}\label{eq:hom-ext}
 0\longrightarrow\Hom_R(T,S)\longrightarrow H
 \xrightarrow{\delta}H^2
 \longrightarrow\Ext^1_R(T,S)\longrightarrow0.
\end{equation}
Indeed, an extension of \(T\) by \(S\) splits as a sequence of
\(k\)-vector spaces. In a splitting, its generator actions are
\begin{equation}\label{eq:extension-matrix}
 z\longmapsto
 \begin{pmatrix}z_S&c_z\\0&z_T\end{pmatrix},
 \qquad z=x,y,\qquad (c_x,c_y)\in H^2.
\end{equation}
Every pair \((c_x,c_y)\) defines an \(R\)-module, since \(R\) is free.
Changing the splitting by \(u:T\to S\) changes the pair by
\(\delta(u)\), with the sign determined by the direction of the
change. Equivalence classes of extensions are therefore
\(H^2/\im\delta\). Addition of the upper-right blocks represents
Baer addition, so this identification is \(k\)-linear.
Finally, \(\ker\delta=\Hom_R(T,S)\), proving
\eqref{eq:hom-ext}.

\begin{lemma}\label{lem:orthogonal}
Suppose
\[
 \End_R(S)=\End_R(T)=k,\qquad
 \Hom_R(S,T)=\Hom_R(T,S)=0.
\]
If \(\dim_k\Ext^1_R(T,S)\geq r\), there is a fully faithful exact
\(k\)-linear functor
\[
                  J:\modu C_r\longrightarrow\modu R
\]
whose values are extensions of finite direct sums of \(T\) by
finite direct sums of \(S\).
\end{lemma}

\begin{proof}
Choose representatives \(c_i=(c_i^x,c_i^y)\in H^2\) of \(r\)
linearly independent extension classes.
A left \(C_r\)-module is a tuple
\((V,W;a_1,\ldots,a_r)\), where \(a_i:V\to W\).
On
\[
                   (S\tensor W)\oplus(T\tensor V)
\]
define the action of \(z=x,y\) by
\begin{equation}\label{eq:ordinary-J}
 \begin{pmatrix}
 z_S\tensor1_W&\displaystyle\sum_{i=1}^r c_i^z\tensor a_i\\
 0&z_T\tensor1_V
 \end{pmatrix}.
\end{equation}
For a morphism \((f:V\to V',g:W\to W')\), set
\[
                   J(f,g)=
                   \operatorname{diag}(1_S\tensor g,1_T\tensor f).
\]
The equations \(ga_i=a_i'f\) verify that this is an \(R\)-map.
They also show directly that these assignments form a \(k\)-linear
functor.

Let \(h\) be an arbitrary \(R\)-map between two objects of
\eqref{eq:ordinary-J}. The composite from the \(S\)-submodule of
its source to the \(T\)-quotient of its target is zero. Thus \(h\)
has upper block triangular form. Its diagonal blocks are
\(1_S\tensor g\) and \(1_T\tensor f\), because the endomorphism
algebras of \(S,T\) are \(k\). Write its upper-right block as \(u\).
The two generator equations give
\[
 \delta(u)=
       \sum_{i=1}^r c_i\tensor(ga_i-a_i'f),
\]
where \(\delta\) acts entrywise on the multiplicity spaces.
Passing to the quotient in \eqref{eq:hom-ext}, independence of the
classes of the \(c_i\) gives \(ga_i=a_i'f\) for every \(i\).
The same displayed equation now gives \(\delta(u)=0\).
Since \(\Hom_R(T,S)=0\), all entries of \(u\) vanish.
Hence every \(h\) is uniquely \(J(f,g)\). This proves full
faithfulness.

A short exact sequence of \(C_r\)-modules is exact at both vertices.
Its image has the underlying sequence obtained by tensoring the
vertex sequences with \(S,T\) over \(k\) and taking their direct
sum. That sequence is exact. Thus \(J\) is exact.
\end{proof}

\begin{lemma}\label{lem:endo-realization}
For every finite-dimensional \(k\)-algebra \(E\), there is a
fully faithful exact \(k\)-linear functor
\(\modu E\to\modu R\). Consequently, there is a
finite-dimensional \(R\)-module \(V_E\) with
\(\End_R(V_E)\cong E\).
\end{lemma}

\begin{proof}
For the zero algebra, use the zero functor and \(V_E=0\).
Assume \(E\ne0\).
Choose algebra generators \(g_1,\ldots,g_d\) of \(E\), padding
the list to have \(d\geq1\). Put \(m=\max\{2,d+1\}\).
Let \(S_0\) be the one-dimensional module with \(x=y=0\).
On \(T_0=k^m\), let
\[
 x_{T_0}=J_m=\sum_{i=1}^{m-1}E_{i,i+1},
 \qquad y_{T_0}=E_{m,1},
\]
where \(E_{ij}\) are the matrix units. For \(1\leq i,j\leq m\),
\begin{equation}\label{eq:matrix-units}
             J_m^{m-i}E_{m,1}J_m^{j-1}=E_{ij}.
\end{equation}
Thus the two generators act through the whole algebra
\(\Mat_m(k)\). The module \(T_0\) is simple and
\(\End_R(T_0)=k\); the same endomorphism statement holds for \(S_0\).
Their different dimensions make them nonisomorphic simple modules,
so both cross-Hom spaces vanish.
By \eqref{eq:hom-ext},
\[
                    \dim_k\Ext^1_R(T_0,S_0)=m.
\]
Lemma~\ref{lem:orthogonal} gives a fully faithful exact functor
\(\modu C_{d+1}\to\modu R\).

For \(V\in\modu E\), consider the \(C_{d+1}\)-module
with vertex spaces \(V,V\) and arrows
\[
                    1_V,\ g_{1,V},\ldots,g_{d,V},
\]
where \(g_{i,V}\) is the action of \(g_i\) on \(V\).
Send an \(E\)-map \(h\) to the pair \((h,h)\).
Any morphism between two such representations has equal vertex
components by the first arrow. The other arrows say exactly that
the common component intertwines the actions of all generators, and
hence is \(E\)-linear. Thus this functor is fully faithful.
It is exact because its two vertex sequences are copies of the
input sequence. Composing with the preceding functor to
\(\modu R\) proves the first assertion.

Apply that assertion to \(E^{\op}\) and to its regular left
module. Its endomorphism algebra is
\[
                \End_{E^{\op}}(E^{\op})\cong E.
\]
The fully faithful functor preserves this algebra and gives \(V_E\).
\end{proof}

\subsection{From a finite source to a finite-free bimodule}

For later use, let \(L\) be the \(C\)--\(R\)-bimodule whose vertex
right modules are
\[
                       e_1L=e_2L=R_R
\]
and whose three arrow maps are left multiplication by \(1,x,y\).
Then
\begin{equation}\label{eq:standard-source}
 L\tensor_R V=(V,V;1_V,x_V,y_V).
\end{equation}
A morphism between two such representations has equal vertex
components by the first arrow, and the other arrows say that the
common component is \(R\)-linear. Hence \(L\tensor_R-\) is fully
faithful. It is exact because its underlying vector spaces are two
copies of the input.

\begin{lemma}\label{lem:finite-free}
If there is a fully faithful exact \(k\)-linear functor
\(H:\modu C\to\modu A\), then there is an \(A\)--\(R\)-bimodule,
free of finite positive rank on the right, whose tensor functor
\(\modu R\to\modu A\) is fully faithful and exact.
\end{lemma}

\begin{proof}
Put \(P=H({}_CC)\). For \(c\in C\), let \(r_c:C\to C\) be right
multiplication and define \(pc=H(r_c)(p)\).
The identity \(r_d\circ r_c=r_{cd}\) gives
\((pc)d=p(cd)\). These maps are \(A\)-linear, so \(P\) is an
\(A\)--\(C\)-bimodule.

For \(N\in\modu C\) and \(n\in N\), put
\(\ell_n:C\to N,\ a\mapsto an\). The map
\begin{equation}\label{eq:finite-EW}
 P\tensor_C N\longrightarrow H(N),\qquad
 p\tensor n\longmapsto H(\ell_n)(p)
\end{equation}
is balanced, because \(\ell_n\circ r_c=\ell_{cn}\).
It is natural in \(N\), and is an isomorphism for finite free
modules. Choose a finite free presentation
\(C^u\to C^v\to N\to0\). Both sides of \eqref{eq:finite-EW} are
right exact functors of \(N\), so the induced cokernel map is an
isomorphism. This proves \eqref{eq:finite-EW} for every \(N\).

In particular, \(P\tensor_C-\) is exact on finite left modules.
Give \(P^*=\Hom_k(P,k)\) the left \(C\)-action
\((c\varphi)(p)=\varphi(pc)\).
The natural identification
\[
 \Hom_C(N,P^*)\cong(P\tensor_C N)^*
\]
shows that \(P^*\) is injective in the finite module category.
Finite-dimensional vector-space duality therefore makes \(P_C\)
projective. To see the last implication directly, dualize a finite
surjection \(C^r\twoheadrightarrow P\); its dual monomorphism into
\((C^r)^*\) splits by injectivity of \(P^*\), and dualizing that
splitting makes \(P\) a summand of \(C^r\).

Let \(I\subset C\) be the span of its three arrows. Then
\(I^2=0\) and \(C/I\cong k\times k\). Write the right
\(C/I\)-module \(P/PI\) as the direct sum of \(a\) copies of
the first vertex simple and \(b\) copies of the second.
Choose lifts of these basis vectors in \(Pe_1,Pe_2\).
They define a map
\(Q=(e_1C)^a\oplus(e_2C)^b\to P\) which is an isomorphism
modulo \(I\). Its cokernel \(D\) satisfies \(D=DI\), hence
\(D=DI^2=0\). The map is surjective and splits because \(P\)
is projective. Write \(Q\cong P\oplus N\). Taking quotients
modulo \(I\) gives \(N/NI=0\), and again \(I^2=0\) gives
\(N=0\). Consequently
\[
                       P_C\cong(e_1C)^a\oplus(e_2C)^b
\]
for nonnegative integers \(a,b\). Tensoring with \(L\) gives
\[
                 (P\tensor_C L)_R
                   \cong(e_1L)^a\oplus(e_2L)^b
                   \cong R_R^{a+b}.
\]
The rank is positive because \(H\) is faithful and \(C\ne0\).
The tensor functor of \(P\tensor_C L\) is naturally the composite
of \(H\) and \eqref{eq:standard-source}, so it is fully faithful
and exact.
\end{proof}

\section{Symmetric endomorphism algebras}\label{sec:cabanes}

This section proves the symmetric case of Cabanes's realization
theorem \cite{Cabanes1990} in a form with an explicit natural
matrix. Let \(M\in\modu A\), and identify
\[
                       B=\End_A(M)^{\op}.
\]
Give \(M\) its corresponding right \(B\)-action. If \(r_b\) is
the endomorphism corresponding to \(b\), then
\(mb=r_b(m)\) and \(r_{bb'}=r_{b'}\circ r_b\).
For every \(A\)-module \(N\), precomposition defines a left
\(B\)-action on \(\Hom_A(M,N)\):
\[
                       (b\cdot f)(m)=f(mb).
\]

Suppose \(B\) is symmetric. Thus there is a linear form
\(\lambda:B\to k\) for which \((b,c)\mapsto\lambda(bc)\) is
symmetric and nondegenerate. The map
\[
 B\longrightarrow B^*,\qquad
 b\longmapsto[c\mapsto\lambda(cb)]
\]
is a bimodule isomorphism, where
\((a\varphi b)(c)=\varphi(bca)\).
For a finite left \(B\)-module \(N\), evaluation at \(1\) gives
a natural isomorphism
\begin{equation}\label{eq:injective-cogenerator}
 \Hom_B(N,B^*)\longrightarrow N^*,\qquad
 f\longmapsto[n\mapsto f(n)(1)].
\end{equation}
Its inverse sends \(\ell\in N^*\) to
\(n\mapsto[c\mapsto\ell(cn)]\).
Vector-space duality is exact and separates nonzero vectors.
Consequently \(B^*\), and hence \(B\), is an injective cogenerator
in the finite left module category.

\subsection{The trace calculation}

For a column \(n=(n_1,\ldots,n_d)\in B^d\), define
\[
 f_n:M\longrightarrow M^d,\qquad
 f_n(m)=(mn_1,\ldots,mn_d).
\]
The identification
\begin{equation}\label{eq:free-Hom}
                 B^d\cong\Hom_A(M,M^d),\qquad n\mapsto f_n
\end{equation}
is left \(B\)-linear, since \(b\cdot f_n=f_{bn}\).
If \(\phi:B^d\to B^e\) is left \(B\)-linear, its coordinates have
the form
\[
                        \phi(n)_j=\sum_i n_i c_{ji}.
\]
The corresponding \(A\)-map \(a:M^d\to M^e\) is
\(a(m_1,\ldots,m_d)_j=\sum_i m_i c_{ji}\), and
\(a f_n=f_{\phi(n)}\).

For a left submodule \(N\subseteq B^d\), put
\[
                       \mathcal T(N)=\sum_{n\in N}f_n(M)
                                     \subseteq M^d.
\]

\begin{lemma}\label{lem:trace}
Under \eqref{eq:free-Hom},
\[
                       \Hom_A(M,\mathcal T(N))=N.
\]
For submodules \(N\subseteq B^d\), \(N'\subseteq B^e\), the induced
map
\[
 \Hom_A(\mathcal T(N),\mathcal T(N'))
       \longrightarrow\Hom_B(N,N')
\]
is an isomorphism.
\end{lemma}

\begin{proof}
Write \(H=\Hom_A(M,\mathcal T(N))\subseteq B^d\).
The definition gives \(N\subseteq H\). If \(H/N\ne0\), the
cogenerator property gives a nonzero map \(H/N\to B\).
Compose it with \(H\to H/N\) and extend the result to
\(\phi:B^d\to B\), using injectivity of \(B\).
Then \(\phi\) vanishes on \(N\) and is nonzero on \(H\).
Let \(a:M^d\to M\) be the corresponding map.
For \(n\in N\), \(a f_n=f_{\phi(n)}=0\), so \(a\) vanishes on
\(\mathcal T(N)\). Every \(f_h\), \(h\in H\), has image in that
submodule, whence \(a f_h=0\) and \(\phi(h)=0\).
This is a contradiction, and \(H=N\).

Now take a \(B\)-map \(h:N\to N'\). Its composite with
\(N'\hookrightarrow B^e\) extends to \(B^d\to B^e\), since \(B^e\)
is injective. The corresponding \(A\)-map \(M^d\to M^e\) sends
\(f_n(M)\) into \(f_{h(n)}(M)\). Its restriction therefore maps
\(\mathcal T(N)\) into \(\mathcal T(N')\) and induces \(h\).
Conversely, a map on the two trace modules which induces zero on
\(\Hom_A(M,-)\) vanishes on every \(f_n(M)\), and hence on their
sum. This proves both injectivity and surjectivity of the Hom map.
It also proves that the restriction is independent of the chosen
extension.
\end{proof}

\subsection{A natural image formula}

Choose a basis \(b_1,\ldots,b_s\) of \(B\) and its
\(\lambda\)-dual basis \(b_1^\vee,\ldots,b_s^\vee\), with
\[
                         \lambda(b_i^\vee b_j)=\delta_{ij}.
\]
For every \(c\in B\),
\begin{equation}\label{eq:dual-expansion}
                         c=\sum_i\lambda(cb_i)b_i^\vee.
\end{equation}
The linear isomorphism
\[
 B\tensor B\longrightarrow\Hom_k(B,B),\qquad
 u\tensor v\longmapsto[c\mapsto\lambda(cu)v]
\]
and \eqref{eq:dual-expansion} give the identity
\begin{equation}\label{eq:casimir}
                    \sum_i b b_i\tensor b_i^\vee
                       =\sum_i b_i\tensor b_i^\vee b.
\end{equation}
Both sides correspond to the map \(c\mapsto cb\).

For a left \(B\)-module \(N\), define
\begin{equation}\label{eq:canonical-j}
 j_N:N\longrightarrow B\tensor N,\qquad
 j_N(n)=\sum_i b_i\tensor b_i^\vee n.
\end{equation}
The first tensor factor carries the left \(B\)-action.
Identity \eqref{eq:casimir} proves \(B\)-linearity.
The isomorphism
\[
 B\tensor N\longrightarrow\Hom_k(B,N),\qquad
 u\tensor n\longmapsto[c\mapsto\lambda(cu)n]
\]
sends \(j_N(n)\) to \(c\mapsto cn\). Evaluation at \(1\) therefore
proves that \(j_N\) is injective.

There is also a natural identification
\[
 B\tensor N\cong\Hom_A(M,M\tensor N),\qquad
 b\tensor n\longmapsto[m\mapsto mb\tensor n].
\]
Under this identification, the trace of \(j_N(N)\) is the image
of the \(A\)-linear operator
\begin{equation}\label{eq:theta}
 \Theta_N:M\tensor N\longrightarrow M\tensor N,\qquad
 \Theta_N(m\tensor n)=\sum_i mb_i\tensor b_i^\vee n.
\end{equation}
Indeed, for each fixed \(n\), the evaluation of \(j_N(n)\) at \(m\)
is exactly the right-hand side of \eqref{eq:theta}; their images
span both sides. Put
\begin{equation}\label{eq:G}
                         G(N)=\im\Theta_N.
\end{equation}
For a \(B\)-map \(h:N\to N'\), the equality
\[
              (1_M\tensor h)\Theta_N
                       =\Theta_{N'}(1_M\tensor h)
\]
defines \(G(h)\) by restriction of \(1_M\tensor h\).

\begin{proposition}\label{prop:image-G}
The assignments in \eqref{eq:G} define a fully faithful \(k\)-linear
functor \(G:\modu B\to\modu A\).
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:trace} to the canonical embeddings
\(j_N:N\hookrightarrow B\tensor N\). It gives
\[
                 \Hom_A(M,G(N))=j_N(N)\cong N.
\]
Under these identifications, the map induced by \(G(h)\) is
exactly \(h\), by the naturality of \(j_N\). The second assertion
of Lemma~\ref{lem:trace} identifies all the Hom spaces for these
specified maps. Thus \(G\) is fully faithful.
\end{proof}

\section{Ranks of matrix evaluations}\label{sec:ranks}

Let \(U\) be a finite-dimensional \(A\)-module, and choose
\(\Delta_0,\Delta_x,\Delta_y\in\End_A(U)\).
For \(V\in\modu R\), set
\begin{equation}\label{eq:Delta}
 \Delta_V=\Delta_0\tensor1_V+
                  \Delta_x\tensor x_V+\Delta_y\tensor y_V
            \quad\text{on }U\tensor V,
 \qquad F(V)=\im\Delta_V.
\end{equation}
For a morphism \(h\), let \(F(h)\) be the restriction of
\(1_U\tensor h\). This is a \(k\)-linear functor because
\(\Delta\) is natural, and its images are \(A\)-submodules.

Fix a basis of \(U\), put \(t=\dim_kU\), and regard the coefficients
as \(t\times t\) matrices. For \(n\geq1\), define
\begin{equation}\label{eq:rn}
 r_n=\max_{X,Y\in\Mat_n(\kk)}
          \rank_{\kk}(\Delta_0\tensor I_n+
                         \Delta_x\tensor X+\Delta_y\tensor Y).
\end{equation}

\begin{lemma}\label{lem:rank-regularity}
For every \(n\geq1\), the integer \(r_n\) is divisible by \(n\).
There is an integer \(\rho\in\{0,\ldots,t\}\) such that
\[
                    \rho=\max_{n\geq1}\frac{r_n}{n}.
\]
It is attained at some \(n_0\), and
\(r_{mn_0}=mn_0\rho\) for every positive integer \(m\).
For every field extension \(K/k\) and every finite-dimensional
\(K\langle x,y\rangle\)-module \(V\),
\begin{equation}\label{eq:global-rank-bound}
                    \rank_K\Delta_V\leq\rho\dim_KV.
\end{equation}
\end{lemma}

\begin{proof}
We use the classical generic division algebra theorem, in the form
stated in \cite[Theorem~2.5]{DerksenMakam2018}.
Over an infinite field, the algebra generated by generic
\(n\times n\) matrices on independent commuting entries has a
central localization which is a division algebra, embedded in
\(\Mat_n\) over the rational function field in those entries.
One may use countably many generic matrices and evaluate at the
first two. Adjoining the unused entries does not change ranks.

Apply the theorem over \(\kk\). At two generic matrices,
each block entry of
\(\Delta_0\tensor I_n+\Delta_x\tensor X+\Delta_y\tensor Y\)
belongs to this division algebra. Row and column elimination over
the division algebra transforms the \(t\times t\) block matrix to
\(\operatorname{diag}(I_s,0)\) for some \(s\).
The eliminating block matrices are invertible also after their
entries are viewed as \(n\times n\) matrices. The ordinary rank is
therefore \(sn\). The generic rank is the maximum in
\eqref{eq:rn}: all larger minors vanish identically, and a nonzero
minor of the generic rank has a nonzero value over the infinite
field \(\kk\). This proves \(n\mid r_n\), equivalently the
regularity assertion in
\cite[Proposition~1.7 and Section~2.3]{DerksenMakam2018}.

The values \(r_n/n\) belong to the finite set
\(\{0,\ldots,t\}\), so their maximum is attained.
A block direct sum of \(m\) maximizing pairs of size \(n_0\)
has rank \(m r_{n_0}\). The definition of the maximum gives
the opposite bound at size \(mn_0\), proving the asserted equality.
Finally, all minors of order greater than \(r_m\) in the generic
size-\(m\) evaluation vanish as polynomials over \(k\).
They therefore vanish after every specialization over every
field extension \(K/k\). Thus a size-\(m\) evaluation over \(K\)
has rank at most \(r_m\leq\rho m\), proving
\eqref{eq:global-rank-bound}.
\end{proof}

In particular, an attaining size \(n\) can be chosen with \(n\geq3\).
Fix such an \(n\). Let \(f(X,Y)\) be a nonzero minor of order
\(r_n\) in the generic evaluation. Its coefficients lie in \(k\).
If \(r_n=0\), put \(f=1\).

For \(0\leq i,j<n\), form the \(n^2\) matrices \(X^iYX^j\).
Choose an ordering of their entries, write them as columns, and let
\begin{equation}\label{eq:word-det}
             g(X,Y)=\det\bigl(\operatorname{vec}(X^iYX^j)
                                         \bigr)_{0\leq i,j<n}.
\end{equation}
Here \(\operatorname{vec}\) means this fixed entry-by-entry
identification of \(\Mat_n\) with a vector space of dimension \(n^2\).

\begin{lemma}\label{lem:word-det}
The polynomial \(g\) is nonzero over \(k\).
At every field-valued pair with \(fg\ne0\), the pair generates
the full matrix algebra and the evaluation of \(\Delta\) has
rank \(\rho n\).
\end{lemma}

\begin{proof}
Over \(\kk\), take
\(X=\operatorname{diag}(\lambda_1,\ldots,\lambda_n)\) with distinct
\(\lambda_i\), and let all entries of \(Y\) be \(1\).
If \(v_i=(\lambda_1^i,\ldots,\lambda_n^i)^{\mathsf t}\), then
\[
                         X^iYX^j=v_iv_j^{\mathsf t}.
\]
The vectors \(v_0,\ldots,v_{n-1}\) are a basis by the Vandermonde
determinant. Their outer products are a basis of the full matrix
space. Hence \(g\) is nonzero. At a point with \(g\ne0\), these
words span that matrix space, so the algebra generated by \(X,Y\)
is the full matrix algebra. The condition \(f\ne0\) gives rank at
least \(r_n=\rho n\), and \eqref{eq:global-rank-bound} gives
equality.
\end{proof}

\begin{lemma}\label{lem:rank-exactness}
Suppose \(S,T\in\modu R\) satisfy
\[
 \rank_k\Delta_S=\rho\dim_kS,\qquad
 \rank_k\Delta_T=\rho\dim_kT.
\]
Let \(\Filt(S,T)\) be the full subcategory of modules with a
finite filtration whose factors are isomorphic to \(S\) or \(T\),
including the zero module. Then
\begin{equation}\label{eq:rank-on-Filt}
                  \dim_kF(E)=\rho\dim_kE
                  \quad(E\in\Filt(S,T)).
\end{equation}
The functor \(F\) preserves every short exact sequence with all
three terms in \(\Filt(S,T)\).
\end{lemma}

\begin{proof}
Choose a basis of \(E\) adapted to its filtration. The matrices of
\(x_E,y_E\) are upper block triangular. After grouping the
\(U\)-copies by filtration factors, the same is true of
\(\Delta_E\). Its diagonal blocks are the corresponding
\(\Delta_S,\Delta_T\).
Choose a nonzero maximal square minor in each diagonal block.
The union of their row and column sets is an upper block
triangular square submatrix, whose determinant is the product of
the chosen nonzero determinants. It follows that
\[
                       \rank_k\Delta_E\geq\rho\dim_kE.
\]
The bound \eqref{eq:global-rank-bound} gives the reverse inequality,
and proves \eqref{eq:rank-on-Filt}.

For a short exact sequence
\(0\to E'\xrightarrow{i}E\xrightarrow{q}E''\to0\), the two copies
of \(U\tensor-\) give exact sequences, and the natural operators
\(\Delta\) give a commutative diagram between them.
The induced map \(F(i)\) is injective, being the restriction of
\(1_U\tensor i\). The map \(F(q)\) is surjective: to lift
\(\Delta_{E''}(v'')\), first lift \(v''\) to \(U\tensor E\), then
apply \(\Delta_E\). Their composite is zero. Finally,
\eqref{eq:rank-on-Filt} gives
\[
                  \dim F(E)=\dim F(E')+\dim F(E'').
\]
The kernel of \(F(q)\) has the dimension of the image of \(F(i)\).
This proves exactness at the middle term.
\end{proof}

\section{Exact embeddings for matrix images}\label{sec:exactification}

\begin{theorem}\label{thm:exactification}
Let \(F:\modu R\to\modu A\) be the image functor in
\eqref{eq:Delta}. If \(F\) is fully faithful, then there is a
fully faithful exact \(k\)-linear functor
\(\modu C\to\modu A\).
Consequently \(A\) has the finite-free strict-wildness witness of
Theorem~\ref{thm:main}\textup{(iv)}.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:exactification}]
\leavevmode\par
\subsection{Infinite fields}

Suppose \(k\) is infinite. A nonzero polynomial over \(k\) has a
nonzero value on an affine space over \(k\), by induction on the
number of variables and the one-variable root bound.
Use this fact to choose a pair \((X_S,Y_S)\) with \(fg\ne0\),
and put \(\alpha=\tr X_S\).
The polynomial
\[
                         f(X,Y)g(X,Y)(\tr X-\alpha)
\]
is nonzero, because \(\tr X-\alpha\) is a nonconstant linear
polynomial. Choose a second pair \((X_T,Y_T)\) at which it is
nonzero.

Let \(S,T\) be the corresponding \(R\)-modules.
Lemma~\ref{lem:word-det} shows that each pair generates
\(\Mat_n(k)\). Hence \(S,T\) are absolutely simple, with
endomorphism algebra \(k\). Their different \(x\)-traces make them
nonisomorphic. Thus both cross-Hom spaces vanish, and
\eqref{eq:hom-ext} gives
\[
                        \dim_k\Ext^1_R(T,S)=n^2\geq3.
\]
Lemma~\ref{lem:orthogonal} gives a fully faithful exact functor
\(J:\modu C\to\Filt(S,T)\).
Both modules attain the rank in Lemma~\ref{lem:rank-exactness},
so \(FJ\) is fully faithful and exact. Lemma~\ref{lem:finite-free}
proves the last assertion of Theorem~\ref{thm:exactification}
in this case.

\subsection{Finite-field points and restriction of scalars}
\label{subsec:finite-points}

Now let \(k=\mathbf F_q\). We continue to use the ranks defined
over \(\kk\) in \eqref{eq:rn}.
Choose a prime integer \(d>1\) so large that
\begin{equation}\label{eq:field-size}
                         q^d>\deg(fg)+q+d.
\end{equation}
Such primes exist, since primes are unbounded and \(q^d/d\)
tends to infinity.
Put \(K=\mathbf F_{q^d}\), and write \(\sigma(a)=a^q\).

We will use the following elementary polynomial fact. If a
polynomial over \(K\) has degree less than \(|K|\) in every
variable and vanishes on all of \(K^N\), then it is zero.
For one variable this is the root bound. For \(N>1\), hold the
first \(N-1\) variables fixed and use the root bound in the last
variable; each coefficient vanishes at all points of \(K^{N-1}\),
and induction finishes the proof. In particular, a nonzero
polynomial of total degree less than \(|K|\) has a nonzero value.

Apply this fact first to
\begin{equation}\label{eq:first-finite-point}
             f(X,Y)g(X,Y)\bigl((\tr X)^q-\tr X\bigr).
\end{equation}
It is a nonzero polynomial of degree less than \(q^d\).
Choose a \(K\)-point \((X_S,Y_S)\) where it is nonzero, and set
\(\alpha=\tr X_S\). Then \(\alpha\notin k\).
The extension \(K/k\) has prime degree, so
\(\alpha,\sigma(\alpha),\ldots,\sigma^{d-1}(\alpha)\) are
distinct.

For the second point use
\begin{equation}\label{eq:second-finite-point}
 f(X,Y)g(X,Y)\bigl((\tr X)^q-\tr X\bigr)
                  \prod_{j=0}^{d-1}(\tr X-\sigma^j(\alpha)).
\end{equation}
Every factor is nonzero as a polynomial. Its degree is less
than \(q^d\) by \eqref{eq:field-size}, so choose a \(K\)-point
\((X_T,Y_T)\) where it is nonzero. Its trace
\(\beta=\tr X_T\) lies outside \(k\) and outside the Frobenius
orbit of \(\alpha\).

Let \(S_K,T_K\) be the corresponding \(K\langle x,y\rangle\)-modules.
They are absolutely simple of dimension \(n\), with endomorphism
algebra \(K\), and
\begin{equation}\label{eq:finite-K-rank}
                  \rank_K\Delta_{S_K}
                   =\rank_K\Delta_{T_K}=\rho n.
\end{equation}
Their Frobenius twists are distinguished by the traces
\(\sigma^j(\alpha)\) and \(\sigma^j(\beta)\).
Within each list the twists are pairwise nonisomorphic, and the
two lists have no common isomorphism class.

Let \(S,T\) be the restrictions of \(S_K,T_K\) to \(R\). They have
dimension \(nd\) over \(k\). To describe scalar extension, let
\(p_\alpha(t)\in k[t]\) be the minimal polynomial of \(\alpha\).
Since \(k(\alpha)=K\), this polynomial has the distinct roots
\(\tau(\alpha)\), for \(\tau\in\Gal(K/k)\). The Chinese
remainder theorem applied to
\(K\tensor_k K\cong K[t]/(p_\alpha(t))\) gives the isomorphism
\[
 K\tensor_kK\longrightarrow\prod_{\tau\in\Gal(K/k)}K,
 \qquad a\tensor b\longmapsto(a\tau(b))_\tau.
\]
This yields
\begin{equation}\label{eq:Galois-decomposition}
 K\tensor_k S\cong
       \bigoplus_{\tau\in\Gal(K/k)}S_K^\tau,\qquad
 K\tensor_k T\cong
       \bigoplus_{\tau\in\Gal(K/k)}T_K^\tau,
\end{equation}
where a superscript \(\tau\) means applying \(\tau\) to both
generator matrices.

Each module in \eqref{eq:Galois-decomposition} is a direct sum
of pairwise nonisomorphic simple modules. Every submodule is the
sum of a subset of these summands. If \(N\subseteq S\) is an
\(R\)-submodule, then \(K\tensor N\) is stable under the canonical
semilinear Galois action. This action permutes the summands
transitively. Its subset of summands is therefore empty or the
whole set. Scalar extension is faithful, so \(N=0\) or \(N=S\).
Thus \(S\) is simple, and the same proof applies to \(T\).

For finite-dimensional representations, Hom commutes with scalar
extension: it is the kernel of the two linear equations
expressing commutation with \(x\) and \(y\), and a field extension
preserves kernels. Applying this to
\eqref{eq:Galois-decomposition} gives
\begin{equation}\label{eq:finite-Homs}
 \Hom_R(S,T)=\Hom_R(T,S)=0,\qquad
                    \End_R(S)=\End_R(T)=K.
\end{equation}
For the endomorphism assertion, the scalar action embeds \(K\)
into each endomorphism algebra. The corresponding dimension over
\(k\) is \(d\), because after extension to \(K\) there are \(d\)
distinct absolutely simple summands. The embedded \(K\) already
has this dimension, which proves the equality with its specified
scalar action.

Restriction of a \(K\)-linear map multiplies its rank by \(d\).
Since the coefficient matrices of \(\Delta\) lie in \(k\),
\eqref{eq:finite-K-rank} gives
\[
                    \rank_k\Delta_S=\rank_k\Delta_T
                                      =\rho nd.
\]
Lemma~\ref{lem:rank-exactness} consequently makes \(F\) exact on
\(\Filt(S,T)\).

\subsection{The semilinear extension components}
\label{subsec:semilinear}

Retain the \(K\)-vector space structures on \(S,T\), each of
dimension \(n\). For \(\tau\in\Gal(K/k)\), let
\[
 H_\tau=\{u\in\Hom_k(T,S):u(bt)=\tau(b)u(t)
                         \text{ for }b\in K,\ t\in T\}.
\]
This is a left \(K\)-vector space of dimension \(n^2\), and
\begin{equation}\label{eq:semilinear-H}
                        \Hom_k(T,S)=\bigoplus_\tau H_\tau.
\end{equation}
Here is an explicit justification. The \(d\) maps
\(a\mapsto a^{q^j}\), \(0\leq j<d\), are linearly independent
over \(K\): a nontrivial linear combination is a polynomial of
degree at most \(q^{d-1}<q^d\) and cannot vanish on all of \(K\).
The \(K\)-dimension of \(\Hom_k(K,K)\), with scalar multiplication
in the target, is \(d\), so these maps form a basis. Choosing
\(K\)-bases of \(S,T\) and applying this to every matrix entry
proves \eqref{eq:semilinear-H}.

The differential \(\delta\) in \eqref{eq:delta} maps each
\(H_\tau\) into \(H_\tau^2\), because the generator actions on \(S,T\) are
\(K\)-linear. Its restriction is \(K\)-linear and injective,
by \eqref{eq:finite-Homs}. Thus
\begin{equation}\label{eq:semilinear-Ext}
 \Ext^1_R(T,S)=\bigoplus_\tau E_\tau,\qquad
 E_\tau=H_\tau^2/\delta(H_\tau),\qquad
                         \dim_KE_\tau=n^2.
\end{equation}
The left and right actions of \(K\) come from the scalar
endomorphisms of \(S,T\). On actual representatives
\(c\in H_\tau^2\) they satisfy
\begin{equation}\label{eq:semilinear-relation}
                              cb=\tau(b)c
                              \qquad(b\in K).
\end{equation}

Choose representatives
\[
                c_0,c_p,c_1,c_2,c_3\in H_{\id}^2
\]
of five \(K\)-linearly independent classes in \(E_{\id}\).
This is possible because \(n\geq3\).
Choose \(c_\sigma\in H_\sigma^2\) representing a nonzero class
in \(E_\sigma\).
The two components are distinct because \(d>1\).
Each representative satisfies \eqref{eq:semilinear-relation}
as an equality of maps.
Write \(c_j=(c_j^x,c_j^y)\) for these representatives, where
\(j\in\{0,p,1,2,3,\sigma\}\).

\subsection{A three-Kronecker subcategory over the original field}
\label{subsec:finite-embedding}

For \((V,W;a_1,a_2,a_3)\in\modu C\), put \(Z=V\oplus W\).
Let \(p_Z\in\End_k(Z)\) be given by \(p_Z(v,w)=(v,0)\), and let
\[
                   a_i^\sharp=
                   \begin{pmatrix}0&0\\a_i&0\end{pmatrix}
                   \quad\text{on }Z.
\]
Write \(a=(a_1,a_2,a_3)\), and define \(J(V,W;a)\) on the \(k\)-vector space
\((S\tensor Z)\oplus(T\tensor Z)\).
For \(z=x,y\), prescribe the generator action
\begin{equation}\label{eq:finite-J}
 \begin{pmatrix}z_S\tensor1_Z&\Gamma_z\\0&z_T\tensor1_Z\end{pmatrix},
 \qquad
 \Gamma_z=c_0^z\tensor1_Z+c_p^z\tensor p_Z
             +\sum_{i=1}^3c_i^z\tensor a_i^\sharp
             +c_\sigma^z\tensor1_Z.
\end{equation}
For a Kronecker morphism \((f,g)\), put \(h=f\oplus g\) and
\[
                     J(f,g)=
                  \operatorname{diag}(1_S\tensor h,1_T\tensor h).
\]
The identities \(hp_Z=p_{Z'}h\) and
\(ha_i^\sharp=(a_i')^\sharp h\) prove that this is an \(R\)-map,
so \(J\) is a \(k\)-linear functor. Its values lie in
\(\Filt(S,T)\).

We check every Hom space. Let
\(u:J(V,W;a)\to J(V',W';a')\) be an \(R\)-map.
By \(\Hom_R(S,T)=0\), it preserves the \(S\)-submodule and has
upper block triangular form. Choose \(k\)-bases in the
multiplicity spaces. Its induced diagonal maps have coefficient
matrices
\[
                         P,Q\in\Mat_{\dim Z',\,\dim Z}(K)
\]
by \eqref{eq:finite-Homs}. View the matrices of \(p_Z,a_i^\sharp\)
over \(K\) in these bases. Let \(v\) be the upper-right block,
and put \(\Gamma=(\Gamma_x,\Gamma_y)\), with \(\Gamma'\)
defined by the target representation. The generator equations give
\begin{equation}\label{eq:compatibility-cochain}
                             \delta(v)=P\Gamma-\Gamma'Q
\end{equation}
as a pair of cochains. The coefficient action of \(P\) is through
\(S\); that of \(Q\) is through \(T\).

For a \(\tau\)-semilinear representative, moving a scalar through
its right side replaces it by \(\tau\) of that scalar, by
\eqref{eq:semilinear-relation}. Pass
\eqref{eq:compatibility-cochain} to the quotient
\eqref{eq:semilinear-Ext}. Write \([c]\) for the extension
class of a representative \(c\). For every row index \(\mu\)
and column index \(\nu\), its \(E_{\id}\)-component is
\begin{align*}
0={}&(P-Q)_{\mu\nu}[c_0]
 +(Pp_Z-p_{Z'}Q)_{\mu\nu}[c_p]\\
 &+\sum_{i=1}^3
   \bigl(Pa_i^\sharp-(a_i')^\sharp Q\bigr)_{\mu\nu}[c_i].
\end{align*}
Independence of these five classes yields
\begin{equation}\label{eq:finite-Hom-equations}
 P=Q,\qquad Pp_Z=p_{Z'}Q,\qquad
                   Pa_i^\sharp=(a_i')^\sharp Q\quad(1\leq i\leq3).
\end{equation}
The \(E_\sigma\)-component is
\((P-\sigma(Q))_{\mu\nu}[c_\sigma]=0\).
Since \([c_\sigma]\ne0\), it gives
\begin{equation}\label{eq:Frob-Hom}
                                  P=\sigma(Q),
\end{equation}
where \(\sigma\) acts entrywise.
The first equation of \eqref{eq:finite-Hom-equations} and
\eqref{eq:Frob-Hom} show that every entry of \(P=Q\) lies in
the fixed field \(k\).
The projection equation then forces \(P\) to be block diagonal,
say \(P=f\oplus g\), relative to \(V\oplus W\) and
\(V'\oplus W'\). The remaining equations are exactly
\[
                              ga_i=a_i'f
                              \qquad(1\leq i\leq3).
\]
For these \(k\)-linear \(f,g\), all the coefficient differences
in \eqref{eq:finite-J} vanish as actual cochains.
Equation \eqref{eq:compatibility-cochain} therefore reduces to
\(\delta(v)=0\). Each entry of \(v\) is an \(R\)-map \(T\to S\),
so \(v=0\) by \eqref{eq:finite-Homs}.
This proves that every \(u\) is uniquely \(J(f,g)\), and hence
that \(J\) is fully faithful.

A short exact sequence of \(C\)-modules is exact on \(V\), on
\(W\), and therefore on \(Z\). The underlying sequence obtained
from \eqref{eq:finite-J} is the direct sum of its tensor products
with \(S,T\) over \(k\), so it is exact.
Thus \(J:\modu C\to\Filt(S,T)\) is exact.
The restriction of \(F\) to that category is exact by
Lemma~\ref{lem:rank-exactness}, and \(F\) is fully faithful by
hypothesis. Hence \(FJ\) is fully faithful and exact.
Lemma~\ref{lem:finite-free} supplies the finite-free bimodule.
This completes the proof of Theorem~\ref{thm:exactification}
for finite fields and therefore for all fields.
\end{proof}

\section{Proof of the main theorem}\label{sec:main-proof}

Write the three arrows of \(K_3\) as \(a_1,a_2,a_3:1\to2\),
with the left-module convention
\(a_j=e_2a_je_1\).
The algebra \(C=kK_3\) has basis
\[
                            e_1,e_2,a_1,a_2,a_3.
\]
There are no paths of length two, so \(\dim_kC=5\).
The \(C\)-bimodule structure on \(C^*\) is
\((cfd)(z)=f(dzc)\). It makes the product
\[
                (c,f)(d,g)=(cd,cg+fd)
\]
on \(B=C\oplus C^*\) associative, with identity \((1_C,0)\):
for the three factors \((c,f),(d,g),(e,h)\), both associations
of their product have components
\[
                         cde,\qquad cdh+cge+fde.
\]
The form
\[
                            \lambda(c,f)=f(1_C)
\]
satisfies
\begin{equation}\label{eq:trivial-symmetric}
              \lambda\bigl((c,f)(d,g)\bigr)=g(c)+f(d).
\end{equation}
It is symmetric. If \(c\ne0\), choose \(g\) with \(g(c)\ne0\);
if \(f\ne0\), choose \(d\) with \(f(d)\ne0\).
Thus the form is nondegenerate, and \(B\) is symmetric of
dimension ten.

Assume condition \textup{(iii)} of Theorem~\ref{thm:main}.
Use its algebra isomorphism to regard \(M\) as an \(A\)--\(B\)-
bimodule. Proposition~\ref{prop:image-G} gives the fully faithful
functor \(G:\modu B\to\modu A\).
Regard \(L\) from \eqref{eq:standard-source} as a \(B\)--\(R\)-
bimodule via the projection \(B\twoheadrightarrow C\).
Inflation through this projection preserves all morphisms and
short exact sequences, because \(C^*\) acts by zero.
It follows that
\[
                         F=G(L\tensor_R-)
\]
is fully faithful.

We identify its matrix formula. Write
\(e_1^*,e_2^*,a_1^*,a_2^*,a_3^*\) for the basis of \(C^*\)
dual to the displayed basis of \(C\).
By \eqref{eq:trivial-symmetric}, the \(\lambda\)-dual of
\((c,0)\) is \((0,c^*)\), and conversely, for each of these
five basis elements \(c\).
In \eqref{eq:theta}, the terms with \(C^*\) acting on \(L\tensor_RV\)
are zero. For each basis element \(c\), the surviving term is
\(r_{(0,c^*)}\tensor c|_{L\tensor_R V}\), where
\(r_b(m)=mb\). Each \(r_b\) is \(A\)-linear. On
\[
                   M\tensor(L\tensor_RV)
                     \cong(M\oplus M)\tensor V
\]
this is the evaluation of the fixed affine matrix
\begin{equation}\label{eq:final-affine}
 \Delta(x,y)=
 \begin{pmatrix}
 r_{(0,e_1^*)}&0\\
 r_{(0,a_1^*)}+r_{(0,a_2^*)}x+r_{(0,a_3^*)}y&r_{(0,e_2^*)}
 \end{pmatrix}.
\end{equation}
Its coefficients belong to \(\End_A(M\oplus M)\).
Moreover, the specified maps of \(F\) are the restrictions of
\(1_{M\oplus M}\tensor h\), by the naturality in
Proposition~\ref{prop:image-G}. Thus \(F\) satisfies every
hypothesis of Theorem~\ref{thm:exactification}.
That theorem proves \textup{(iv)}.

Condition \textup{(iv)} implies \textup{(i)} by the definition of
strict wildness. If \textup{(i)} holds, apply its fully faithful
functor to \(V_E\) from Lemma~\ref{lem:endo-realization}.
The resulting finite-dimensional \(A\)-module has endomorphism
algebra \(E\), proving \textup{(ii)}.
Finally, \textup{(ii)} realizes the particular finite-dimensional
algebra \(B^{\op}\), which is exactly \textup{(iii)}.
All four conditions are equivalent, completing the proof of
Theorem~\ref{thm:main}.

\appendix
\section{An abstract exactification argument}\label{sec:abstract-route}

Arnold and Simson \cite[Lemma~2.2(b)]{ArnoldSimson2005} state the
following exactification principle. If \(\mathcal D\) is a full
exact \(k\)-subcategory of the category of filtered representations
of a finite poset with a unique maximal element, and every
\(\modu E\), for \(E\) a finite-dimensional \(k\)-algebra,
admits a fully faithful \(k\)-linear functor to \(\mathcal D\),
then each admits such a functor that is exact.
We record its application to the endomorphism criterion.

Here each full image is equipped with the short exact sequences
induced from the ambient category, and its inclusion is exact.
This exact-image convention occurs in
\cite[p.~11]{ArnoldSimson2005} and, for subcategories induced
by algebra quotients, in \cite[Corollary~5.10 and the proof of
Theorem~6.11(a)]{Simson2001}. In the construction below these
sequences are precisely the transported abelian exact structure.
Passing to opposite algebras identifies the right-module
convention of the cited statement with the present one.

Choose algebra generators \(u_1,\ldots,u_s\) of \(A\), with
\(s\geq1\). Let \(\mathcal P_s\) be the poset with elements
\(0,1,\ldots,s+2,\infty\), whose only strict relations are
\(i<\infty\). A finite-dimensional filtered representation of
this poset is a vector space \(W_\infty\) with subspaces
\(W_i\subseteq W_\infty\) for \(0\leq i\leq s+2\).
A morphism is a linear map at \(\infty\) preserving all these
subspaces. Denote this category by
\(\operatorname{fpr}(\mathcal P_s,k)\).
Short exact sequences are exact at each vertex.

Define a functor \(Q:\modu A\to\operatorname{fpr}(\mathcal P_s,k)\)
by assigning to \(V\) the following subspaces of \(V\oplus V\):
\[
\begin{aligned}
 Q(V)_\infty&=V\oplus V,\\
 Q(V)_0&=V\oplus0,\qquad Q(V)_1=0\oplus V,\\
 Q(V)_2&=\{(v,v):v\in V\},\\
 Q(V)_{i+2}&=\{(v,u_iv):v\in V\}\qquad(1\leq i\leq s).
\end{aligned}
\]
For an \(A\)-map \(h:V\to V'\), put \(Q(h)=h\oplus h\).
Conversely, a map preserving the two coordinate subspaces is
\(h_1\oplus h_2\). Preserving the diagonal gives \(h_1=h_2=h\).
Preserving the graph of each \(u_i\) gives
\(h(u_iv)=u_ih(v)\) for every \(v\in V\).
These are exactly the conditions that \(h\) be \(A\)-linear.
Thus \(Q\) is fully faithful.

At every finite vertex the resulting vector space and its maps
identify with \(V\) and \(h\); at \(\infty\) they are their
twofold direct sums. Consequently \(Q\) preserves short exact
sequences. It also reflects them, since a sequence whose twofold
direct sum is exact is itself exact: kernels and images of the
direct-sum maps are the direct sums of their kernels and images.
Let \(\mathcal D\) be the full essential image of \(Q\).
It is equivalent to \(\modu A\), and the just verified
reflection shows that this is an equivalence with its inherited
exact structure.

Assume \(\End_A(M)^{\op}\cong T(kK_3)\).
Proposition~\ref{prop:image-G}, inflation along
\(T(kK_3)\twoheadrightarrow kK_3\), and
\eqref{eq:standard-source} give a fully faithful \(k\)-linear
functor \(F:\modu R\to\modu A\).
For every finite-dimensional \(k\)-algebra \(E\),
Lemma~\ref{lem:endo-realization} gives a fully faithful exact
functor \(\modu E\to\modu R\).
Composing with \(QF\) supplies the fully faithful functors to
\(\mathcal D\) required by the cited exactification principle.
Taking \(E=C\), that principle gives a fully faithful exact
functor \(\modu C\to\mathcal D\).
The inverse equivalence to \(Q\) is exact by reflection, so
composition gives a fully faithful exact functor
\(\modu C\to\modu A\). Lemma~\ref{lem:finite-free} yields
the right finite-free bimodule in Theorem~\ref{thm:main}.
This is the abstract argument supplied by the earlier
exactification statement. Sections~\ref{sec:cabanes}--\ref{sec:main-proof}
give the matrix-rank construction over every field.

\clearpage
\endgroup

\clearpage
\part{Happel and Zacharia's fixed-quiver dimension question (2012)}
\begingroup
\CollectedLocalContents{hz}
\setlist{itemsep=3pt,topsep=5pt}
\section{Introduction}\label{sec:introduction}

Let $k$ be a field and let $Q$ be a finite quiver. Write $kQ$ for its path
algebra and $\mathfrak a_Q$ for the ideal generated by its arrows. An ideal
$I$ is admissible if $\mathfrak a_Q^N\subseteq I\subseteq\mathfrak a_Q^2$
for some $N\geq2$. For a loopless quiver $Q$, set
\begin{align*}
 \mathcal A_k(Q)&=\{kQ/I:I\text{ is admissible and }
                         \gldim(kQ/I)<\infty\},\\
 d_k(Q)&=\sup\{\dim_k A:A\in\mathcal A_k(Q)\},\\
 g_k(Q)&=\sup\{\gldim A:A\in\mathcal A_k(Q)\}.
\end{align*}
Happel and Zacharia asked whether $d_k(Q)$ is finite for every fixed $Q$
over an algebraically closed field. This is Question~4.3(1) in their 2012
preprint \cite{HZ}; the paper appeared in 2013. We give a fixed quiver for
which $d_k(Q)=\infty$ over every field.

The question separates the size of an algebra from the size of its quiver.
Fixing $Q$ fixes the simple modules and the first radical layer, while the
relations determine how long paths survive. If $Q$ is acyclic, there are
only finitely many paths, so $\dim_k(kQ/I)\leq\dim_k kQ$ for every ideal
$I$. Oriented cycles allow arbitrarily long paths, but finite global
dimension imposes homological restrictions on their relations. The
fixed-quiver question asks whether those restrictions bound the whole
path space.

In the algebraically closed setting of the question, earlier bounds
explain why it is natural. Schofield proved in
1985 that finite global dimension is bounded in terms of the vector-space
dimension of the algebra \cite{Schofield}. Thus a bound for $d_k(Q)$ gives
a bound for $g_k(Q)$; Happel and Zacharia record this implication in
\cite[Theorem~4.1 and Corollary~4.2]{HZ}. Dlab and Ringel proved in 1990
that the dimension of a quasi-hereditary algebra is bounded in terms of
its labelled species \cite[Theorem~2]{DR}. For a fixed quiver, taking the
maximum over the finitely many orders on its vertices gives a bound for
the dimensions of its quasi-hereditary quotients. In particular, the
fixed-quiver dimension bound holds for algebras of global dimension at
most two, as stated in \cite[Theorem~4.8 and Corollary~4.9]{HZ}.

An admissible quotient $kQ/I$ is monomial if $I$ is generated by paths.
For these algebras, projective resolutions can be described by paths. Green, Happel and Zacharia developed resolutions
for algebras with zero relations in 1985 \cite{GHZ}. Igusa and Zacharia
proved in 1990 that a monomial algebra of finite global dimension satisfies
$\gldim A\leq\dim_k\rad A$ \cite[Corollary~B]{IZ}. This controls global
dimension by algebra dimension, but does not bound the latter by the
quiver. Happel and Zacharia explicitly included the monomial case among
the open instances of their fixed-quiver problem \cite[Section~4]{HZ}.
The problem also appears in Schr\"oer's \emph{Atlas of finite-dimensional
algebras}: Conjecture~13.37 of the December~29, 2023 version asserts the
finiteness of both $d_k(Q)$ and $g_k(Q)$ \cite{Schroer}.

Let $Q_*$ have vertex set $\{0,1,2\}$ and exactly five arrows $x\to y$
for every ordered pair of distinct vertices. It has thirty arrows and
no loops.

\begin{theorem}\label{thm:main}
For every field $k$ and every integer $m\geq1$, there is an admissible
monomial ideal $I_m\subset kQ_*$ such that $D_m=kQ_*/I_m$ satisfies
\[
 \dim_k D_m\geq m+3,
 \qquad
 \gldim D_m\leq2m+31<\infty.
\]
Consequently $d_k(Q_*)=\infty$.
\end{theorem}

This theorem answers the 2012 question negatively and disproves the
finiteness assertion in \cite[Conjecture~13.37]{Schroer}. The construction
starts with the path algebra of the $m$-arrow Kronecker quiver and one
isolated vertex. We embed this algebra into larger algebras while replacing
parallel arrows by products of new arrows. The embeddings preserve its
$m+3$ linearly independent basis elements. Repeating the replacement makes
every arrow multiplicity at most five; adding the remaining arrows then
gives $Q_*$.

The same construction gives a general embedding theorem. A finite-dimensional
algebra is split basic if its quotient by the radical is a product of
copies of $k$. Let $a(B)$ denote the total number of arrows in the Gabriel
quiver of such an algebra $B$.

\begin{theorem}\label{thm:embedding}
Let $B$ be a finite-dimensional split basic $k$-algebra with finite global
dimension and loopless Gabriel quiver on $n\geq3$ vertices. There is a
unital embedding $B\hookrightarrow D$ preserving a complete set of
primitive orthogonal idempotents, where $D$ is finite-dimensional and
split basic, its Gabriel quiver has exactly five arrows in every ordered
direction between distinct vertices and no loops, and
\[
 \gldim D\leq\gldim B+2a(B)+5n(n-1).
\]
If $B$ is monomial, $D$ can be chosen monomial.
\end{theorem}

Finite global dimension is preserved by an extension whose quotient
is projective on one side and has tensor square zero. This is a special case of the bounded
extension theorem of Cibils, Lanzilotta, Marcos and Solotar
\cite[Theorem~4.3]{CLMS}; Section~\ref{sec:homology} gives an elementary
proof of the case used here. Constructions that add arrows while preserving
homological finiteness also occur in Giatagantzidis's work on arrow
reductions \cite[Construction~5.26 and Proposition~5.28]{Giatagantzidis}.
Our extensions impose relations $ar=f(r)$ with nonzero prescribed values.
Their quotient modules allow the same two auxiliary arrows to be used
for all groups of a parallel-arrow family. This gives a strict decrease
in the total arrow count after each complete replacement.

Section~\ref{sec:extension} constructs the extension and determines its
radical and arrows. Section~\ref{sec:compression} proves the repeated
replacement. Section~\ref{sec:fixed} proves the embedding theorem and gives
finite monomial presentations for the algebras in Theorem~\ref{thm:main}.
Appendix~\ref{sec:certificates} describes exact path computations for
individual members of the family.

\section{Projective extensions}\label{sec:homology}

All algebras are unital $k$-algebras, and all modules are unital. An
embedding preserves the identity. Unsubscripted tensor products are over
$k$. We write $J_B=\rad B$ and $\pd_B X$ for the projective dimension of
a module $X$ over $B$, using the side indicated by its action.

For a finite-dimensional algebra, global dimension is the maximum of the
projective dimensions of its simple modules, on either side. Here is the
reduction that we use. If $J_B^L=0$, the filtration by $XJ_B^i$ of any
right module $X$ has semisimple factors. A direct sum of simple modules
has projective dimension at most the maximum for the simples, by taking
direct sums of projective resolutions. Short exact sequences then give
the same bound for $X$. The left-module argument is identical. These two
maxima agree. Write $X^\vee=\operatorname{Hom}_k(X,k)$ for a finite-dimensional
module $X$. Dualizing Yoneda extensions gives
\[
 \Ext_B^i(X,Y)\cong\Ext_{B^{\op}}^i(Y^\vee,X^\vee)
\]
for finite-dimensional left modules $X,Y$. A nonzero term in a minimal projective
resolution is detected by applying $\operatorname{Hom}(-,B/J_B)$, since
all differentials then vanish. Thus a bound for the $\Ext$ groups on one
side bounds the simple projective dimensions on the other side as well.

The following lemma is the tensor-square-zero case of
\cite[Theorem~4.3]{CLMS}, with the opposite-algebra version when needed.

\begin{lemma}\label{lem:homology}
Let $B\subset A$ be finite-dimensional algebras and put $M=A/B$, viewed
as a $B$-bimodule. Suppose that $M\otimes_B M=0$ and that $M$ is projective
as a left $B$-module or as a right $B$-module. If $\gldim B=g<\infty$,
then $\gldim A\leq g+1$.
\end{lemma}

\begin{proof}
Suppose first that ${}_B M$ is projective. The exact sequence
$0\to B\to A\to M\to0$ splits as a sequence of left $B$-modules, so
${}_B A$ is projective. For a right $A$-module $X$, consider
\[
 \mu_X:X\otimes_B A\longrightarrow X,
 \qquad x\otimes a\longmapsto xa,
 \qquad K_X=\ker\mu_X.
\]
The map $s_X:x\mapsto x\otimes1$ is a right $B$-linear section of
$\mu_X$: indeed $xb\otimes1=x\otimes b=(x\otimes1)b$.
Tensoring the split left-module sequence with $X_B$ gives an exact
sequence of right $B$-modules
\[
 0\longrightarrow X\xrightarrow{s_X}X\otimes_B A
   \longrightarrow X\otimes_B M\longrightarrow0.
\]
The splitting by $\mu_X$ therefore identifies
$(K_X)_B\cong X_B\otimes_B M$. Applying this identity with $K_X$ in
place of $X$ shows that the kernel of $\mu_{K_X}$ restricts to
\[
 (K_X)_B\otimes_B M
 \cong X_B\otimes_B M\otimes_B M=0.
\]
Consequently $\mu_{K_X}:K_X\otimes_B A\to K_X$ is an isomorphism of
right $A$-modules.

The functor $-\otimes_B A$ is exact and sends projective right $B$-modules
to projective right $A$-modules. A projective resolution over $B$ of
length at most $g$ thus shows
\[
 \pd_A(X\otimes_B A)\leq g,
 \qquad
 \pd_A K_X=\pd_A(K_X\otimes_B A)\leq g.
\]
The exact sequence
$0\to K_X\to X\otimes_B A\to X\to0$ gives $\pd_A X\leq g+1$.
Taking all $X$ proves the assertion. If $M_B$ is projective, apply this
argument to $B^{\op}\subset A^{\op}$ and use equality of left and right
global dimensions.
\end{proof}

\section{An extension with prescribed products}\label{sec:extension}

Fix a finite-dimensional split basic algebra $B$, write $J=J_B$, and
choose primitive orthogonal idempotents $e_1,\ldots,e_n$ with sum $1$.
They identify $B/J$ with $S=\bigoplus_i ke_i$. An arrow $x\to y$ is
represented by an element of $e_yJe_x$; its class belongs to
$e_y(J/J^2)e_x$. Products of paths are composed from right to left.

Let $y\ne z$. Suppose that $R$ is a right ideal and $f$ a right
$B$-module homomorphism satisfying
\begin{equation}\label{eq:extension-data}
 e_zBe_yB\subseteq R\subseteq e_zJ,
 \qquad f:R\longrightarrow e_yJ.
\end{equation}

\begin{proposition}\label{prop:extension}
There is a finite-dimensional algebra $A$ containing $B$ and generated
over $B$ by one element $a=e_yae_z$, with defining relations
\begin{equation}\label{eq:ar}
 ar=f(r)\qquad(r\in R).
\end{equation}
Put $V=e_zB/R$. Then
\begin{equation}\label{eq:quotient}
 A/B\cong Be_y\otimes V
 \quad\text{as $B$-bimodules},\qquad
 Ae_y=Be_y,
\end{equation}
and
\begin{equation}\label{eq:dimension-extension}
 \dim_k A=\dim_k B+\dim_k(Be_y)\dim_k V.
\end{equation}
The left $B$-module $A$ is projective, and
$\gldim A\leq\gldim B+1$ when $B$ has finite global dimension.
Moreover $A$ is split basic with the same primitive idempotents. If
$N=\rad A$, then
\begin{equation}\label{eq:arrows}
 N/N^2\cong
 J/(J^2+Bf(R)B)\ \oplus\ ka
\end{equation}
as $S$-bimodules, where $a$ has source $z$ and target $y$.
\end{proposition}

\begin{proof}
On the vector space $E=B\oplus(Be_y\otimes e_zB)$ use the multiplication
of $B$, the usual left and right $B$-actions on the tensor summand, and
\begin{equation}\label{eq:product-E}
 (l\otimes u)(m\otimes v)=l f(um)\otimes v.
\end{equation}
Here $um\in e_zBe_y\subseteq R$, so the formula is defined.
Right linearity gives $f(um)e_y=f(um)$, so its value lies in the tensor
summand. Products with two factors in $B$ are associative by the bimodule
axioms. For one factor in $B$ and two in the tensor summand, the two
outer positions follow from the left and right actions, and the middle
position follows from
\[
 ((l\otimes u)b)(m\otimes v)
  =l f(ubm)\otimes v
  =(l\otimes u)(b(m\otimes v)).
\]
For a third tensor factor $h\otimes t$, the two products are
\begin{align*}
 ((l\otimes u)(m\otimes v))(h\otimes t)
   &=l f(um)f(vh)\otimes t,\\
 (l\otimes u)((m\otimes v)(h\otimes t))
   &=l f(um f(vh))\otimes t.
\end{align*}
They agree by right linearity of $f$, since $um\in R$.
This verifies associativity. The identity of $B$ is the identity of $E$.

For $l\in Be_y$ and $r\in R$, let
\[
 i(l,r)=(-lf(r),\ l\otimes r)\in E,
 \qquad I=\im\bigl(Be_y\otimes R\xrightarrow{i}E\bigr).
\]
The tensor component makes this map injective and gives $I\cap B=0$.
The subspace $I$ is stable under multiplication by $B$ on both sides.
For multiplication by a tensor factor, right linearity gives
\[
 i(l,r)(m\otimes v)=0
\]
and
\begin{equation}\label{eq:idealcheck}
 (m\otimes u)i(l,r)
   =i(mf(ul),r)-i(m,ul f(r)).
\end{equation}
In the second identity, $ul\in e_zBe_y\subseteq R$ and
$ul f(r)\in R$; its $B$-component is zero because
$f(ul f(r))=f(ul)f(r)$. Hence $I$ is a two-sided ideal. Define $A=E/I$.
Then $B\hookrightarrow A$ is an injective unital homomorphism.

Let $a$ be the class of $e_y\otimes e_z$. Every tensor $l\otimes u$
has class $lau$, and $ar=f(r)$ by the definition of $I$. These are the
full defining relations. Let $P$ be the algebra
presented by $B$, a symbol $a=e_yae_z$, and \eqref{eq:ar}. The linear map
\[
 E\longrightarrow P,
 \qquad b+\sum_j l_j\otimes u_j
       \longmapsto b+\sum_j l_j a u_j
\]
is multiplicative: the only new case uses
$a(um)a=f(um)a$ and gives exactly \eqref{eq:product-E}.
It kills $I$ and induces $A\to P$. The assignment of the generators of
$P$ to their classes in $A$ gives $P\to A$. The two maps are inverse
on $B$ and $a$, which generate both algebras.

Quotienting $E$ first by $B$ and then by the image of $I$ gives
$A/B\cong Be_y\otimes(e_zB/R)$ as bimodules. Since $Ve_y=0$, this
quotient has zero right $e_y$-part, and $Ae_y=Be_y$. It is left
$B$-projective, so $0\to B\to A\to A/B\to0$ splits on the left.
Also
\[
 (A/B)\otimes_B(A/B)
 \cong Be_y\otimes(V\otimes_B Be_y)\otimes V
 \cong Be_y\otimes Ve_y\otimes V=0.
\]
This proves the dimension formula, projectivity and the global-dimension
bound by Lemma~\ref{lem:homology}.

It remains to determine the radical. Let $N$ be the ideal of $A$ generated
by $J$ and $a$, and choose $L\geq1$ with $J^L=0$. The quotient by $N$
is $B/J$. To prove that $N$ is nilpotent, expand its products as words
in old coefficients and the new letter $a$. Between two consecutive
copies of $a$, the old coefficient lies in $e_zBe_y$; the relation
\[
 a u a=f(u)a\qquad(u\in e_zBe_y)
\]
replaces it by an element of $J$ followed by $a$. A word containing
$L+1$ copies of $a$ is therefore zero, since the consecutive reductions
produce a product of $L$ elements of $J$. If a word contains at most
$L$ copies of $a$, its old radical factors lie in at most $L+1$ blocks.
A nonzero such block has at most $L-1$ radical factors. Thus a nonzero
word has at most
$L+(L+1)(L-1)=L(L+1)-1$ factors drawn from $J$ and $a$.
It follows that $N^{L(L+1)}=0$. Hence $N=\rad A$ and $A/N=B/J$.
The $e_i$ stay primitive. Indeed, if $e_i=\varepsilon+\eta$ with orthogonal
idempotents $\varepsilon,\eta$, their images split the primitive idempotent
$\overline e_i$ in
$A/N$. One of these images is zero, so the corresponding idempotent
lies in $N$ and is zero because $N$ is nilpotent. Thus $A$ is split basic
with these idempotents.

Set $W=J/(J^2+Bf(R)B)$. Since $f(r)=ar\in N^2$ and $J^2\subset N^2$,
the old radical and $a$ induce a surjection
\[
 W\oplus ka\longrightarrow N/N^2.
\]
For the reverse comparison, form the square-zero algebra
$S\oplus(W\oplus k\alpha)$, where $e_y\alpha e_z=\alpha$.
Send $s+j\in B=S\oplus J$ to $s+[j]$ and send $a$ to $\alpha$.
These assignments respect \eqref{eq:ar}: $r\in J$ makes $\alpha[r]=0$,
and $[f(r)]=0$ in $W$. The presentation already proved gives a map from
$A$ to this square-zero algebra. On radical quotients its composite
with the displayed surjection is the identity of $W\oplus ka$.
The surjection is therefore an isomorphism, proving \eqref{eq:arrows}.
\end{proof}

\section{Replacing a family of parallel arrows}\label{sec:compression}

Let $x,y,w$ be distinct vertices of a finite-dimensional split basic algebra $B$ with
loopless Gabriel quiver. Choose representatives
\[
 \beta_1,\ldots,\beta_m\in e_yJ_Be_x
\]
of a basis of $e_y(J_B/J_B^2)e_x$, where $m>0$. Fix an integer $r\geq1$.
Take $S_w=k$ with $B$ acting through the $w$-coordinate of $B/J_B$.
This is the left simple module at $w$. Set
\begin{equation}\label{eq:route-extension}
 H=(S_w\otimes e_xB)^{\oplus r},
 \qquad C=B\ltimes H.
\end{equation}
The notation $B\ltimes H$ means the square-zero extension with
$(b,h)(b',h')=(bb',bh'+hb')$.

\begin{lemma}\label{lem:routes}
The inclusion $B\subset C$ preserves finite global dimension, with
$\gldim C\leq\gldim B+1$. The quiver of $C$ is obtained by adding
exactly $r$ arrows $p_j:x\to w$ to the quiver of $B$.
As right $C$-modules,
\[
 e_xC=e_xB,\qquad
 H=\bigoplus_{j=1}^r p_jC\cong(e_xC)^{\oplus r}.
\]
The right $C$-submodule
\begin{equation}\label{eq:U}
 T=e_wBe_yB,\qquad U=T\oplus H\subset e_w\rad C
\end{equation}
satisfies $e_wCe_yC\subseteq U$.
\end{lemma}

\begin{proof}
The right $B$-module $H$ is projective, and
\[
 H\otimes_B H
 \cong\bigoplus_{j,l=1}^r
   S_w\otimes(e_xB\otimes_B S_w)\otimes e_xB=0,
\]
because $e_xS_w=0$. Lemma~\ref{lem:homology} gives the bound.
The ideal $J_B\oplus H$ is nilpotent: $J_BH=0$, $H^2=0$, and a product
with one $H$ and sufficiently many subsequent factors in $J_B$ is zero.
Its quotient is $B/J_B$, so
\[
 \rad C=J_B\oplus H,
 \qquad (\rad C)^2=J_B^2\oplus HJ_B.
\]
In each summand of $H$, let $p_j$ be the element $1\otimes e_x$.
The quotient $H/HJ_B$ has basis their classes, all with source $x$ and
target $w$. This proves the quiver assertion.

Since $e_xH=0$, we have $e_xC=e_xB$. Left multiplication by $p_j$
identifies this right $C$-module with the $j$th summand of $H$:
it sends $b\in e_xB$ to $1\otimes b$, and both right actions of $H$
are zero. Thus the indicated direct sum is actual inside $C$.
The right ideal $T$ of $B$ lies in $J_B$ because $w\ne y$, and
$TH=0$. It is consequently a right $C$-submodule. Its intersection
with $H$ is zero. Finally, expanding
$(e_wB\oplus H)e_y(B\oplus H)$ shows that its old part lies in
$e_wBe_yB=T$ and every other part lies in $H$. Hence
$e_wCe_yC\subset U$.
\end{proof}

\begin{proposition}\label{prop:batch}
Put $q=\lceil m/r\rceil$. There is a finite-dimensional split basic
algebra $D$ containing $B$, with the same primitive idempotents, whose
quiver is obtained by removing the $m$ arrows $\beta_j:x\to y$, adding
$r$ arrows $p_j:x\to w$, and adding $q$ arrows $a_i:w\to y$.
For $1\leq i\leq q$ and $1\leq j\leq r$, the embedding satisfies
\begin{equation}\label{eq:replacement}
 a_i p_j=
 \begin{cases}
  \beta_{(i-1)r+j},&(i-1)r+j\leq m,\\
  0,&(i-1)r+j>m.
 \end{cases}
\end{equation}
If $\gldim B=g<\infty$, then $\gldim D\leq g+2$.
\end{proposition}

\begin{proof}
Start with $A_0=C$ from Lemma~\ref{lem:routes}. We construct
$A_0\subset A_1\subset\cdots\subset A_q=D$. At each step use
Proposition~\ref{prop:extension} with target $y$ and source $w$.
In particular, each inclusion is left projective and
$A_i e_y=A_{i-1}e_y$. Inductively this gives
\begin{equation}\label{eq:flat-column}
 {}_C A_i\text{ is projective},\qquad A_i e_y=Ce_y.
\end{equation}
Indeed, restricting a finite projective $A_{i-1}$-module to $C$ preserves
projectivity when ${}_C A_{i-1}$ is projective.

Here are the right ideal and map for the next step, including the
verification that they remain defined after all preceding steps.
Tensor the inclusion $U=T\oplus H\hookrightarrow e_wC$ with the
left projective module ${}_C A_i$. Multiplication identifies the target
with $e_wA_i$ and gives an injection on the left. Consequently
\begin{equation}\label{eq:direct-sum-reuse}
 UA_i=TA_i\oplus HA_i\subset e_wA_i,
 \qquad HA_i\cong(e_xA_i)^{\oplus r}.
\end{equation}
These are identities of submodules and modules, respectively. They
follow from the injective tensor map, so multiplication introduces no
additional relations between the summands. Since $U\subset\rad C$
and every preceding extension carries the old radical into the new
radical, $UA_i\subset e_w\rad A_i$.

Let $V_0=e_wC/U$. Lemma~\ref{lem:routes} gives $V_0e_y=0$.
Tensoring its quotient sequence and using \eqref{eq:flat-column} yields
\[
 (e_wA_i/UA_i)e_y
 \cong(V_0\otimes_C A_i)e_y
 \cong V_0\otimes_C Ce_y
 \cong V_0e_y=0.
\]
Since $UA_i$ is a right ideal, this proves
\begin{equation}\label{eq:all-returns}
 e_wA_i e_yA_i\subseteq UA_i.
\end{equation}

For $0\leq i<q$, define a right $A_i$-linear map
\[
 f_{i+1}:UA_i\longrightarrow e_y\rad A_i
\]
to be zero on $TA_i$, and on its $j$th projective summand put
\[
 f_{i+1}(p_jd)=
 \begin{cases}
  \beta_{ir+j}d,&ir+j\leq m,\\
  0,&ir+j>m
 \end{cases}
 \qquad(d\in e_xA_i).
\]
The direct sum and projective identifications in
\eqref{eq:direct-sum-reuse} make this well-defined and right linear.
The inclusion \eqref{eq:all-returns} verifies
\eqref{eq:extension-data}. Proposition~\ref{prop:extension} therefore
constructs $A_{i+1}$ with a new arrow $a_{i+1}:w\to y$ and the
prescribed products. It also proves \eqref{eq:flat-column} for the next
step, closing the induction.

The quiver change at each step is exact. Modulo
$(\rad A_i)^2$, the image of $f_{i+1}$ is the span of the classes of
the assigned $\beta_{ir+j}$. Multiplication of these classes by a radical
element is zero, and multiplication by $A_i/\rad A_i$ only selects their
source and target. Formula~\eqref{eq:arrows} therefore deletes precisely
these classes and adds the single class of $a_{i+1}$. By induction the
unused $\beta_j$ remain independent arrow classes until their assigned
step. Together with Lemma~\ref{lem:routes}, this proves the stated
quiver change after all $q$ steps.

To obtain the global-dimension bound independent of $q$, use the whole
inclusion $C\subset D$. Each quotient $A_{i+1}/A_i$, restricted to
left $C$-modules, is a finite direct sum of $A_i e_y=Ce_y$ by
\eqref{eq:quotient}. The filtration of $D/C$ by $A_i/C$ splits at each
step as left $C$-modules, because these quotients are projective.
Thus ${}_C(D/C)$ is a finite direct sum of $Ce_y$. Also
$(D/C)e_y=0$, since $De_y=Ce_y$. Tensoring with the left-module direct
sum consequently gives
\[
 (D/C)\otimes_C(D/C)=0.
\]
Lemma~\ref{lem:homology} gives
$\gldim D\leq\gldim C+1\leq g+2$.
\end{proof}

\section{A fixed quiver and monomial presentations}\label{sec:fixed}

\subsection{Termination and adding the remaining arrows}

Apply Proposition~\ref{prop:batch} with $r=2$ whenever an ordered pair
$x\ne y$ has multiplicity $m\geq6$, choosing any existing third vertex
$w$. One complete application changes the total arrow count by
\[
 -m+2+\lceil m/2\rceil
   =2-\lfloor m/2\rfloor\leq-1.
\]
It introduces no vertex and no loop. Since the total arrow count is a
nonnegative integer, after at most $a(B)$ applications every ordered
pair has multiplicity at most five. All intermediate algebras are
finite-dimensional and contain $B$, and each complete application
increases the available global-dimension bound by at most two.

To increase the multiplicity of one direction $x\to y$ by one, use
\begin{equation}\label{eq:padding}
 E\ \subset\ E\ltimes(S_y\otimes e_xE),
 \qquad x\ne y,
\end{equation}
where $S_y$ is the left simple of the current algebra $E$. The proof of
Lemma~\ref{lem:routes}, with one copy and target $y$, shows that this
adds exactly the indicated arrow, embeds $E$, and increases the
global-dimension bound by at most one. At most $5n(n-1)$ such additions
make all multiplicities exactly five. This proves the embedding and
the global-dimension bound in Theorem~\ref{thm:embedding}. The following
presentations prove its monomial assertion.

\subsection{The monomial replacement rule}\label{subsec:monomial}

Suppose $B=kQ/I$ with $I$ admissible and generated by paths. A path
whose class is nonzero will be called an allowed path. The allowed
paths, including the vertex paths, form a basis of $B$: the two-sided
ideal generated by the zero paths is the span of precisely the paths
containing one of them as a consecutive subpath. In particular, the
allowed paths from $y$ to $w$ form a finite basis of $e_wBe_y$.
Choose $N$ with $\mathfrak a_Q^N\subseteq I$. A zero path minimal
under taking proper consecutive subpaths has length at most $N$,
since a longer path contains a zero subpath of length $N$. There are
finitely many such minimal zero paths, and they generate $I$.

For one application of Proposition~\ref{prop:batch}, take the
$\beta_j$ to be the actual arrows $x\to y$. Before making any change,
record the old arrows leaving $w$ and all old allowed paths from $y$
to $w$. Adjoin the $p_j:x\to w$ and $a_i:w\to y$. Besides the old
relations, impose
\begin{align}
 u p_j&=0
 &&\text{for every old arrow $u$ leaving $w$ and every $j$},
 \label{eq:old-outgoing}\\
 a_i t&=0
 &&\text{for every old allowed path $t:y\to w$ and every $i$},
 \label{eq:old-return}\\
 a_i p_j&=\beta_{(i-1)r+j}
 &&\text{if $(i-1)r+j\leq m$},
 \label{eq:assigned}\\
 a_i p_j&=0
 &&\text{if $(i-1)r+j>m$}.
 \label{eq:empty-slot}
\end{align}
The word ``old'' refers throughout these formulas to $Q$ before this
application.

We check that this finite presentation is the algebra already constructed.
First, adjoining the $p_j$ with \eqref{eq:old-outgoing} gives exactly
$C=B\ltimes H$. Indeed, every nonzero path using a $p_j$ is of the
form $p_jb$ with $b$ an old allowed path ending at $x$. An old arrow
following $p_j$ kills the path. A second $p_l$ would require an old
path from $w$ to $x$, whose first arrow following $p_j$ also kills the
path, because $w\ne x$. Hence these new paths span $r$ independent
copies of $e_xB$, their products with each other are zero, and their
left $B$-action is the action through the simple at $w$. This is the
multiplication of $H$ in \eqref{eq:route-extension}.

Next, the old allowed paths $t:y\to w$ right-generate
$T=e_wBe_yB$. At step $i$, the right ideal $UA_{i-1}$ is generated
by these $t$ and the $p_j$. The relations
$a_i r=f_i(r)$ for all its elements are therefore equivalent to
\eqref{eq:old-return}, \eqref{eq:assigned} and \eqref{eq:empty-slot}:
right multiplication and linear combination give every other relation.
The universal presentation in Proposition~\ref{prop:extension} proves
the claimed presentation after every step and hence after all steps.

Now eliminate each old arrow $\beta_{(i-1)r+j}$ by substituting the
length-two path $a_i p_j$ in all remaining relations, and delete
\eqref{eq:assigned}. Each eliminated arrow has one assigned expression,
and none of these expressions contains an eliminated arrow. Thus the
substitution defines a homomorphism from the old presentation to the
new one. In the reverse direction, keep the remaining arrows and use
their classes in the old presentation. The compositions fix the
remaining arrows; on an eliminated arrow the composition equals it
by \eqref{eq:assigned}. These homomorphisms are inverse.

All remaining relations are single paths set equal to zero. Their
lengths are at least two: the old defining relations had this property,
substitution only increases length, the $t$ have positive length
because $y\ne w$, and the other displayed zero relations already have
length two. Thus the resulting ideal is monomial and contained in the
square of the new arrow ideal. The resulting algebra is finite-dimensional
by Proposition~\ref{prop:batch}. Its allowed paths form a basis, so
there is a maximum allowed path length. Every longer path belongs to
the ideal. This proves admissibility.

The addition \eqref{eq:padding} has the same monomial presentation as
the first part of this argument: adjoin one arrow $z:x\to y$ and impose
$uz=0$ for all arrows $u$ leaving $y$ before that addition. It is again
monomial and admissible. Both parts of the construction therefore
preserve monomial algebras. This completes the proof of
Theorem~\ref{thm:embedding}.

\subsection{The counterexample family}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $K_m$ have two vertices $0,1$ and $m$ arrows $0\to1$, and set
\[
 B_m=kK_m\times k.
\]
Regard the last factor as vertex $2$. The only basis paths are the
three vertex paths and the $m$ arrows, so $\dim_kB_m=m+3$.
For left modules, $B_me_1$ and $B_me_2$ are simple projectives, while
the radical of $B_me_0$ is a direct sum of $m$ copies of $B_me_1$.
Thus all simple modules have projective dimension at most one, and
the simple at $0$ has projective dimension one because $m\geq1$.
Consequently $\gldim B_m=1$.

Apply the construction of Theorem~\ref{thm:embedding} to $B_m$ with
$n=3$. Every step is a unital embedding, so the final algebra $D_m$
contains $B_m$ and has dimension at least $m+3$. The initial algebra
has $m$ arrows. The bound in that theorem gives
$\gldim D_m\leq1+2m+30$. The monomial replacement rule and the final
additions give an admissible monomial presentation on a quiver with
exactly five arrows in each of the six ordered directions. Identify
these arrows, in each direction, with the arrows of $Q_*$. This gives
the required ideal $I_m\subset kQ_*$. Since $m$ is arbitrary,
$d_k(Q_*)=\infty$.
\end{proof}

The construction specifies each $I_m$ by finitely many path operations.
One deterministic choice is to compress a direction of maximal
multiplicity, break ties by the lexicographically largest pair
$(x,y)$, and take the unique third vertex $w$. The supplied code gives each arrow a distinct string label and orders
the $\beta_j$ by those labels. Number the two new arrows and the assigned
groups in that order. After compression terminates,
add the missing arrows in lexicographic order of $(x,y)$, taking the
old outgoing relations at each addition. The rule in
Section~\ref{subsec:monomial} then gives a finite list of generators
of $I_m$ for every input $m$.

\appendix
\section{Exact path computations}\label{sec:certificates}

The listing below implements the
deterministic construction and exact projective resolutions. It is
Python-compatible SageMath code using paths and integer arithmetic.
Its path words are stored in traversal order: the tuple $(p,a)$
represents the product $ap$ in the convention of the article.
The path-basis and resolution procedure rests on the following direct
description, also underlying the classical monomial methods
\cite{GHZ,IZ}.

\begin{samepage}
\begin{proposition}\label{prop:path-resolution}
Let $A=kQ/I$ be a finite-dimensional monomial algebra, and let $p:u\to v$
be an allowed path. Let $\mathcal K(p)$ consist of the allowed paths
$q$ starting at $v$ such that $qp\in I$ and no proper initial segment
$q'$ of $q$ satisfies $q'p\in I$. Then right multiplication by $p$
is a projective cover $Ae_v\to Ap$, and
\[
 \ker(Ae_v\xrightarrow{\cdot p}Ap)
       =\bigoplus_{q\in\mathcal K(p)}Aq.
\]
Here an initial segment is taken in traversal order.
\end{proposition}
\end{samepage}

\begin{proof}
The allowed paths starting at $v$ are a basis of $Ae_v$. The indicated
map sends each such $q$ either to the distinct allowed path $qp$ or
to zero. Its kernel therefore has as a basis exactly the allowed
$q$ with $qp\in I$. Since $p$ is allowed, the length-zero path is not
in this kernel, so the kernel lies in $\rad(Ae_v)$ and the surjection
is a projective cover.

For a basis path in the kernel, read its arrows starting at $v$ and
stop at the first initial segment whose product with $p$ is zero.
This gives a unique member $q_0\in\mathcal K(p)$. The whole path has
the form $h q_0$, so belongs to $Aq_0$. Conversely every allowed path
in $Aq_0$ is in the kernel. Distinct members of $\mathcal K(p)$ cannot
be initial segments of one another. Hence the path supports of the
ideals $Aq_0$ are disjoint, which proves the direct sum.
\end{proof}

For a vertex $u$, the radical of $Ae_u$ is the direct sum of $A\alpha$
over the arrows $\alpha$ starting at $u$, by partitioning paths according
to their first arrow. Starting with these arrows, form a directed graph
whose vertices are the reachable allowed paths and whose edges are
$p\to q$ for $q\in\mathcal K(p)$. There are finitely many vertices
because $A$ is finite-dimensional. A vertex with no successors represents
a projective ideal. Otherwise Proposition~\ref{prop:path-resolution}
gives
\[
 \pd_A Ap=1+\max_{q\in\mathcal K(p)}\pd_A Aq.
\]
Writing $S_u=Ae_u/(\rad A)e_u$, the radical decomposition above gives
\[
 \pd_A S_u=
 \begin{cases}
  0,&\text{if no arrow starts at }u,\\
  1+\max_{\alpha:u\to v}\pd_A A\alpha,&\text{otherwise}.
 \end{cases}
\]
Thus an acyclic reachable graph gives the finite projective dimensions
by recursion from its terminal vertices. A directed cycle forces infinite
projective dimension, since the displayed equality would give a strict
decrease of finite projective dimensions around the cycle. All maps
in the resulting resolutions have entries in the radical, so the
resolutions are minimal.

The program first enumerates all allowed paths by successive extension.
It then checks the full kernel basis in
Proposition~\ref{prop:path-resolution}, including the unique minimal
initial segment for every kernel path, and computes the graph for all
simple modules. At each compression it also checks that the images of
all old basis paths are distinct and allowed. Table~\ref{tab:examples}
records the results after all missing arrows have been added. The
Loewy length is the least positive integer $L$ with $(\rad D_m)^L=0$;
the simple modules are ordered by the vertices $0,1,2$.

\begin{table}[H]
\centering
\begin{tabular}{rrrr}
\toprule
$m$ & $\dim_kD_m$ & Loewy length & Simple projective dimensions\\
\midrule
1   & 433   & 4  & $(1,2,3)$\\
6   & 739   & 5  & $(2,3,4)$\\
7   & 740   & 5  & $(2,3,4)$\\
16  & 2059  & 6  & $(3,4,5)$\\
32  & 3351  & 7  & $(3,4,5)$\\
64  & 8893  & 8  & $(5,6,7)$\\
128 & 15350 & 12 & $(5,6,7)$\\
\bottomrule
\end{tabular}
\caption{Exact computations for the final thirty-arrow algebras.}
\label{tab:examples}
\end{table}

Save the listing below as \texttt{GD1\_certificate.sage} and run the following command.
\begin{verbatim}
sage -python GD1_certificate.sage 1 6 7 16 32 64 128 --output results
\end{verbatim}
Each output contains the final arrows and monomial relations, the
reachable graph and the simple projective resolutions.

\begin{lstlisting}[language=Python,basicstyle=\ttfamily\scriptsize,columns=fullflexible,keepspaces=true,breaklines=true,upquote=true,stringstyle=\ttfamily,commentstyle=\ttfamily,showstringspaces=false]
"""GD1 certificate reconstructed from the printed path construction.

Arrow labels are decimal strings of consecutive creation numbers, starting
at zero. Replacement pairs are assigned in lexicographic order of labels.
Paths are written in traversal order. Only Python's standard library is
needed. The JSON graph records every summand and its differential: an edge
from p to q gives the map by right multiplication by q.
"""

import argparse
from collections import Counter, defaultdict
from itertools import product
import json
from pathlib import Path


VERTICES = (0, 1, 2)
DIRECTIONS = tuple((x, y) for x, y in product(VERTICES, repeat=2) if x != y)
TABLE = {
    1: (433, 4, (1, 2, 3)),
    6: (739, 5, (2, 3, 4)),
    7: (740, 5, (2, 3, 4)),
    16: (2059, 6, (3, 4, 5)),
    32: (3351, 7, (3, 4, 5)),
    64: (8893, 8, (5, 6, 7)),
    128: (15350, 12, (5, 6, 7)),
}


def check(condition, message):
    if not condition:
        raise ArithmeticError(message)


def outgoing_arrows(arrows):
    outgoing = defaultdict(list)
    for a, (source, target) in arrows.items():
        outgoing[source].append((a, target))
    return outgoing


def allowed_paths(arrows, relations):
    outgoing = outgoing_arrows(arrows)
    lengths = sorted({len(r) for r in relations})
    by_source = {}
    for source in VERTICES:
        paths = [((), source)]
        for path, end in paths:
            for a, target in outgoing[end]:
                extension = path + (a,)
                if not any(extension[-n:] in relations for n in lengths):
                    paths.append((extension, target))
        by_source[source] = paths
    return by_source


def expand(path, replacements):
    return tuple(a for b in path for a in replacements.get(b, (b,)))


def construct(m):
    arrows = {str(i): (0, 1) for i in range(m)}
    relations = set()
    next_label = m
    paths = allowed_paths(arrows, relations)

    def add_arrow(source, target):
        nonlocal next_label
        a = str(next_label)
        next_label += 1
        arrows[a] = (source, target)
        return a

    while True:
        counts = Counter(arrows.values())
        k, (x, y) = max((counts[d], d) for d in DIRECTIONS)
        if k <= 5:
            break
        w = next(v for v in VERTICES if v not in (x, y))
        old = sorted(a for a in arrows if arrows[a] == (x, y))
        outgoing = [a for a, (u, _) in arrows.items() if u == w]
        returns = [p for p, end in paths[y] if end == w]
        p = [add_arrow(x, w) for _ in range(2)]
        a = [add_arrow(w, y) for _ in range((k + 1) // 2)]
        replacements = {}
        for j, beta in enumerate(old):
            i, slot = divmod(j, 2)
            replacements[beta] = (p[slot], a[i])
        relations.update((b, c) for b in p for c in outgoing)
        relations.update(t + (b,) for t in returns for b in a)
        if divmod(k, 2)[1]:
            relations.add((p[1], a[-1]))
        relations = {expand(r, replacements) for r in relations}
        for beta in old:
            del arrows[beta]

        new_paths = allowed_paths(arrows, relations)
        for source in VERTICES:
            image = [expand(t, replacements) for t, _ in paths[source]]
            new_basis = {t for t, _ in new_paths[source]}
            check(len(set(image)) == len(image), "Old paths collide")
            check(set(image) <= new_basis, "An old path becomes zero")
        paths = new_paths

    for x, y in DIRECTIONS:
        while sum(d == (x, y) for d in arrows.values()) < 5:
            outgoing = [a for a, (u, _) in arrows.items() if u == y]
            a = add_arrow(x, y)
            relations.update((a, b) for b in outgoing)
    return arrows, relations


def path_resolutions(arrows, basis):
    allowed = {p for paths in basis.values() for p, _ in paths}
    edges = {}
    dimensions = {}
    visiting = set()

    def projective_dimension(p):
        if p in dimensions:
            return dimensions[p]
        check(p not in visiting, "Cycle in the reachable path graph")
        visiting.add(p)
        end = arrows[p[-1]][1]
        # Inspect the complete kernel basis, rather than just its frontier.
        kernel = [q for q, _ in basis[end] if p + q not in allowed]
        kernel_set = set(kernel)
        minimal = [q for q in kernel if q[:-1] not in kernel_set]
        minimal_set = set(minimal)
        for q in kernel:
            count = sum(q[:j] in minimal_set for j in range(1, len(q) + 1))
            check(count == 1, "Kernel prefix is missing or nonunique")
        edges[p] = minimal
        dimension = max((1 + projective_dimension(q) for q in minimal),
                        default=0)
        visiting.remove(p)
        dimensions[p] = dimension
        return dimension

    simple = {}
    for source in VERTICES:
        first = [(a,) for a, (u, _) in arrows.items() if u == source]
        dimension = max((1 + projective_dimension(p) for p in first),
                        default=0)
        layers = [[{"vertex": source}]]
        current = [(0, p) for p in first]
        while current:
            layers.append([
                {"vertex": arrows[p[-1]][1], "target_index": target,
                 "right_multiplier": p}
                for target, p in current
            ])
            current = [(i, q) for i, (_, p) in enumerate(current)
                       for q in edges[p]]
        check(len(layers) == dimension + 1,
              "Resolution length and graph dimension differ")
        simple[source] = {
            "projective_dimension": dimension,
            "projective_resolution": layers,
        }
    return simple, edges, dimensions


def run(m):
    arrows, relations = construct(m)
    check(Counter(arrows.values()) == Counter({d: 5 for d in DIRECTIONS}),
          "The final quiver has incorrect arrow multiplicities")
    basis = allowed_paths(arrows, relations)
    simple, edges, dimensions = path_resolutions(arrows, basis)
    dimension = sum(map(len, basis.values()))
    loewy = 1 + max(len(p) for paths in basis.values() for p, _ in paths)
    pd = tuple(simple[u]["projective_dimension"] for u in VERTICES)
    check(dimension >= m + 3 and max(pd) <= 2 * m + 31,
          "The numerical bounds fail")
    if m in TABLE:
        check((dimension, loewy, pd) == TABLE[m], "The table row differs")
    return {
        "m": m,
        "dimension": dimension,
        "loewy_length": loewy,
        "simple_projective_dimensions": pd,
        "arrows": arrows,
        "monomial_relations": sorted(relations),
        "simple_resolutions": simple,
        "reachable_graph": [
            {"path": p, "successors": edges[p],
             "projective_dimension": dimensions[p]}
            for p in sorted(edges)
        ],
    }


def main():
    parser = argparse.ArgumentParser(description=__doc__)
    parser.add_argument("m", type=int, nargs="+")
    parser.add_argument("--output", type=Path, required=True)
    args = parser.parse_args()
    if any(m < 1 for m in args.m):
        parser.error("each m must be positive")
    args.output.mkdir(parents=True, exist_ok=True)
    for m in args.m:
        result = run(m)
        path = args.output / f"GD1_m{m}.json"
        path.write_text(json.dumps(result, indent=2) + "\n", encoding="utf-8")
        print(m, result["dimension"], result["loewy_length"],
              result["simple_projective_dimensions"], flush=True)


if __name__ == "__main__":
    main()
\end{lstlisting}

\endgroup

\bigskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}